\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[body={16cm,23cm},centering,headheight=14pt,headsep=7mm]{geometry}
\usepackage{xcolor,needspace,enumitem,booktabs,tikz,placeins}
\definecolor{link}{HTML}{000000}
\definecolor{aidisclosure}{HTML}{DB1745}
\usepackage[colorlinks=true,linkcolor=link,urlcolor=link,bookmarksdepth=2,citecolor=link]{hyperref}
\hypersetup{pdfauthor={M. Barchiesi and V. Julin},
  pdftitle={Euclidean liquid drops beyond the two-ball threshold},
  pdfsubject={Perimeter and Riesz repulsion in high dimensions},
  pdfkeywords={liquid drop model, isoperimetric inequalities, Newtonian potential, Riesz interactions, symmetry breaking}}
\setlist{leftmargin=*,itemsep=3pt,topsep=3pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remark*}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Sn}{\mathbb S^n}
\newcommand{\HH}{\mathbb H}
\newcommand{\1}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}
\newcommand{\CE}{C_{\mathrm E}}
\newcommand{\ee}{\eta_{\mathrm E}}
\newcommand{\eloc}{\eta_{\mathrm{loc}}}
\newcommand{\erad}{\eta_{\mathrm{rad}}}
\newcommand{\esh}{\eta_{\mathrm{sh}}}
\newcommand{\F}{\mathcal F}
\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\D}{\mathcal D}
\newcommand{\Q}{\mathcal Q}
\allowdisplaybreaks[2]
\newcommand{\Ha}{\mathcal H}
\newcommand{\Cs}{C_{\mathbb S}}
\newcommand{\Ps}{P_{\mathbb S}}
\newcommand{\As}{\mathcal A}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\V}{\mathcal V}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\grad}{\nabla_{\Sn}}

\title[Euclidean liquid drops beyond the two-ball threshold]
{Euclidean liquid drops beyond\\ the two-ball threshold}
\author[M. Barchiesi and V. Julin]
{Marco Barchiesi and Vesa Julin}
\address[M. Barchiesi]{
Dipartimento di Matematica, Informatica e Geoscienze, Università degli Studi di Trieste,
Via Weiss 2 - 34128 Trieste, Italy.}
\email{\href{mailto:barchies@gmail.com}{barchies@gmail.com}}
\address[V. Julin]{University of Jyv\"{a}skyl\"{a},
Department of Mathematics and Statistics,
P.O. Box 35 (MaD), FI-40014, Finland}
\email{\href{mailto:vesa.julin@jyu.fi}{vesa.julin@jyu.fi}}

\date{17 December 2026}

\newcommand{\AIstatement}{%
  \par\addvspace{1.25\baselineskip}%
  \begingroup
  \normalfont\Small
  \centering
  \hypersetup{linkcolor=aidisclosure}
  \noindent AI Statement.\quad
{\color{aidisclosure} ChatGPT 6.3 Astra (OpenAI)
developed the proofs, with no substantial human assistance.\par}
  \endgroup
  \vspace{.5\baselineskip}}
\AddToHook{cmd/@setabstract/before}{\AIstatement}

\begin{document}
\begin{abstract}
We consider the liquid drop model with Newtonian interaction in
$\R^n$. Let $m_*$ be the mass at which a ball has the same energy
as two balls of half the mass at infinite distance from each other.
In dimension three the ball minimizes for $m\le m_*$ and there is
no minimizer for $m>m_*$. We prove that in every dimension $n\ge15$
there are masses $m_{\rm ball}<m_*<m_+$ such that the ball minimizes
precisely for $m\le m_{\rm ball}$ and minimizers exist for every
$m\le m_+$. As $n$ tends to infinity, $m_{\rm ball}/m_*$ tends to zero
faster than exponentially and $m_+/m_*$ grows exponentially.

To estimate $m_{\rm ball}$ we determine the asymptotic behavior of
the best constant $\ee(n)$ for which the relative increase in
perimeter over the ball is at least $\ee(n)$ times the relative
decrease in interaction. We prove that $8/n-\ee(n)\asymp n^{-2}$.
A concentric cavity of half the original radius gives the upper
bound for $\ee(n)$. For the lower bound we prove a corresponding
inequality on the sphere and let the opening of the comparison cap
tend to zero.

For $n\ge15$ the ball minimizes at $m_{\rm ball}$ together with
a set of a different shape. For large $n$ every non-ball minimizer
at this mass is nonconvex. We also show that for large $n$ the
perimeter of any minimizer at $m_*$ exceeds the sum of the perimeters
of the two equal balls. We use this estimate to extend existence
to a mass exponentially larger than $m_+$.

We characterize the radial minimizers and determine, for large $n$,
the unique Riesz exponent at which the thresholds given by
concentric shells and by two equal balls coincide.
\end{abstract}
\maketitle

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}

Among sets of given volume the ball has the smallest perimeter and
the largest Newtonian interaction. We minimize the sum of these two
quantities and call the volume of a set its mass. For which masses
does the ball minimize? For which masses does a minimizer exist?

A natural way of decreasing the interaction is to divide the mass
into two equal parts and to place them far from each other. Let $m_*$
be the mass for which a ball and two balls of half the mass, at
infinite distance from each other, have the same energy. In dimension
three this comparison answers both questions. Chodosh and Gianocca
\cite[Theorem~1.1]{CG} proved that the ball is the unique minimizer
up to translations for $m\le m_*$ and that there is no minimizer
for $m>m_*$.

Does the same conclusion hold in other dimensions and for other
Riesz interactions? This question was raised by Frank
\cite[Problem~2.1]{Frank}. Bronsard, Merlet and Pegon
\cite[Conjecture~A]{BMP} conjectured that for every Riesz interaction
the thresholds for minimality of the ball and for existence of
minimizers both coincide with $m_*$.

We show that this conjecture fails for the Newtonian interaction
in every dimension $n\ge15$. Denote by $m_{\rm ball}$ the largest
mass for which the ball minimizes. We find a mass $m_+$ such that
\[
 m_{\rm ball}<m_*<m_+ .
\]
For every $m_{\rm ball}<m\le m_+$ minimizers exist and none of them
is a ball. At $m=m_{\rm ball}$ the ball minimizes together with a
set of a different shape. As $n$ tends to infinity, $m_{\rm ball}/m_*$
tends to zero faster than exponentially, whereas $m_+/m_*$
grows exponentially, see Theorems~\ref{thm:main} and~\ref{thm:exist}
and \eqref{eq:masses}.

How can we decrease the energy of the ball at $m_*$? Let us take
its radius as the unit of length. We remove the ball of radius $1/2$
at its center and add an outer layer of the same volume. In this way
we move only a fraction $2^{-n}$ of the mass. For $n\ge15$ the shell
so obtained has smaller energy than the original ball and hence also
than the two equal balls at infinite distance.

How much does a given decrease in interaction cost in perimeter?
Let us measure both changes relative to the ball. For the two equal
balls at infinite distance the ratio of the increase in perimeter
to the decrease in interaction tends to $1/2$ as $n\to\infty$.
For the shell it is asymptotic to $8/n$. We prove that the constant
$8$ cannot be improved even if we allow sets of arbitrary shape.

At $m_*$ the relative gain in energy given by this shell is
exponentially small. To obtain a gain bounded away from zero as
$n\to\infty$ we shall move a fixed fraction of the mass. It is
this second choice of the cavity that allows us to prove existence
far beyond $m_*$.

\subsection{The threshold for minimality of the ball}
In order to state our results more precisely, we introduce the
functional for a general Riesz interaction. Given $n\ge2$,
$0<\lambda<n$ and a set $E\subset\R^n$ of finite perimeter and
volume $|E|=m\in(0,\infty)$, we set
\begin{equation}\label{eq:physical}
 \mathcal E_\lambda(E)=P(E)+D_\lambda(E),\qquad
 D_\lambda(E)=\frac12\iint_{E\times E}\frac{\dd x\dd y}{|x-y|^\lambda}.
\end{equation}
Here $P$ denotes the perimeter in the sense of De Giorgi. We identify
sets which differ by a set of measure zero. When we speak of uniqueness
it is always understood up to translations.

The Newtonian interaction corresponds to $\lambda=n-2$, $n\ge3$.
For the conjecture in the classical case $n=3$, $\lambda=1$, see
also Frank and Nam \cite[p.~2, around (1)]{FN}. In dimension three
Gao and Zhang \cite[Theorem~1.1]{GZ} proved the conjecture for
$\lambda$ in a neighborhood of one. Deng and Luo
\cite[Theorem~1.1]{DL} have announced the classification for all
$0<\lambda<3$. Our proofs do not use this classification or the
numerical estimates in \cite{DL}. For screened interactions Bronsard,
Merlet and Pegon \cite{BMP} compared balls, shells and cylinders and
obtained minimizers different from balls in dimension three.

Let $B_R$ denote the ball of radius $R$ centered at the origin and
write $B=B_1$, $\omega_n=|B|$. We rescale all the sets to have
volume $\omega_n$. If $E=\ell A$ with $\ell=(m/\omega_n)^{1/n}$,
the two terms in \eqref{eq:physical} scale as $\ell^{n-1}$ and
$\ell^{2n-\lambda}$, respectively. Dividing by $P(B_\ell)$ we obtain
\begin{equation}\label{eq:normal}
 \F_\eta(A)=p(A)+\eta c(A),\qquad
 p(A)=\frac{P(A)}{n\omega_n},\qquad
 c(A)=\frac{D_\lambda(A)}{D_\lambda(B)},
\end{equation}
where $\eta$ is the ratio between the interaction and the perimeter
of the ball of mass $m$, i.e.,
\[
 \eta=\frac{D_\lambda(B_\ell)}{P(B_\ell)}
     =\frac{D_\lambda(B)}{n\omega_n}
       \left(\frac m{\omega_n}\right)^{(n+1-\lambda)/n}.
\]
By the isoperimetric inequality and the Riesz rearrangement inequality
\cite[Theorem~2]{BH} the quantities
\[
 d_P(A)=p(A)-1,\qquad d_C(A)=1-c(A)
\]
are positive unless $A$ is a ball. Since
\[
 \F_\eta(A)-\F_\eta(B)=d_P(A)-\eta d_C(A),
\]
the first of our two questions amounts to finding the best constant in the inequality
\begin{equation}\label{eq:threshold}
 d_P(A)\ge\eta_{n,\lambda}d_C(A),\qquad
 \eta_{n,\lambda}=
 \inf_{\substack{|A|=\omega_n\\ A\ {\rm not\ a\ ball}}}
 \frac{d_P(A)}{d_C(A)}.
\end{equation}
Thus the ball minimizes if and only if $\eta\le\eta_{n,\lambda}$,
and it is the unique minimizer for $\eta<\eta_{n,\lambda}$.

For two balls of volume $\omega_n/2$ each, the energy tends to
$2^{1/n}+\eta\,2^{(\lambda-n)/n}$ as their distance tends to infinity.
Equating this quantity to $1+\eta$ we find the value of $\eta$
corresponding to $m_*=m_*(n,\lambda)$,
\begin{equation}\label{eq:two}
 \beta_{n,\lambda}=\frac{2^{1/n}-1}{1-2^{(\lambda-n)/n}},
 \qquad
 \frac{\eta}{\beta_{n,\lambda}}=
 \left(\frac m{m_*}\right)^{(n+1-\lambda)/n}.
\end{equation}
In particular $\eta_{n,\lambda}\le\beta_{n,\lambda}$, since the union
of two such balls is admissible in \eqref{eq:threshold} and its
quotient $d_P/d_C$ tends to $\beta_{n,\lambda}$ as their distance
tends to infinity.

\subsection{The cost of a cavity and the sharp constant}\label{sec:obstruction}
We return to the Newtonian interaction and write
\[
 \ee(n)=\eta_{n,n-2},\qquad \beta_n=\beta_{n,n-2}
       =\frac{2^{2/n}}{1+2^{1/n}}.
\]
Thus $\ee(n)$ and $\beta_n$ are the values of $\eta$ corresponding
to $m_{\rm ball}$ and $m_*$, respectively.

It is convenient to use the potential $U_A$ which solves
$-\Delta U_A=\1_A$ in $\R^n$ and vanishes at infinity. We have
\[
 \CE(A):=\frac12\int_A U_A\dd x=\frac{D_{n-2}(A)}{n(n-2)\omega_n},
 \qquad c(A)=\frac{\CE(A)}{\CE(B)}.
\]
Solving the radial equation inside and outside $B_R$ and matching
the two solutions and their derivatives at $R$, we obtain
\begin{equation}\label{eq:newton}
 U_{B_R}(x)=
 \begin{cases}
 R^2/[2(n-2)]-|x|^2/(2n), & |x|\le R,\\
 R^n |x|^{2-n}/[n(n-2)],& |x|\ge R .
 \end{cases}
 \qquad
 \CE(B_R)=\frac{\omega_n R^{n+2}}{n^2-4}.
\end{equation}
In particular $\eta=\omega_n(m/\omega_n)^{3/n}/(n+2)$.

Let us now compute the two deficits for the example described at the
beginning of the Introduction, leaving the radius $h$ of the cavity
free. For $h\ge0$ let
\[
 A_h=B_R\setminus B_h,\qquad R=(1+h^n)^{1/n}.
\]
Julin \cite[arXiv v1, p.~3]{Julin} considered the same shells as
$h\to0$ with $n\ge4$ fixed. He showed that the decrease of the
Newtonian potential at the origin cannot be bounded by a dimensional
constant times the perimeter deficit.
Here we compare the energies and first let $n$ tend to infinity with $h$ fixed.
Since $\CE(A_h)=\CE(B_R)+\CE(B_h)-\int_{B_h} U_{B_R}\dd x$, we have
\begin{equation}\label{eq:shell}
 d_P(A_h)=R^{n-1}-1+h^{n-1},\qquad
 d_C(A_h)=1-R^2+\frac{n h^n}{2}(R^2-h^2).
\end{equation}
For fixed $0<h<1$, dividing by the fraction $h^n$ of the mass
which we have moved, we get
\[
 \frac{d_P(A_h)}{h^n}\longrightarrow 1+\frac1h,\qquad
 \frac{d_C(A_h)}{nh^n}\longrightarrow\frac{1-h^2}{2}
 \qquad\text{as }n\to\infty .
\]
The two contributions to the first limit come from enlarging the
outer ball and from creating the inner boundary. The second limit
measures the decrease in potential between the cavity and the
boundary of the ball. It follows that
\begin{equation}\label{eq:fixedh}
 \lim_{n\to\infty} n\,\frac{d_P(A_h)}{d_C(A_h)}
 =\frac{2}{h(1-h)}.
\end{equation}
Taking $h=1/2$ we obtain $\limsup_{n\to\infty} n\ee(n)\le8$,
since the minimum of the right-hand side is $8$. Can we improve
the constant by letting
the radius depend on the dimension, or by changing the shape of the
set?

\begin{theorem}\label{thm:main}
For every $n\ge3$ we have
\begin{equation}\label{eq:main}
 0<\ee(n)<\frac{24n-8}{3n^2-16},\qquad
 \frac8n-\ee(n)\asymp n^{-2}\quad\text{as }n\to\infty .
\end{equation}
In particular $\ee(n)<\beta_n$ for $n\ge15$ and
$\ee(n)<1/2$ for $n\ge16$.
\end{theorem}

The main difficulty is to prove the lower bound for $\ee(n)$,
that is, to show that
\[
 d_P(A)\ge\left(\frac8n-\frac C{n^2}\right)d_C(A)
 \qquad\text{for every }A\text{ with }|A|=\omega_n .
\]
Even for the shell $A_{1/2}$ both deficits are exponentially small
in $n$. An error estimated only in terms of the volume of the ball
could therefore be larger than either deficit. We first prove a
corresponding inequality on the sphere and then let the opening
of the comparison cap tend to zero. When we fill part of the cap missing
from the set, we are led again to minimize the function in
\eqref{eq:fixedh}, see Sections~\ref{sec:orbit} and~\ref{sec:fill}.

The positivity for fixed $n$ follows also from the small mass result
of Julin \cite[Theorem~1.1]{Julin}. To prove the upper bound we use
the strict concavity of the powers $(n-1)/n$ and $2/n$ in the two
formulas in \eqref{eq:shell}. For $h=1/2$, using also $R>1$, we get
\[
 d_P(A_h)<(3-1/n)h^n,\qquad
 d_C(A_h)>(3n/8-2/n)h^n .
\]
In particular
\begin{equation}\label{eq:half}
 \ee(n)\le\frac{d_P(A_{1/2})}{d_C(A_{1/2})}
       <\frac{24n-8}{3n^2-16}.
\end{equation}
The last fraction is at most $1/2$ for $n\ge16$.
For $n=15$ it is $352/659<1/2+(\log 2)/20\le\beta_{15}$. The strict
inequality is equivalent to $\log 2>450/659$, and the second follows
from the tangent at zero to $f(z)=\mathrm e^{2z}/(1+\mathrm e^z)$,
since $\beta_n=f((\log 2)/n)$, $f(0)=1/2$, $f'(0)=3/4$, and
$f''(z)=\mathrm e^z[1+(\mathrm e^z-1)/(1+\mathrm e^z)^3]>0$.
Thus the comparison with two balls follows already from this
computation. In Section~\ref{sec:local} we give another proof of
positivity for fixed $n$.

\subsection{Existence beyond the two-ball threshold}\label{sub:existence}
We turn to the second question. For $n\ge15$ we have ruled out
a splitting into two equal balls at $m_*$. Could a minimizing
sequence split into two parts of arbitrary masses and shapes
moving infinitely far apart?

Let
\[
 e(\eta)=\inf_{|A|=\omega_n}\F_\eta(A).
\]
For $n\ge15$ we have just seen that $e(\beta_n)<1+\beta_n$.
As observed by Frank and Nam \cite[proof of Theorem~2]{FN},
this strict inequality already gives existence for masses slightly
larger than $m_*$. Indeed, if $e(\eta)<1+\beta_n$, splitting the
mass in \emph{any} proportion costs strictly more than $e(\eta)$.
In Section~\ref{sec:binding} we show that the same holds when
$e(\eta)=1+\beta_n<1+\eta$.

How far beyond $m_*$ can we go? Let us keep the energy level
$1+\beta_n$ fixed and vary the radius of the cavity. We seek the
largest $\eta$ for which some shell has energy at most $1+\beta_n$.
Solving the inequality
$p(A_h)+\eta c(A_h)\le1+\beta_n$ for $\eta$ leads us to set
\[
 U_n:=\max_{h\ge0}\frac{1+\beta_n-p(A_h)}{c(A_h)} .
\]
Here $A_0=B$. The maximum is attained since $p(A_h)\to\infty$ as
$h\to\infty$ and $0<c(A_h)\le1$. For $n\ge15$ the choice $h=1/2$
gives $U_n>\beta_n$. In particular $e(U_n)\le1+\beta_n<1+U_n$.

\begin{theorem}\label{thm:exist}
Let $n\ge15$. We have
\[
 \ee(n)<\beta_n<U_n,\qquad
 U_n=\frac{5}{2s_0}+O(n^{-1}),
\]
where $s_0\in(4,5)$ is the positive solution of $s_0=5(1-\mathrm e^{-s_0})$.
At $\eta=\ee(n)$ both the ball and at least one set which is not a
ball minimize $\F_\eta$, and $e$ is not differentiable at this point.
For $\ee(n)<\eta\le U_n$ minimizers exist and none of them is a ball.
For each fixed $\eta\in[0,U_n]$ every minimizing sequence is precompact
in $L^1$ up to translations. The same compactness conclusion holds for
each $\eta$ in a neighborhood of $U_n$.
\end{theorem}

Let $m_+$ be the mass corresponding to $U_n$. By~\eqref{eq:two},
\[
 \frac{m_{\rm ball}}{m_*}=
 \left(\frac{\ee(n)}{\beta_n}\right)^{n/3},\qquad
 \frac{m_+}{m_*}=\left(\frac{U_n}{\beta_n}\right)^{n/3}.
\]
Thus, by Theorems~\ref{thm:main} and \ref{thm:exist},
\begin{equation}\label{eq:masses}
 \log\frac{m_{\rm ball}}{m_*}=\frac n3\log\frac{16}n+O(1),\qquad
 \log\frac{m_+}{m_*}=\frac n3\log\frac5{s_0}+O(1).
\end{equation}
Although $s_0\simeq4.965114$ is very close to $5$, the second
formula in \eqref{eq:masses} shows that $m_+/m_*$ grows exponentially
in $n$. In dimension $15$, for instance, the relative
increase $m_+/m_*-1$ is only about $2.86\cdot10^{-6}$.
For the Newtonian interaction in dimension $n\ge15$ it remains open
whether the set of masses for which there exists a minimizer is
bounded. If it is bounded, its supremum is attained by the closedness
result of Frank and Lieb \cite[Theorem~3.4 and Remark~3.7]{FL}.

\subsection{Coexistence and the shape of the minimizers}\label{sub:geometry}
What happens at $m_{\rm ball}$? For $n\ge15$ the ball is the
unique minimizer below this mass. At $m_{\rm ball}$ there is also
a minimizer $A$ different from a ball. Since $c(A)<1$, the energy
of $A$ increases more slowly with $\eta$ than that of the ball.
This explains the loss of differentiability in
Theorem~\ref{thm:exist}. More precisely, the left derivative of $e$
at $\ee(n)$ is one and its right derivative is the least value of
$c$ among the minimizers at $\ee(n)$, see \eqref{eq:slopes}.

\needspace{8\baselineskip}
Can the other minimizer be convex? Fix $0<a<1/2$. We prove in
Theorem~\ref{thm:nonconvex} that for all sufficiently large $n$ and
\[
 \ee(n)\le\eta\le\frac{a}{\log n}
\]
every minimizer different from a ball is nonconvex, even up to
null sets. In particular, if the first inequality is strict,
every minimizer is nonconvex. Does such a minimizer have a cavity?
More precisely, if we represent it by its points of density one,
does its complement have a bounded component? This question remains
open.

At $m_*$ the energy of a minimizer is smaller than the limiting
energy of two equal balls when $n\ge15$. Is its perimeter also
smaller? In Proposition~\ref{prop:perimeter} we prove that for all
sufficiently large $n$ and every $\eta\ge\beta_n$ any minimizer $A$
satisfies
\[
 p(A)>1+\frac1{6000}>2^{1/n}.
\]
Thus the decrease in interaction more than compensates for the
increase in perimeter at $m_*$. Using this estimate at $m_*$ alone
we extend existence and compactness up to a value
$W_n>U_n+1/4000$ for all sufficiently large $n$. The corresponding
mass $m_W$ is exponentially larger than $m_+$, see
Corollary~\ref{cor:binding}.

\subsection{Radial minimizers and local minimality}\label{sub:local}
Is there a mass at which a shell minimizes together with the ball?
Let us first restrict ourselves to radial sets, i.e., sets
invariant under rotations about some point. The same answer holds
in the larger class of sets contained in some ball for which the
interior trace of the characteristic function equals one almost
everywhere on the boundary of that ball. The center and the radius
of the containing ball are free.

In both classes there is a value $\erad(n)$ below which only the
ball minimizes. At $\erad(n)$ the ball and one concentric shell
minimize, and above it the unique minimizer is a concentric shell.
By Proposition~\ref{prop:reduction} and Theorem~\ref{thm:radial},
\[
 \erad(n)<\beta_n\ \Longleftrightarrow\ n\ge15,\qquad
 \erad(n)=\frac8n-\frac8{3n^2}+O(n^{-3}).
\]
We do not know whether $\ee(n)=\erad(n)$ for any $n\ge15$,
or even whether $n^2(8/n-\ee(n))$ tends to $8/3$.
In dimensions $4$ through $14$ it remains open whether the ball
minimizes at $m_*$ among all sets.

Let us now allow arbitrary perturbations preserving the volume.
The ball is a strict local minimizer in $L^1$ up to translations
for $0\le\eta<\eloc$ and is unstable for $\eta>\eloc$, where
\[
 \eloc=\frac{n+1}{2(n-2)}.
\]
Thus $\eloc$ and $\beta_n$ both tend to $1/2$, whereas
$\ee(n)\sim8/n$. At $m_*$ and for every $n\ge15$ the shell
minimizing among radial sets has strictly smaller energy than the
ball. By Proposition~\ref{prop:local} both are strict local
minimizers in $L^1$, up to translations, among all sets of the
same volume.

\subsection{Other Riesz interactions}\label{sub:riesz}
For which exponents $\lambda$ can we still improve on the ball at
$m_*$ by making a concentric cavity? Write $\alpha=n-\lambda$, so
that the Newtonian case corresponds to $\alpha=2$. For
$0<\alpha\le2$ and $n\ge15$ the same shell $A_{1/2}$ has smaller
energy than the ball at $m_*$. In dimensions $12$, $13$ and $14$
the shell $A_{5/9}$ gives the strict inequality for all sufficiently
small $\alpha>0$, see Theorem~\ref{thm:rieszfinite}. In each case
there is an open interval of masses containing $m_*$ on which
minimizers exist and none is a ball.

To compare shells with two equal balls as $\lambda$ varies, set
\[
 \esh(n,\lambda)=\inf_{h>0}\frac{d_P(A_h)}{d_C(A_h)} .
\]
For all sufficiently large $n$ we find exactly one exponent
$\lambda_n$ for which $\esh(n,\lambda_n)=\beta_{n,\lambda_n}$.
If $\lambda_n<\lambda<n$, some shell has smaller energy than the
ball at $m_*$ and again there are non-ball minimizers in an open
interval of masses containing $m_*$. If $0<\lambda<\lambda_n$,
the ball has smaller energy at $m_*$ than every shell with a
nonzero cavity. This comparison alone does not decide whether the
ball minimizes among all sets.

More precisely, let
\[
 L_n=2\log_2 n+\log_2\log_2 n+
       \log_2\!\left(\frac{\mathrm e}{8(\log2)^2}\right).
\]
By Theorem~\ref{thm:rieszmoving} and Corollary~\ref{cor:rieszcross},
$\lambda_n=L_n+o(1)$ and for $\lambda=L_n+x+o(1)$ with $x$ fixed,
\[
 \frac{\esh(n,\lambda)}{\beta_{n,\lambda}}\longrightarrow 2^{-x/2}.
\]

If we keep $\alpha>0$ fixed and let $n$ tend to infinity, the
optimal limiting radius of the cavity is the solution of
$\alpha h^2=1-h$ in $(0,1)$. For $\alpha=2$ we recover $h=1/2$.
As in the Newtonian case a different choice of the radius gives
existence beyond $m_*$. By Theorem~\ref{thm:rieszfixed}, for some
$\delta_\alpha>0$ and all sufficiently large $n$, minimizers exist
and none is a ball throughout the interval
\[
 \esh(n,n-\alpha)<\eta\le\beta_{n,n-\alpha}+\delta_\alpha .
\]

For $\alpha\ge2$ the best constant among radial sets is
$\esh(n,n-\alpha)$. For arbitrary sets we compare the interaction
deficit with the Newtonian one in Proposition~\ref{prop:riesztransfer}.
Together with Theorem~\ref{thm:main} and \eqref{eq:rieszfixed}
this gives, for each fixed $\alpha\ge2$,
\[
 \eta_{n,n-\alpha}\asymp_\alpha n^{-\alpha/2}.
\]

\section{Binding and overview of the proofs}\label{sec:ideas}

We have used shells to answer two different questions. To show
that the ball does not minimize, it suffices to find one set with
smaller energy. To prove existence we must compare the energy of
the whole drop with the sum of the least energies of its parts.
Let us see how the first comparison helps with the second.

\subsection{Why the drop does not split}\label{sec:binding}
Let us assume that the mass splits into two parts in the proportions
$t$ and $1-t$. Denote by $e_t(\eta)$ the infimum of \eqref{eq:normal}
at volume $t\omega_n$, keeping the two denominators in that formula
unchanged. We consider here the full range of Riesz exponents, with
$e(\eta)$ defined as in Section~\ref{sub:existence} for the kernel
$|x|^{-\lambda}$.
By rearrangement, $0<c(A)\le1$ at the reference volume. Thus $e$
is concave, nondecreasing and $1$-Lipschitz. Let
\[
 \gamma_P=1-\frac1n,\qquad \gamma_C=2-\frac\lambda n,\qquad
 \beta=\beta_{n,\lambda}=\frac{2^{1-\gamma_P}-1}{1-2^{1-\gamma_C}} .
\]
By scaling, $e_t(\eta)=t^{\gamma_P}e(\eta t^{\gamma_C-\gamma_P})$.

\begin{lemma}[Binding criterion]\label{lem:binding}
If $e(\eta)<1+\beta$, then
\begin{equation}\label{eq:bind}
 e_t(\eta)+e_{1-t}(\eta)>e(\eta)\qquad(0<t<1).
\end{equation}
The same holds if $e(\eta)=1+\beta<1+\eta$.
In either case every minimizing sequence at the reference volume admits
a subsequence converging in $L^1$ up to translations, and the infimum is
attained. Strict binding and the resulting compactness and existence
persist for all parameters in a neighborhood of $\eta$ relative to
$[0,\infty)$.
\end{lemma}
\begin{proof}
We follow the proof of Frank and Nam \cite[Theorem~2, Step~1]{FN}.
Dilating $A$ by $t^{1/n}$, we have
\[
 t^{\gamma_P}p(A)+\eta t^{\gamma_C}c(A)
 =t^{\gamma_C}\F_\eta(A)+(t^{\gamma_P}-t^{\gamma_C})p(A)
 \ge t^{\gamma_C}e(\eta)+t^{\gamma_P}-t^{\gamma_C} .
\]
Here we have used the isoperimetric inequality in the last step,
since $\gamma_P<\gamma_C$. Taking the infimum we obtain
\begin{equation}\label{eq:scale}
 e_t(\eta)\ge t^{\gamma_P}+t^{\gamma_C}(e(\eta)-1).
\end{equation}
We add this estimate to the one for $1-t$. By the scalar inequality
of \cite[Lemma~6 and (9)]{FN} (valid since $0<\gamma_P<1<\gamma_C<2$)
\[
 t^{\gamma_P}+(1-t)^{\gamma_P}-1
 \ge\beta\big(1-t^{\gamma_C}-(1-t)^{\gamma_C}\big),
\]
we see that the difference between the two sides of \eqref{eq:bind}
is at least
\begin{equation}\label{eq:gap}
 \big(1-t^{\gamma_C}-(1-t)^{\gamma_C}\big)\big(1+\beta-e(\eta)\big).
\end{equation}
Thus $e(\eta)<1+\beta$ suffices. The same conclusion holds when
$e(\eta)=1+\beta<1+\eta$. Indeed \eqref{eq:scale} is strict for
every $0<t<1$ whenever $e(\eta)<1+\eta$. If equality held, a minimizing
sequence $t^{1/n}A_j$ at volume $t\omega_n$ would satisfy
\[
 t^{\gamma_C}(\F_\eta(A_j)-e(\eta))
 +(t^{\gamma_P}-t^{\gamma_C})(p(A_j)-1)\longrightarrow0 .
\]
Both terms are nonnegative with positive coefficients, so
$\F_\eta(A_j)\to e(\eta)$ and $p(A_j)\to1$.
By compactness for the isoperimetric inequality, up to translations
and a subsequence $A_j$ would converge in measure to the ball
and hence $c(A_j)\to1$, a contradiction. Here continuity
of the interaction follows from the uniform bound on the potential
of sets of fixed volume, obtained by integration on a ball centered
at the point in question.

For $\eta>0$ we now rescale to the original volume $m$. By
Frank and Lieb \cite[Theorem~3.1 and Remark~3.7]{FL} strict binding
gives compactness of minimizing sequences up to translations and
hence existence. For $\eta=0$ we use isoperimetry. Finally, scaling
and the Lipschitz bound give
\[
 e_{1-t}(\eta)-e(\eta)\ge -[1-(1-t)^{\gamma_P}]e(\eta)
     -\eta(1-t)^{\gamma_P}[1-(1-t)^{\gamma_C-\gamma_P}] .
\]
Both terms on the right are $O(t)$ locally uniformly in $\eta$ by the
mean value theorem near $1$, also when $\gamma_C-\gamma_P<1$.
Since $e_t(\eta)\ge t^{\gamma_P}$, the gap in \eqref{eq:bind} is bounded
below by $t^{\gamma_P}-O(t)$ as $t\downarrow0$. This gives positivity
near both endpoints by symmetry. On the remaining compact interval
the positive minimum persists for nearby parameters in $[0,\infty)$
by joint continuity in $(t,\eta)$, which follows from scaling and
the Lipschitz bound on $e$. Compactness and existence follow from
strict binding alone, so they persist as well.
\end{proof}

Suppose now that $A$ has smaller energy than the ball at $\beta$,
i.e., $d_P<\beta d_C$, where we have omitted $A$ in the two deficits.
Increasing $\eta$, the energy of $A$ reaches $1+\beta$ at
\[
 \eta_+(A)=\frac{\beta-d_P}{1-d_C}>\beta.
\]
Thus the ball does not minimize for $\eta>d_P/d_C$, while the energy of $A$
is at most $1+\beta$ up to $\eta_+(A)$. Lemma~\ref{lem:binding} gives
existence of minimizers, none of which is a ball, throughout the interval
\begin{equation}\label{eq:witness}
 \frac{d_P}{d_C}<\eta\le\eta_+(A).
\end{equation}
In the Newtonian case with $n\ge15$, a shell giving the maximum in the definition
of $U_n$ has energy $1+\beta_n$ at $U_n$ and strictly smaller energy
for $\eta<U_n$. By Lemma~\ref{lem:binding} this proves the compactness assertion in
Theorem~\ref{thm:exist}, including the endpoint.

Why do we use two different shells? For $h=1/2$ we move a fraction
$2^{-n}$ of the mass. Although the ratio $d_P/d_C$ is small, the
gain $\beta_n d_C-d_P$ at the equal split is exponentially small
as well. In order to obtain a gain bounded away from zero we take
$x=h/R=\mathrm e^{-s/n}$ with $s>0$ fixed. The volume of the cavity
relative to the original ball is then $h^n=x^n/(1-x^n)=1/(\mathrm e^s-1)$.
In this case neither contribution to the energy disappears in
the limit. Writing $p(x)$ and $c(x)$ for the normalized perimeter
and interaction of this shell, we will see in Proposition~\ref{prop:U}
that
\[
 \frac{1+\beta_n-p(x)}{c(x)}\longrightarrow
 G(s):=\frac12+\frac{s-4}{2(\mathrm e^s-1-s)}
\]
and that we can pass to the limit in the maximum. The function
$G$ attains its maximum at $s_0$ and $G(s_0)=5/(2s_0)$,
see Figure~\ref{fig:choices}.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,>=stealth,line cap=round,line join=round]
\begin{scope}[x=5.8cm,y=.36cm]
 \draw[->] (0,0)--(1.055,0) node[right] {$h$};
 \draw[->] (0,0)--(0,8.5);
 \foreach \y/\value in {0/6,2/8,4/10,6/12,8/14}{
  \draw (-.012,\y)--(.012,\y);
  \node[left=2pt] at (0,\y) {$\value$};
 }
 \foreach \x/\value in {0/0,.5/{1/2},1/1}{
  \draw (\x,-.15)--(\x,.15);
  \node[below=1.5pt] at (\x,0) {$\value$};
 }
 \draw[densely dotted] (0,2)--(.5,2)--(.5,0);
 \draw[line width=.85pt] plot[domain=.1727:.8273,samples=121] (\x,{2/(\x*(1-\x))-6});
 \fill (.5,2) circle (1.45pt);
 \node at (.5,6.45) {$\displaystyle\frac{2}{h(1-h)}$};
 \node at (.5,-2.14) {(a)};
\end{scope}
\begin{scope}[shift={(4.33cm,0)},x=.966667cm,y=.72cm]
 \draw[->] (4,0)--(10.33,0) node[right] {$s$};
 \draw[->] (4,0)--(4,4.25);
 \foreach \x/\value in {4/4,4.965114/{s_0},6/6,8/8,10/10}{
  \draw (\x,-.075)--(\x,.075);
  \node[below=1.5pt] at (\x,0) {$\value$};
 }
 \node[left=2pt] at (4,0) {$\frac12$};
 \node[left=2pt] at (4,3.513088) {$\frac{5}{2s_0}$};
 \draw[densely dotted] (4,3.513088)--(4.965114,3.513088)--(4.965114,0);
 \draw[line width=.85pt] plot[domain=4:10,samples=121] (\x,{500*(\x-4)*exp(-\x/2)/(exp(\x/2)-(1+\x)*exp(-\x/2))});
 \fill (4.965114,3.513088) circle (1.45pt);
 \node at (8,3.22) {$G(s)$};
 \node at (7,-1.07) {(b)};
\end{scope}
\end{tikzpicture}
\caption{The two choices of the cavity. In (a) we minimize the limit
of $n\,d_P/d_C$ for fixed inner radius $h$. In (b) we maximize the
limiting value of $(1+\beta_n-p)/c$ for $h/R=\mathrm e^{-s/n}$. We show
only $s\ge4$. The increase from $1/2$ to $G(s_0)$ is about
$0.00351$.}
\label{fig:choices}
\end{figure}

\FloatBarrier

\begin{remark}[Energy per unit mass]\label{rem:specific}
For comparison with the specific-energy tests in \cite{BMP}, consider
the Newtonian interaction. Dilation of a fixed shape and optimization
of the energy per unit mass lead to
$\min_{\eta>0}(p+\eta c)\eta^{-1/3}=3\cdot2^{-2/3}(p^2c)^{1/3}$,
up to the same dimensional normalization for every shape.
For $n\ge16$ the half-radius cavity gives $p+c/2<3/2$, hence $p^2c<1$
by the arithmetic--geometric mean inequality. Its optimally dilated
energy per unit mass is strictly below that of every ball, and therefore
below that of every collection of balls with additive perimeter and
nonnegative cross interactions. The argument does not require the
infimum of the energy per unit mass over all masses to be attained.
\end{remark}

\subsection{A second minimizer and its geometry}
There is one more difficulty at $\eta=\ee(n)$. Even if a sequence
minimizing the quotient in \eqref{eq:threshold} converges to a set,
how do we know that this set is different from a ball?
In Section~\ref{sec:local} we use the strict local minimality of the
ball at a parameter strictly between $\ee(n)$ and $\eloc$. It keeps
all sets with quotient close to $\ee(n)$ a positive distance from
the translates of the ball. Lemma~\ref{lem:binding} then gives the
second minimizer.

Fix $0<a<1/2$ and let $\ee(n)\le\eta\le a/\log n$. Suppose
that a minimizer $A$ different from a ball is convex
and write $\delta=p(A)-1$. How much can the interaction
decrease if $\delta$ is small? For a convex set the
Newtonian energy can be written as an integral of the cubes of the
lengths of its chords. Comparing these integrals for the set and
for the ball we deduce from Lemma~\ref{lem:convex-energy} that
\[
 \delta\le\eta\,d_C(A)\quad\Longrightarrow\quad
 \delta\le\exp\left(-\frac{1-o(1)}{2\eta}\right)
 \qquad(n\to\infty,\ \eta\le a/\log n).
\]
We use this estimate in two different ways. If $n\eta\le9$ the
deficit is exponentially small in $n$. Transport to the ball and
a test in the Dirichlet principle then give $d_C(A)\le C\sqrt n\,\delta$,
which contradicts $\delta\le\eta d_C(A)$. If $n\eta>9$, the assumption
$\eta\le a/\log n$ with $a<1/2$ gives $n\delta\to0$. In this case
the mean displacement in transporting the set, centered at its
barycenter, to the ball is $O(\sqrt\delta)=o(1/\sqrt n)$. By convexity
this implies $|B_h\setminus A|/|B_h|\to0$ for every fixed $0<h<1$.
The relative estimate is important since $|B_{1/2}|/\omega_n=2^{-n}$.
We can now remove $A\cap B_{1/2}$ and restore the volume by a dilation.
For $n\eta>9$ the decrease in interaction pays for the new boundary,
contradicting minimality. The argument is given in Section~\ref{sec:convex}.

At $\eta\ge\beta_n$ the comparison with a shell gives a decrease in
interaction bounded away from zero as $n\to\infty$. To see why this
requires a definite increase in perimeter, we write the Newtonian
energy in terms of Gaussian convolutions of $\1_A$. We estimate the
perimeter of their level sets by isoperimetry. The choice of a
weight in the coarea formula then gives a lower bound for the
interaction in terms of $p(A)$, see Section~\ref{sub:perimeter}.

For large $n$ we use this estimate at $\beta_n$ and the concavity
of $e$ to show that $\eta^{-1/3}e(\eta)$ decreases strictly on
$(0,W_n]$. Thus each part of a split costs more per unit mass
than the whole drop, see Section~\ref{sub:binding-extension}.

\subsection{The lower bound for arbitrary sets}
The preceding comparisons do not give a lower bound for $\ee(n)$.
To see the difficulty, consider a set obtained by removing a very
small part of a ball. Even for a concentric cavity the two deficits
in \eqref{eq:threshold} may be exponentially small. An error depending
only on the volume of the ball would therefore be too large.

In Sections~\ref{sec:orbit} and~\ref{sec:fill} we first prove the
corresponding inequality on $\Sn$ for caps of small opening. We
compare a set with the cap of the same measure centered in the
direction of the set's barycenter (with an arbitrary center when
that barycenter vanishes). Varying the set by conformal maps allows
us to estimate the interaction in terms of the distribution of the
mass missing from the cap. The estimate is strongest when this mass
is close to the boundary. To control the part farther inside we
compare the set with the one obtained by filling the part of the cap
above a suitable latitude. Comparing the change in the perimeter
deficit with the interaction added leads us again to the function
$2/(h(1-h))$ of \eqref{eq:fixedh}, whose minimum $8$ gives the
constant. An averaging argument then selects the latitude. The estimates
are uniform as the radius goes to zero, which enables us to pass
to the Euclidean problem.

\subsection{The choice of the radius for other kernels}
With $\alpha=n-\lambda$, we still have to compute the interaction of two
concentric balls. There is a useful way of writing this integral.
If $Z$ has beta distribution with parameters $\lambda/2$ and
$1+\alpha/2$, then for $0<s\le1$
\[
 M(s):=\frac{\alpha}{n\omega_n|B_s|}
       \int_{B_s}\int_B|x-y|^{-\lambda}\dd y\dd x
       =\E(1-s^2 Z)^{\alpha/2}.
\]
We prove this formula in Section~\ref{sec:riesz} and set $\kappa_{n,\alpha}=M(1)$.
For $\alpha$ fixed, $Z\to1$ in probability. Hence for $h\in(0,1)$
fixed, the factor $M(h/R)$ tends to $(1-h^2)^{\alpha/2}$. This is
the origin of the denominator in the limiting minimization
problem \eqref{eq:rieszfixed}.
As in the Newtonian case a different choice, $h=\mathrm e^{-L/n}$ with $L$
large and fixed, gives an improvement at $\beta_{n,\lambda}$ bounded
away from zero as $n\to\infty$. The Lipschitz bound on $e$ and
Section~\ref{sec:binding} then give the interval of existence.

When both $\alpha$ and $\lambda$ tend to infinity, the choice
$h=\sqrt{n/(\alpha\lambda)}$ is asymptotically optimal. Indeed we can first
maximize $s(1-s^2 Z)^{\alpha/2}$ for each value of $Z$ to bound
$sM(s)$ from above, and then use Jensen's inequality at
$s=\sqrt{n/(\alpha\lambda)}$ for the reverse bound. We obtain
\[
 \esh(n,\lambda)\sim\frac{\kappa_{n,\alpha}}2
           \sqrt{\frac{\mathrm e\alpha\lambda}{n}} .
\]
In particular, for $\lambda\to\infty$ with $\lambda\le(\log n)^2$,
we have $\kappa_{n,\alpha}\sim2^{-\lambda/2}$ and
$\beta_{n,\lambda}\sim2(\log 2)/n$. Thus the quotient of the two
thresholds is asymptotic to
$n\sqrt{\mathrm e\lambda}\,2^{-\lambda/2}/(4\log 2)$, which explains
the value of $L_n$. To show that the thresholds cross only once we
use the logarithmic convexity in $\lambda$ of
$(D_\lambda(B)-D_\lambda(A))/\lambda$ for each fixed $A$ different
from a ball. This allows us to compare the slopes near $L_n$
without differentiating the optimal radius.

The case $\alpha\to0$ requires a separate
estimate, since the interaction deficit can then tend to zero.
Keeping the difference $1/\kappa_{n,\alpha}-1$ in the computation
gives $\esh(n,\lambda)\sim(n^{\alpha/2}-1)^{-1}$, also when
$\alpha\log n\to0$.

\section{The radial problem}\label{sec:radial}

We return to the Newtonian interaction, with $n\ge3$ and $|A|=\omega_n$.
We first fix the outer radius and compare the possible cavities. A radial
set is invariant, up to null sets, under rotations about some point.
We also consider sets $A\subset B_R$ for which the interior $BV$
trace of $\1_A$ is one $\Ha^{n-1}$-almost everywhere on $\partial B_R$.
We call this condition full interior trace. It does not require
$A$ to contain a neighborhood of the sphere in $B_R$. The center and radius of the containing ball are free,
and there is no restriction on the number, shape or position of the
cavities.

\subsection{Comparison at a fixed outer radius}
\begin{proposition}[Reduction to one shell]\label{prop:reduction}
In either class every minimizer of $\F_\eta$, $\eta>0$, is a ball or a
concentric shell. For fixed $R$, the shell $A_h$, $h^n=R^n-1$, minimizes
both terms separately and is the unique minimizer of the interaction.
\end{proposition}
\begin{proof}
A radial set of finite perimeter and finite positive measure has an
outermost boundary sphere. Indeed its radial indicator has locally
bounded variation on $(0,\infty)$. By polar integration each jump at
$r$ contributes $n\omega_nr^{n-1}$ to the perimeter. Thus there
are only finitely many jumps above each positive radius. The radial
indicator vanishes on the final interval since the set has finite
measure. On the preceding interval it is one, so the set has full
interior trace on its outermost sphere.

Let $A\subset B_R$ have full interior trace on $\partial B_R$. Its
complement in $B_R$ has trace zero and volume $\omega_n h^n$. The trace
formula and isoperimetry give
\[
 P(A)=P(B_R)+P(B_R\setminus A)\ge P(B_R)+P(B_h)=P(A_h).
\]
To compare the interactions we use only that $A\subset B_R$. Set
$g=\1_A-\1_{A_h}$. Expanding the quadratic energy and using $\int g=0$
gives
\[
 \CE(A)-\CE(A_h)=\tfrac12\int_{\R^n}|\nabla(-\Delta)^{-1}g|^2\dd y
      +\int_{B_R}\big(U_{A_h}(y)-U_{A_h}(h)\big)g(y)\dd y .
\]
Here $U_{A_h}(h)$ is the value of the potential at radius $h$.
By \eqref{eq:newton}, $U_{A_h}=U_{B_R}-U_{B_h}$ is constant for
$|y|\le h$ and decreases as a function of $|y|$ for $h<|y|<R$.
Thus $U_{A_h}-U_{A_h}(h)$ vanishes on $B_h$ and is nonpositive on
$B_R\setminus B_h$, where $g\le0$, so the second term is nonnegative.
The first term vanishes only for $g=0$. This proves the claimed
uniqueness at fixed $R$ and the reduction in both classes.
\end{proof}

\subsection{The radial transition}
Put $x=h/R$ and $z=x^n$, so that $R=(1-z)^{-1/n}$. We write $p(x)$ and
$c(x)$ for the normalized perimeter and interaction of the shell.
From \eqref{eq:shell} we get
\begin{equation}\label{eq:pc}
 p(x)=\frac{1+x^{n-1}}{(1-z)^{1-1/n}},\qquad
 c(x)=\frac{1-[1+n(1-x^2)/2]z}{(1-z)^{1+2/n}}.
\end{equation}
For $0<x<1$ we set
\begin{equation}\label{eq:Q}
 N=n-2-nx^2+2x^n,\qquad
 Q(x)=\frac{2(n-1)(1+x)(1-z)^{3/n}}{(n+2)xN},\qquad
 \rho(x)=\frac{p(x)-1}{1-c(x)} .
\end{equation}
The quotient $\rho$ gives the value of $\eta$ at which a shell and the
ball have the same energy. We will use $Q$ to locate the stationary
shells and to show that only one shell can have the same energy as the ball at the
transition.

\begin{theorem}[Radial transition]\label{thm:radial}
The function $\rho$ attains its minimum at a unique point
$x_*\in(0,1)$. Write
$\erad(n)=\rho(x_*)=Q(x_*)$. In both classes of Proposition~\ref{prop:reduction}
the minimizers, up to translations, are as follows.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $0\le\eta<\erad(n)$, only the ball minimizes.
\item At $\eta=\erad(n)$ the only minimizers are the ball and the
shell at $x_*$.
\item If $\eta>\erad(n)$, only the shell at the larger root of $Q(x)=\eta$
minimizes.
\end{enumerate}
Moreover,
\begin{equation}\label{eq:radial}
 \erad(n)<\beta_n\ \Longleftrightarrow\ n\ge15,\qquad
 x_*=\tfrac12+\frac{1}{18n}+O(n^{-2}),\qquad
 \erad(n)=\frac8n-\frac{8}{3n^2}+O(n^{-3}).
\end{equation}
\end{theorem}

\begin{proof}
We have $N>0$ on $(0,1)$ since $N(1)=0$ and
$N'=-2nx(1-x^{n-2})<0$. Differentiating \eqref{eq:pc} gives
\[
 p'=\frac{(n-1)x^{n-2}(1+x)}{(1-z)^{2-1/n}},\qquad
 -c'=\frac{(n+2)x^{n-1}N}{2(1-z)^{2+2/n}},\qquad Q=\frac{p'}{-c'}.
\]
In particular $c'<0$, and for $0<x<1$ we have
\[
 (p+\eta c)'=(-c')(Q-\eta),\qquad
 p+\eta c-(1+\eta)=(1-c)(\rho-\eta).
\]

\smallskip\noindent\emph{The stationary shells.}
Since $N\to n-2$ at zero and $N\sim n(n-2)(1-x)^2$ at one, $Q$
diverges at both endpoints. To count its critical points we multiply
$(\log Q)'$ by the positive factor $x(1+x)(1-z)N$ and obtain
\[
\begin{aligned}
 &-(n-2)+3nx^2+2nx^3-(4n-2)x^n-(5n-6)x^{n+1}\\
 &\hspace{35mm}{}+nx^{n+3}+(2n-4)x^{2n}+(2n-6)x^{2n+1}.
\end{aligned}
\]
The coefficients have at most three sign changes, also when $n=3$
after collecting terms of the same degree. At $1$ the leading term
is $(4n-6)n(n-2)(1-x)^2$. The polynomial is negative at zero and
positive just to the left of $1$. Its double zero at $1$ accounts for
two of the three positive roots allowed by Descartes' rule, counted with
multiplicity. Thus $Q$ decreases and then increases, with a unique
minimum at some $x_0\in(0,1)$.

\smallskip\noindent\emph{Comparison with the ball.}
To pass from the stationary points to the transition, we set
\[
 H=(1-c)Q-(p-1),\qquad H'=(1-c)Q',\qquad
 \rho'=\frac{-c'}{(1-c)^2}H.
\]
At zero we have $Q=O(x^{-1})$, $1-c=O(x^n)$ and $p-1=O(x^{n-1})$,
so $H(0+)=0$. At one the numerator of $c$ in \eqref{eq:pc} vanishes
to second order. Thus $c$ has order $(1-x)^{1-2/n}$ and tends to
zero. The order of $p$ is $(1-x)^{1/n-1}$, whereas the order of $Q$
is $(1-x)^{3/n-2}$. Since
$3/n-2<1/n-1$, it follows that $H(1-)=+\infty$. Now $H$ is strictly
decreasing on $(0,x_0)$ and strictly increasing on $(x_0,1)$. It has
exactly one zero $x_*>x_0$, and $\rho$ decreases to its minimum there
and then increases. At this zero, $\rho(x_*)=Q(x_*)$.

For $\eta=0$ assertion (i) is the isoperimetric inequality with its
equality case. For $0<\eta<\erad(n)$ every shell with $x>0$ costs
more than the ball.
At $\eta=\erad(n)$ there is equality precisely at $x_*$. For
$\eta>\erad(n)$ the shell at $x_*$ already costs less than the ball.
There are then two roots of $Q(x)=\eta$. The sign of $(p+\eta c)'$
shows that the smaller is a local maximum and the larger is the only
interior local minimum. Since $p+\eta c\to\infty$ as $x\uparrow1$,
this minimum is the unique minimizer.

\smallskip\noindent\emph{The cutoff in dimension and the large-$n$ limit.}
We need a bound on $Q$ that holds even near the endpoints. Observe that
\[
 (n-2)(1-x^2)(1-z)-N=x^2[2-nx^{n-2}+(n-2)x^n]>0,
\]
since the bracket decreases to zero on $(0,1)$. As $3/n\le1$,
\begin{equation}\label{eq:qbound}
 Q(x)>\frac{2(n-1)}{(n^2-4)x(1-x)}\ge\frac{8(n-1)}{n^2-4}.
\end{equation}
For every $n\ge3$ we have
\[
 \beta_n\le 2^{3/(2n)}/2<\frac1{2(1-21/(20n))}.
\]
These inequalities follow by the arithmetic--geometric mean
inequality, $\log2<7/10$ and $\mathrm e^u<(1-u)^{-1}$ for $0<u<1$.
For $3\le n\le14$ we also have
$1/[2(1-21/(20n))]<8(n-1)/(n^2-4)$ by the identity
\[
 16(n-1)(n-21/20)-n(n^2-4)=n(n-2)(14-n)+(84-4n)/5>0.
\]
For $n\ge15$, the shell with $h=1/2$ gives $\erad(n)<\beta_n$ by
\eqref{eq:half} and the comparison following it.

The half-radius test gives $\limsup_{n\to\infty} n\erad(n)\le8$.
Applying the first bound of \eqref{eq:qbound} at $x_*$ shows that
$x_*(1-x_*)\to1/4$, so $x_*\to1/2$. We can therefore expand
\eqref{eq:pc} in $z$ on a fixed compact neighborhood of $1/2$. The
coefficients of $z$ in $p-1$ and $1-c$ are respectively
$1+1/x-1/n$ and $n(1-x^2)/2-2/n$. After division by $z$ the errors,
including after one differentiation in $x$, are exponentially small
there. Thus for some $\theta<1$,
\[
 n\rho(x)=\frac{2(1+1/x-1/n)}{1-x^2-4/n^2}+O(\theta^n)
\]
in $C^1$ on that neighborhood. The equation $\rho'(x_*)=0$ gives
\[
 3x_*^2+2(1-1/n)x_*^3=1-4/n^2+O(\theta^n).
\]
The derivative of the left-hand side at $1/2$ is $9/2+O(n^{-1})$.
Its value there is $1-1/(4n)$, which first gives
$x_*-1/2=O(n^{-1})$ and then $x_*-1/2=1/(18n)+O(n^{-2})$.
The derivative of the displayed approximation to $n\rho$ at $1/2$
is $O(n^{-1})$. Replacing $x_*$ by $1/2$ in its evaluation therefore
changes $n\rho(x_*)$ by $O(n^{-2})$. This yields the expansion of
$\erad(n)$ in \eqref{eq:radial}.
\end{proof}

\subsection{The shell bound at energy \texorpdfstring{$1+\beta_n$}{1 + beta(n)}}
Recall the definition of $U_n$ in Section~\ref{sub:existence}.
We take $n\ge15$ and write $U_n$ in the variable $x=h/R$, which
ranges over $[0,1)$ as $h$ ranges over $[0,\infty)$.
\begin{equation}\label{eq:U}
 U_n=\max_{0\le x<1} V_n(x),\qquad
 V_n(x)=\frac{1+\beta_n-p(x)}{c(x)}.
\end{equation}
Here $V_n(0)=\beta_n$ and $V_n(1-)=-\infty$. Since the shell at
$x_*$ has strictly smaller energy than the ball at $\beta_n$, we have
$V_n(x_*)>\beta_n$. In particular the maximum is interior and
$U_n>\beta_n$.

At $\eta=U_n$ every shell satisfies $p+U_nc\ge1+\beta_n$, with
equality at a maximizer of $V_n$. Any such shell minimizes the radial
problem and has strictly smaller energy than the ball. Thus Theorem~\ref{thm:radial} gives a
unique maximizer $x_+>x_*$. It is characterized on this interval by
$Q(x_+)=V_n(x_+)$. Indeed,
\[
 V_n'=\frac{-c'}{c}(V_n-Q),\qquad [c(V_n-Q)]'=-cQ'<0
 \quad\text{on }(x_*,1).
\]

\begin{proposition}\label{prop:U}
Let $s_0$ denote the positive root of $s=5(1-\mathrm e^{-s})$. Then
\[
 -n\log x_+=s_0+O(n^{-1}),\qquad U_n=\frac5{2s_0}+O(n^{-1}).
\]
\end{proposition}
\begin{proof}
We look for the maximizing shell on the scale where the removed
fraction $h^n$ of the reference volume is of order one. Write
$x=\mathrm e^{-s/n}$, so that $z=\mathrm e^{-s}$ and
$h^n=1/(\mathrm e^s-1)$. By \eqref{eq:pc} and
$\beta_n=1/2+O(n^{-1})$, on compact subintervals of
$s>0$ we have
\[
 p\longrightarrow 1+\frac2{\mathrm e^s-1},\qquad
 c\longrightarrow 1-\frac{s}{\mathrm e^s-1},\qquad
 V_n\longrightarrow G(s):=\frac12+\frac{s-4}{2(\mathrm e^s-1-s)} .
\]
The errors are $O(n^{-1})$ in $C^1$. Indeed the denominator
$1-\mathrm e^{-s}$ stays away from zero there, and
$n(1-\mathrm e^{-2s/n})/2=s+O(n^{-1})$ in $C^1$. The limiting value of $c$
is positive there as well.

The derivative of $G$ has the sign of $(5-s)\mathrm e^s-5$. This expression
increases on $(0,4)$ from zero and then decreases, giving a unique
positive zero $s_0\in(4,5)$, which is simple. For large $n$, both
$\mathrm e^{-4/n}$ and $\mathrm e^{-5/n}$ exceed $x_*$. The opposite
signs of the $s$-derivative of $V_n(\mathrm e^{-s/n})$ at $4$ and $5$
locate the maximum between those values of $s$, since $x_+$ is the
only critical point of $V_n$ on $(x_*,1)$. By the $C^1$ error
bound and the simple zero, $-n\log x_+=s_0+O(n^{-1})$. Evaluating
at $s_0$ and using $\mathrm e^{s_0}-1=s_0/(5-s_0)$ gives
$G(s_0)=5/(2s_0)$ and the estimate for $U_n$.
\end{proof}

In Table~\ref{tab:values} we compare the masses given by the optimal
shells at $x_*$ and $x_+$. As $n\to\infty$ the inner radius of the
first shell tends to $1/2$ and $-n\log x_+$ tends to $s_0$. These
limits are the two choices in Figure~\ref{fig:choices}.

\begin{table}[!htbp]
\centering
\caption{Radial thresholds and mass ratios. The last two columns give
the upper bound $(\erad(n)/\beta_n)^{n/3}$ for $m_{\rm ball}/m_*$
and the relative increase $m_+/m_*-1$.}
\label{tab:values}
\small\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$ & $\erad(n)$ & $\beta_n$ & $U_n-\beta_n$ &
$(\erad(n)/\beta_n)^{n/3}$ & $m_+/m_*-1$\\
\midrule
15 & 0.534139 & 0.535744 & $3.068\cdot10^{-7}$ & 0.985115 & $2.864\cdot10^{-6}$\\
16 & 0.4999986 & 0.533445 & $1.794\cdot10^{-5}$ & 0.707981 &
$1.794\cdot10^{-4}$\\
20 & 0.398648 & 0.526601 & $2.141\cdot10^{-4}$ & 0.156333 & 0.002714\\
30 & 0.265275 & 0.517598 & $8.546\cdot10^{-4}$ & 0.001250 & 0.016633\\
50 & 0.159273 & 0.510494 & $1.696\cdot10^{-3}$ & $3.708\cdot10^{-9}$ & 0.056846\\
100 & 0.079776 & 0.505223 & $2.522\cdot10^{-3}$ & $1.904\cdot10^{-27}$ & 0.180528\\
\bottomrule
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\footnotesize
The values are rounded. We bisected the interior zero of $H$ in the
proof of Theorem~\ref{thm:radial} and then the zero of
$p+cQ-1-\beta_n$ on $(x_*,1)$, using extended precision to resolve
$1-c$. The proofs of the strict comparisons are analytic.
\end{minipage}
\end{table}
\FloatBarrier

\section{Local minimality and the unrestricted transition}\label{sec:local}

The radial comparison tests only changes in the radii. To decide
whether the ball and the stationary shells are local minimizers
among all sets, we must also allow
the two spheres of a shell to deform independently. For the ball the
second-variation threshold follows from Figalli, Fusco, Maggi, Millot
and Morini \cite[Theorem~7.1 and Proposition~7.4]{FFMMM} with $s=1$
and $\alpha=2$. We recover it in our normalization and use the same
spherical harmonics to treat the shell.

\subsection{The second variation at the ball and the shell}
\begin{proposition}[Stability of the ball and of the shells]\label{prop:local}
Let $n\ge3$ and $\eloc=(n+1)/(2(n-2))$, and write
$\alpha_{\mathrm F}(A)=\inf_{y\in\R^n}|A\mathbin\triangle(B+y)|/\omega_n$
for the Fraenkel asymmetry. For $0\le\eta<\eloc$ the ball is a strict
volume-constrained $L^1$ local minimizer up to translations. More
precisely, there are $\delta,\kappa>0$ depending on $n$ and $\eta$
such that
\[
 \F_\eta(A)\ge1+\eta+\kappa\alpha_{\mathrm F}(A)^2
\]
for every set $A$ of volume $\omega_n$ with
$\alpha_{\mathrm F}(A)<\delta$. The same holds for any shell with
$Q(x)=\eta<\eloc$ and $Q'(x)>0$, with constants for that shell,
its energy as the reference value and the normalized $L^1$ distance
to its translates as the asymmetry.
In particular, for $n\ge15$ both the ball and the radially minimizing
shell at $\beta_n$ are strict local minimizers up to translations.
For $\eta>\eloc$ the ball is unstable.
\end{proposition}
\begin{proof}
We use $P+\Lambda\CE=n\omega_n\F_\eta$, where
$\Lambda=\eta n(n^2-4)$. On a shell the first-variation density is
constant on each boundary component. Along a radial variation that
preserves volume, the speeds have opposite signs in the respective
outward normal directions of the set. Their integrals over the two
spheres sum to zero. Stationarity in this direction therefore makes
the two density values equal, so a radially stationary shell is
stationary for all volume-preserving variations.

For $\eta=0$ the quantitative isoperimetric inequality \cite{FMP}
gives the estimate for the ball. For $\eta>0$ the exponent $n-2$ is
strictly below $n-1$, so we may use the second-variation formula of
Bonacini and Cristoferi \cite[Theorem~3.3 and Definition~3.4]{BC}.
Their interaction term with exponent $n-2$ is
$\gamma\iint_{A\times A}|y-y'|^{2-n}\dd y\dd y'$, which equals
$\Lambda\CE(A)$ for $\gamma=\Lambda/[2n(n-2)\omega_n]$. The
first-variation density is then $H+\Lambda U_A$, where
$H=\operatorname{div}_{\mathrm{tan}}\nu$ is the mean curvature of
$\partial A$ and $\nu$ is the outward unit normal.
For a smooth stationary set
$A$ and normal speed $u$ with $\int_{\partial A}u\dd S=0$, the quadratic
form for $P+\Lambda\CE$ is
\[
 \int_{\partial A}\big[|\nabla_{\mathrm{tan}}u|^2-
  |\mathrm{II}|^2u^2+\Lambda(\partial_\nu U_A)u^2\big]\dd S
 +\Lambda\iint_{\partial A\times\partial A}
   G_{\R^n}(y-y')u(y)u(y')\dd S_y\dd S_{y'},
\]
where $\mathrm dS$ denotes surface measure, $\mathrm{II}$ is the second fundamental form and
$G_{\R^n}(y)=|y|^{2-n}/[n(n-2)\omega_n]$. We will establish coercivity on
the constrained subspace orthogonal in $L^2$ to the normal components
of translations. This is the positivity used to obtain a quadratic
lower bound in the $L^1$ distance up to translations
\cite[Theorem~2.8 and Definition~3.8]{BC}.

\smallskip\noindent\emph{The ball.}
On $\partial B_a$ the single-layer operator
$u\mapsto\int_{\partial B_a}G_{\R^n}(\cdot-y)u(y)\dd S_y$
has eigenvalue $a/{(2\ell+n-2)}$ on spherical harmonics of degree $\ell$.
In fact its harmonic
extensions scale as $(r/a)^\ell$ inside and $(a/r)^{\ell+n-2}$ outside.
The interior radial derivative minus the exterior radial derivative
is the density. The common boundary value is thus $a/(2\ell+n-2)$
times the density. On the unit sphere the perimeter contributes
$\ell(\ell+n-2)-(n-1)$, and $\partial_\nu U_B=-1/n$. The coefficient
of the second variation per squared $L^2$ norm is therefore
\begin{equation}\label{eq:hessian}
 (\ell-1)\left[\ell+n-1-\frac{2\eta(n^2-4)}{2\ell+n-2}\right],
 \qquad \ell\ge1 .
\end{equation}
The constraint eliminates $\ell=0$, and $\ell=1$ gives the
translations. For $\ell\ge2$ the bracket is increasing in $\ell$,
so the first loss of positivity occurs at $\ell=2$, giving $\eloc$.
For $\eta<\eloc$ the coefficients for $\ell\ge2$ are positive and
grow quadratically in $\ell$, which gives the required coercivity.
If $\eta>\eloc$, a volume-preserving variation with a degree-two
normal speed decreases the energy.

\smallskip\noindent\emph{The shell.}
We use orthonormal harmonics on the inner and outer spheres, in that
order, with speeds measured along the outward normals of the set.
Recall that $x=h/R$ and $z=x^n$. Put $k=(\ell-1)(\ell+n-1)$
and $d=2\ell+n-2$. By \eqref{eq:newton},
$\partial_\nu U_{A_h}$ is zero on $\partial B_h$ and equals
$-R(1-z)/n$ on $\partial B_R$. The single-layer potential of a
harmonic on $\partial B_R$, restricted to $\partial B_h$, gains the
factor $x^\ell$ from its interior harmonic extension and the factor
$x^{(n-1)/2}$ from the change of $L^2$ normalization.
Thus the block for each harmonic of degree $\ell$ is
\begin{equation}\label{eq:block}
 \begin{pmatrix} k/h^2&0\\ 0&k/R^2-\Lambda R(1-z)/n\end{pmatrix}
 +\frac{\Lambda R}{d}
 \begin{pmatrix} x & x^{\ell+(n-1)/2}\\
 x^{\ell+(n-1)/2} & 1\end{pmatrix}.
\end{equation}

For $\ell=0$ the volume constraint leaves one direction. We vary the
radii by $h(t)^n=h^n+t$ and $R(t)^n=R^n+t$, so that
$R(t)^n-h(t)^n=1$. For small $|t|$ this variation is generated by
the field $y\mapsto y/(n|y|^n)$ multiplied by a smooth cutoff of
compact support in $\R^n\setminus\{0\}$ equal to one near both spheres.
For $x(t)=h(t)/R(t)$ we have $\dot x=x(h^{-n}-R^{-n})/n>0$ at $t=0$.
Since $(p+\eta c)'=(-c')(Q-\eta)$ and $Q(x)=\eta$, the term
containing $\ddot x$ vanishes. Thus \cite[(3.3)]{BC} identifies
the quadratic form in this direction with
\[
 n\omega_n(p+\eta c)''(x)\dot x^2
 =n\omega_n(-c'(x))Q'(x)\dot x^2 .
\]
This mode is therefore positive if $Q'(x)>0$. The strict condition excludes the
minimum point $x_0$ of $Q$. At $\eta=Q(x_0)$ the radial energy
derivative is positive on both sides of $x_0$, so a slight decrease
of $x$ lowers the energy. For $\ell=1$ we have $k=0$ and $d=n$, so
\eqref{eq:block} becomes
\[
 \frac{\Lambda R}{n}
 \begin{pmatrix}
  x & x^{(n+1)/2}\\
  x^{(n+1)/2} & x^n
 \end{pmatrix}.
\]
Its determinant vanishes and the block is positive semidefinite of
rank one. Its kernel is spanned by $(-x^{(n-1)/2},1)$, corresponding
to the opposite normal speeds of a common translation.

For $\ell\ge2$, we minimize the quadratic form over the inner speed
with the outer speed fixed. The first diagonal entry in
\eqref{eq:block} is positive. Dropping $k/h^2$ from the denominator
of the Schur complement gives a lower bound. After multiplying by
$R^2$ this lower bound is
\[
 k-\Lambda R^3\frac{1-z}{n}
   +\Lambda R^3\frac{1-x^{2\ell+n-2}}{d}
 \ \ge\ k-\frac{2\eta(n^2-4)(\ell-1)}d(1-z)^{1-3/n} .
\]
Here $1-x^{2\ell+n-2}\ge1-z$ and $R^3=(1-z)^{-3/n}$. Since
$(1-z)^{1-3/n}\le1$, the last expression is at least the coefficient
\eqref{eq:hessian} for the ball, which is positive under $\eta<\eloc$.

We use the full $H^1(\partial A_h)$ norm on the constrained subspace.
The tangential gradient vanishes for speeds constant on each of the
two spheres, including the radial mode. The radial second derivative
controls that mode, and the degree-one block controls its modes
orthogonal to translations. For this fixed shell the diagonal
perimeter terms grow quadratically in $\ell$ and the interaction
terms stay bounded. The finitely many remaining blocks are positive,
so the quadratic form is coercive in the full norm.

\smallskip\noindent\emph{From the second variation to local minimality.}
Let us explain this step for the shell. The space $\widetilde H^1$
used in \cite[Theorem~2.8]{BC} is normed by the $L^2$ norm of the
tangential gradient \cite[Lemma~3.9]{BC}. On the disconnected boundary
of the shell this is a seminorm, since nonzero speeds constant on each
sphere can have mean zero. We give the normal graph argument
of \cite[Theorems~3.10 and 3.11]{BC} in coordinates which allow us
to use the full $H^1$ norm.

Write $A=A_h$ and use the normal coordinates $y=\xi+s\nu(\xi)$ in
disjoint tubular neighborhoods of the two spheres. Denote the
Jacobian by $J(\xi,s)$, with $J(\xi,0)=1$. Given a small $C^1$ normal
graph of height $\varphi$ enclosing a set $F$ of the same volume,
put
\[
 u(\xi)=\int_0^{\varphi(\xi)}J(\xi,s)\dd s,\qquad
 \int_0^{\varphi_t(\xi)}J(\xi,s)\dd s=t u(\xi),\qquad 0\le t\le1 .
\]
Then $\int_{\partial A}u\dd S=0$ and the sets $F_t$ with boundary
$X_t(\xi)=\xi+\varphi_t(\xi)\nu(\xi)$ have constant volume. Only the sum
of the two integrals of $u$ has to vanish. We may translate $F$
so that $\int_{\partial A}u\nu\dd S=0$. Indeed the derivative of
this vector with respect to the translation at $F=A$ is the
invertible matrix $\int_{\partial A}\nu\otimes\nu\dd S$. The
derivative remains close to this matrix for small $C^1$ graphs,
so the assertion follows by the implicit function theorem. The
translation has size $O(\norm{\varphi}_{C^0})$, and the new graph
height has $C^1$ norm $O(\norm{\varphi}_{C^1})$.

The sets $F_t$ are obtained by flowing with the autonomous field
\[
 Y(\xi+s\nu(\xi))=\frac{u(\xi)}{J(\xi,s)}\nu(\xi)
\]
near $\partial A$, since $J(\xi,\varphi_t)\dot\varphi_t=u$.
The field has divergence $J^{-1}\partial_s u=0$ in the tubes and
normal component $u$ on $\partial A$. We extend it to $\R^n$ by a
cutoff which equals one near the region swept by the graphs, so
that the sets $F_t$ do not change. Write
$\mathcal E(t)=(P+\Lambda\CE)(F_t)$.
By \cite[Theorem~3.3 and (3.3)]{BC}, using smooth approximations of
$u$ of mean zero, $\mathcal E''(0)$ equals the quadratic form above evaluated
at $u$. Also $\mathcal E'(0)=\int_{\partial A}(H+\Lambda U_A)u\dd S=0$ since
$H+\Lambda U_A$ is constant and $u$ has mean zero.

Along this path $\mathcal E''(t)$ differs from its value at $t=0$ by
$o(1)\norm{u}_{H^1}^2$, uniformly in $t$ as $\norm{\varphi}_{C^1}\to0$.
For the perimeter this follows by
writing the area element as a smooth function of
$\xi,tu,t\nabla_{\rm tan}u$.
For the interaction, the choice of coordinates gives
\begin{align*}
 \frac{\mathrm d^2}{\mathrm d t^2}\CE(F_t)
 &=\iint_{\partial A\times\partial A}
       G_{\R^n}(X_t(\xi)-X_t(\xi'))u(\xi)u(\xi')\dd S_\xi\dd S_{\xi'}\\
 &\quad+\int_{\partial A}
  \frac{\nabla U_{F_t}(X_t(\xi))\cdot\nu(\xi)}{J(\xi,\varphi_t(\xi))}
  u(\xi)^2\dd S_\xi .
\end{align*}
Indeed the first derivative is
$\int_{\partial A} U_{F_t}(X_t(\xi))u(\xi)\dd S_\xi$.
One can first differentiate with a regularized kernel. The integrals
near the diagonal are uniformly small since $|\xi-\xi'|^{2-n}$ is
integrable on each sphere. Moreover $X_t$ distorts distances by a
factor $1+o(1)$, so the change of kernel in the double integral is
bounded by $o(1)|\xi-\xi'|^{2-n}$. By integration in either variable
the error is $o(1)\norm{u}_{L^2}^2$. In the second term we use uniform
convergence of the gradients of the potentials, which follows from
local integrability of $|\nabla G_{\R^n}|$ and
$|F_t\mathbin\triangle A|\to0$.

By coercivity at $t=0$ and the uniform error bound,
$\mathcal E''(t)\ge2c_0\norm{u}_{H^1}^2$ for some $c_0>0$ when the graph is
sufficiently small. Since $\mathcal E'(0)=0$, Taylor's formula gives
\[
 \mathcal E(1)-\mathcal E(0)=\int_0^1(1-t)\mathcal E''(t)\dd t
 \ge c_0\norm{u}_{H^1}^2 .
\]
This controls $|F\mathbin\triangle A|^2=(\int_{\partial A}|u|\dd S)^2$
after the translation, and hence the squared $L^1$ distance up to
translations in \cite[Theorem~3.11 and \S4]{BC}. In particular we
have the normal graph estimate for $W^{2,q}$-small graphs with
$q>n-1$. The passage
from this estimate to arbitrary $L^1$-close competitors is exactly
the argument of \cite[\S4, proof of Theorem~2.8]{BC}. The same
reasoning applies to the ball with just one boundary sphere.

Finally $\beta_n<1/[2(1-21/(20n))]<\eloc$ for $n\ge3$. The first
bound was proved in the radial comparison, and the second follows
from $3>21(n+1)/(20n)$. For $n\ge15$ the radially minimizing shell
at $\beta_n$ is on the increasing branch of $Q$ by
Theorem~\ref{thm:radial}. Thus both the ball and this shell are strict
local minimizers at $\beta_n$.
\end{proof}

\subsection{Coexistence and loss of differentiability}
Let $\mathcal M_\eta$ denote the minimizers at the reference volume
and recall that $\alpha_{\mathrm F}$ denotes the Fraenkel asymmetry.
Fix $\beta_n<\eta_0<\eloc$. By Proposition~\ref{prop:local} there are
$\delta,\kappa>0$ depending on $n,\eta_0$ such that
\begin{equation}\label{eq:local}
 d_P(A)\ge\eta_0d_C(A)+\kappa\alpha_{\mathrm F}(A)^2
 \qquad(\alpha_{\mathrm F}(A)<\delta).
\end{equation}
For every non-ball set $A$ of volume $\omega_n$ we have
$0<d_C(A)\le1$. If $\alpha_{\mathrm F}(A)<\delta$,
\eqref{eq:local} gives $d_P(A)/d_C(A)\ge\eta_0$. If
$\alpha_{\mathrm F}(A)\ge\delta$, the quantitative isoperimetric inequality
\cite{FMP} gives $d_P(A)\ge c(n)\delta^2$ for some $c(n)>0$.
Hence
\[
 \ee(n)\ge\min\{\eta_0,c(n)\delta^2\}.
\]
Consequently $\ee(n)>0$.

\begin{proof}[Proof of Theorem~\ref{thm:exist}]
Suppose $n\ge15$ and set $\eta_*=\ee(n)$. By Theorem~\ref{thm:main},
$\eta_*<\beta_n$. By \eqref{eq:U},
the shell at $x_+$ costs $1+\beta_n$ at $U_n>\beta_n$ and strictly
less for every $\eta<U_n$. Hence Lemma~\ref{lem:binding} gives
compactness up to translations and existence for each $\eta\in[0,U_n)$.
At $U_n$ we have $e(U_n)\le1+\beta_n<1+U_n$. The same lemma gives
strict binding at this endpoint and, by its last assertion, compactness
up to translations and existence in a neighborhood of $U_n$.
Proposition~\ref{prop:U} gives
the estimate of $U_n$. For $\eta_*<\eta\le U_n$, the ball does not minimize by
the definition of $\eta_*$.

At $\eta_*$ the ball is a minimizer. To obtain a second one we take a
sequence $A_j$ minimizing the ratio $d_P/d_C$. For large $j$ its
ratio is less than $\eta_0$, so by \eqref{eq:local} we have
$\alpha_{\mathrm F}(A_j)\ge\delta$. Since $0<d_C(A_j)\le1$,
\[
 \F_{\eta_*}(A_j)-(1+\eta_*)
   =d_C(A_j)\left(\frac{d_P(A_j)}{d_C(A_j)}-\eta_*\right)\longrightarrow0 .
\]
Thus this sequence minimizes $\F_{\eta_*}$ in the limit. The binding
criterion gives $L^1$ convergence of a subsequence up to translations.
By continuity of the interaction and lower semicontinuity of the
perimeter the limit is a minimizer. The Fraenkel asymmetry is invariant
under translations, and the triangle inequality gives
\[
 |\alpha_{\mathrm F}(A)-\alpha_{\mathrm F}(A')|
 \le |A\mathbin\triangle A'|/\omega_n .
\]
Thus the limit has $\alpha_{\mathrm F}\ge\delta$ and is a non-ball.
Its ratio is $\eta_*$, and the
convergence of the energies and interactions also gives convergence of
the perimeters.

It remains to identify the slopes of $e$ at the transition. We have
$e(\eta)=1+\eta$ to the left of $\eta_*$. To the right, each
$A\in\mathcal M_{\eta_*}$ gives the upper bound $c(A)$ on the
difference quotients. The minimum of $c$ over $\mathcal M_{\eta_*}$
is attained by compactness up to translations and continuity. For the
reverse inequality, let $\eta_j\downarrow\eta_*$ with $\eta_j\le U_n$
and take minimizers $A_j$ at $\eta_j$. By continuity of $e$ and the
bound $c\le1$,
$\F_{\eta_*}(A_j)\to e(\eta_*)$. Also
\[
 e(\eta_j)-e(\eta_*)\ge(\eta_j-\eta_*)c(A_j).
\]
By compactness up to translations a subsequence of $A_j$ converges in
$L^1$ to a minimizer at $\eta_*$. Continuity of $c$, and strict
rearrangement for the non-ball minimizer, give
\begin{equation}\label{eq:slopes}
 e'_-(\eta_*)=1,\qquad
 e'_+(\eta_*)=\min_{A\in\mathcal M_{\eta_*}}c(A)<1 .
\end{equation}
\end{proof}

\begin{remark*}
Let $n\ge15$ and set $\eta_*=\ee(n)$. For $0\le\eta\le\eta_*$ and
every set $A$ of volume $\omega_n$, the definition of $\eta_*$ gives
the sharp deficit estimate
\begin{equation}\label{eq:sharp-deficit}
 \F_\eta(A)-(1+\eta)\ \ge\ (1-\eta/\eta_*)d_P(A).
\end{equation}
There is equality at every $\eta_*$-minimizer. The non-ball minimizer
proves sharpness, and for $\eta<\eta_*$ every non-ball has $d_P>0$
and strictly larger energy than the ball.
\end{remark*}

\subsection{The perimeter at and above the two-ball threshold}\label{sub:perimeter}

Let us compare the perimeter of a minimizer with the sum of the
perimeters of two balls of half the mass. The inequality $p\le2^{1/3}$
is a hypothesis of \cite[Lemma~1.2]{DL} for minimizers above the
threshold in dimension three. In large dimensions we have the
following estimate for the Newtonian
interaction.

\begin{proposition}\label{prop:perimeter}
For all sufficiently large $n$, if $\eta\ge\beta_n$ and $A$ minimizes
$\F_\eta$ for the Newtonian interaction, then
\[
 p(A)>1+\frac1{6000}>2^{1/n}.
\]
\end{proposition}

We do not try to make the dimension threshold explicit. The one
given by the proof is far from optimal.

\begin{proof}
Consider the shell $S$ with ratio of the inner to the outer radius
$x=\mathrm e^{-5/n}$. By \eqref{eq:pc}, $d_P(S)\to2/(\mathrm e^5-1)$
and $d_C(S)\to5/(\mathrm e^5-1)$. Since $\beta_n\to1/2$, comparison with $S$
gives
\[
 d_C(A)\ge d_C(S)+\frac{d_P(A)-d_P(S)}{\eta}
 \ge d_C(S)-\frac{d_P(S)}{\beta_n}
 \longrightarrow\frac1{\mathrm e^5-1}>\frac1{150}.
\]
It remains to show that such a decrease in interaction requires
a definite increase in perimeter. We prove that, uniformly for sets of volume $\omega_n$ with
$p(A)\le2$,
\begin{equation}\label{eq:heatdeficit}
 d_C(A)\le\frac1{1000}+34d_P(A)+o(1)\qquad(n\to\infty).
\end{equation}
This suffices since $1/1000+34/6000=1/150$.

\smallskip\noindent\emph{The interaction and the heat kernel.}
Write $\dd\mu=\dd x/\omega_n$ on $\R^n$ and let $Z$ be a standard
Gaussian vector in $\R^n$. For $r>0$ put
\[
 g_r(x)=\E\,\1_A(x+rZ/n).
\]
We use the representation
\begin{equation}\label{eq:heatinteraction}
 c(A)=\left(1-\frac4{n^2}\right)
       \int_0^\infty r\int_{\R^n}g_r^2\dd\mu\dd r .
\end{equation}
Indeed, the integral of the heat kernel in time is the fundamental
solution of $-\Delta$. By the semigroup property and Tonelli's theorem,
\[
 \CE(A)=\frac12\int_0^\infty\int_{\R^n}
            (\mathrm e^{t\Delta/2}\1_A)^2\dd x\dd t .
\]
Taking $t=r^2/n^2$ and dividing by $\CE(B)=\omega_n/(n^2-4)$ gives
\eqref{eq:heatinteraction}.

\smallskip\noindent\emph{The level sets of the convolution.}
Fix $0<r\le5$ and write $g=g_r$ and $p=p(A)\le2$. Let $\varphi$
and $\Phi$ be the density and distribution function of a standard
normal variable and put $I=\varphi\circ\Phi^{-1}$. We use two
estimates for Gaussian convolutions, see also
\cite[(4.33) and (5.7)]{DL} in dimension three,
\begin{equation}\label{eq:heatprofile}
 \frac{|\nabla g|}{n}\le\frac{I(g)}r,\qquad
 \int_{\R^n}\frac{I(g)}r\dd\mu\le p .
\end{equation}
To see this, put $\sigma=r/n$ and $F_x=(A-x)/\sigma$. Then $0<g(x)<1$.
For any unit vector $e$ we have
$\sigma\partial_e g(x)=\E[(Z\cdot e)\1_{F_x}(Z)]$. Among sets of
Gaussian measure $g(x)$ this moment is largest on an upper half-space
in direction $e$, where it equals $I(g(x))$. For the second estimate,
let $\varphi_n$ denote the density of $Z$. By the Gaussian
isoperimetric inequality applied to $F_x$ (see, e.g., \cite{BBJ}),
\[
 I(g(x))\le\int_{\partial^*F_x}\varphi_n\dd\Ha^{n-1}
 =\sigma\int_{\partial^*A}\sigma^{-n}
       \varphi_n((y-x)/\sigma)\dd\Ha^{n-1}(y).
\]
Integration in $x$ gives \eqref{eq:heatprofile}.

Set $v(s)=\mu(\{g>s\})$ for $0<s<1$. Then
$\int_0^1v(s)\dd s=\int g\dd\mu=1$. We claim that
\[
 \int_0^1\big(v-v^{1-1/n}\big)_+\dd s=o(1)
\]
uniformly in $A$ and $r$ in the above range. On $[1/n,1]$ we have
$v\le n$, so the contribution is at most $(\log n)/n$. To deal with
the remaining levels put $\eps=1/n$. By concavity and symmetry of
$I$ we have $\min(g,\eps)\le\eps I(g)/I(\eps)$ wherever $g\le1-\eps$.
On $\{g>1-\eps\}$ we use $\mu(\{g>1-\eps\})\le1/(1-\eps)$, which
gives the second term in
\[
 \int_0^\eps v(s)\dd s=\int\min(g,\eps)\dd\mu
 \le rp\,\frac{\eps}{I(\eps)}+\frac{\eps}{1-\eps}=o(1),
\]
since $\eps/I(\eps)\le1/|\Phi^{-1}(\eps)|$ by the Gaussian tail bound.

For any Borel function $0\le f\le M$ on $(0,1)$, the first inequality
in \eqref{eq:heatprofile}, coarea and isoperimetry give
\[
 \int (M-f(g))\frac{I(g)}r\dd\mu
 \ge\int_0^1(M-f(s))v(s)^{1-1/n}\dd s .
\]
Replacing $v^{1-1/n}$ by $v$ on the right costs at most $M o(1)$.
Using the second inequality in \eqref{eq:heatprofile} we obtain
\begin{equation}\label{eq:heatweight}
 \int\left(\frac{f(g)I(g)}r-\int_0^g f(s)\dd s\right)\dd\mu
 \le M\big(p-1+o(1)\big).
\end{equation}

\smallskip\noindent\emph{The choice of the weight.}
To estimate $\int g^2\dd\mu$ we look for a weight $f$ such that
\[
 \frac{f(s)I(s)}r-\int_0^s f(u)\dd u=Cs-s^2 .
\]
Differentiating in $s$ gives $(fI/r)'=f+C-2s$. With $s=\Phi(y)$
this becomes
\[
 \frac{\mathrm d}{\mathrm d y}\big(f(\Phi(y))\varphi(y+r)\big)
      =r(C-2\Phi(y))\varphi(y+r).
\]
For $f$ to be bounded, the right-hand side must have integral zero
on $\R$. Thus we take $C=2\E\Phi(X)=2\Phi(-r/\sqrt2)$, where $X$
is normal with mean $-r$ and variance one. The last equality follows
by comparison with an independent standard normal variable. Set
\[
 f(\Phi(y))=\frac{r}{\varphi(y+r)}
       \int_{-\infty}^y(C-2\Phi(z))\varphi(z+r)\dd z .
\]
The integral equals $\operatorname{Cov}(2\Phi(X),\1_{\{X>y\}})$.
Both $2\Phi(z)$ and $\sqrt{2/\pi}\,z-2\Phi(z)$ are increasing, so
the covariance of each function of $X$ with $\1_{\{X>y\}}$ is
nonnegative. Since
$\operatorname{Cov}(X,\1_{\{X>y\}})=\varphi(y+r)$, we get
$0\le f\le r\sqrt{2/\pi}$. In particular $f(s)I(s)\to0$ as
$s\downarrow0$, and integration of the differential equation gives
the desired identity. Using \eqref{eq:heatweight} with
$M=r\sqrt{2/\pi}$ and $\int g\dd\mu=1$,
we obtain
\[
 \int g_r^2\dd\mu\ge 2\Phi(-r/\sqrt2)
        -r\sqrt{2/\pi}\,\big(d_P(A)+o(1)\big).
\]

Finally, $\int_0^\infty 2r\Phi(-r/\sqrt2)\dd r=1$ by Fubini, and
\[
 \int_5^\infty 2r\Phi(-r/\sqrt2)\dd r
 \le\frac2{\sqrt\pi}\int_5^\infty \mathrm e^{-r^2/4}\dd r
 \le\frac{4\mathrm e^{-25/4}}{5\sqrt\pi}<\frac1{1000}.
\]
We keep only $0<r\le5$ in \eqref{eq:heatinteraction}. Since
$\int_0^5 r\int g_r^2\dd\mu\dd r\le25/2$, the factor $1-4/n^2$
reduces this integral by at most $50/n^2$, which we absorb in $o(1)$.
The inequality $(125/3)\sqrt{2/\pi}<34$ then gives \eqref{eq:heatdeficit}.
\end{proof}

\subsection{Binding beyond \texorpdfstring{$U_n$}{U(n)}}\label{sub:binding-extension}

In \eqref{eq:scale} we estimated the perimeter from below by that
of the ball. How can we use Proposition~\ref{prop:perimeter} beyond
$U_n$ if we do not yet know whether a minimizer exists there?
We will see that, for large $n$, it suffices to have
$e(\eta)\le\frac32 p(A)$ with $A$ a minimizer at $\beta_n$.

The shell giving the maximum in \eqref{eq:U} has energy
$p(x_+)+U_nc_+=1+\beta_n$ at $\eta=U_n$, where $c_+=c(x_+)$.
For all sufficiently large $n$ we have
\[
 1+\beta_n<\frac32\left(1+\frac1{6000}\right)<\frac32 p(A).
\]
The first inequality follows from $\beta_n\to1/2$ and the second
from Proposition~\ref{prop:perimeter}.
Increasing $\eta$ from $U_n$ until the energy of the shell reaches
the middle value gives
\[
 W_n:=U_n+\frac{1/2+1/4000-\beta_n}{c_+}.
\]

\begin{corollary}\label{cor:binding}
For the Newtonian interaction and all sufficiently large $n$ we have
\[
 W_n=U_n+\frac{1}{4000(s_0-4)}+O(n^{-1})>U_n+\frac1{4000}.
\]
For every $0\le\eta\le W_n$ strict binding \eqref{eq:bind} holds,
minimizers exist and every minimizing sequence is precompact in
$L^1$ up to translations. For $\ee(n)<\eta\le W_n$ none of the
minimizers is a ball.
\end{corollary}

\begin{proof}
By \eqref{eq:pc} and Proposition~\ref{prop:U},
\[
 c_+=1-\frac{s_0}{\mathrm e^{s_0}-1}+O(n^{-1})=s_0-4+O(n^{-1}).
\]
Since $4<s_0<5$ and $\beta_n=1/2+O(n^{-1})$, this gives the
estimate for $W_n$.

By \eqref{eq:normal} the infimum of the energy per unit mass is
$n e(\eta)/\ell$, where $\ell=(m/\omega_n)^{1/n}$ is proportional
to $\eta^{1/3}$. It suffices to show that $\psi(\eta)=\eta^{-1/3}e(\eta)$
is strictly decreasing on $(0,W_n]$. Indeed, for $0<t<1$ this gives
\[
 e_t(\eta)=t^{1-1/n}e(\eta t^{3/n})
          =t\eta^{1/3}\psi(\eta t^{3/n})>t e(\eta).
\]
Adding the inequality for $1-t$ gives \eqref{eq:bind}, see also
Frank and Lieb \cite[proof of Proposition~4.1]{FL}.

Let $\eta_l$ be the left endpoint of either $[0,\beta_n]$ or
$[\beta_n,W_n]$ and let $A$ minimize $\F_{\eta_l}$. For $\eta_l=0$
we take $A=B$, and for $\eta_l=\beta_n$ we use Theorem~\ref{thm:exist}.
We claim that $e(\eta)\le\frac32 p(A)$ throughout the interval.
Since $e$ is nondecreasing we need only check the right endpoint.
In the first interval the shell at $x_+$ gives
\[
 e(\beta_n)\le 1+\beta_n-(U_n-\beta_n)c_+<\frac32
\]
for large $n$, as $U_n\to5/(2s_0)>1/2$ and $c_+\to s_0-4>0$.
In the second interval the same shell and Proposition~\ref{prop:perimeter}
give
\[
 e(W_n)\le\frac32\left(1+\frac1{6000}\right)<\frac32p(A).
\]

Take $0<\eta'<\eta$ in the same interval. Let $L$ be the affine
function with $L(0)=p(A)$ and $L(\eta)=e(\eta)$. Since
$e(\eta)\le p(A)+\eta c(A)$, we have
$L(\eta_l)\le p(A)+\eta_l c(A)=e(\eta_l)$. By concavity $e\ge L$
on $[\eta_l,\eta]$. In particular
\[
 \frac{e(\eta')}{e(\eta)}
 \ge \left(1-\frac{\eta'}{\eta}\right)\frac{p(A)}{e(\eta)}
       +\frac{\eta'}{\eta}
 \ge \frac{2+\eta'/\eta}{3}
 >\left(\frac{\eta'}{\eta}\right)^{1/3}
\]
by the arithmetic--geometric mean inequality. Thus $\psi$ is strictly
decreasing on $(0,\beta_n]$ and $[\beta_n,W_n]$, as desired.

At $\eta=0$ strict binding follows from isoperimetry. Compactness
and existence now follow as in the proof of Lemma~\ref{lem:binding}.
For $\eta>\ee(n)$ the ball does not minimize by \eqref{eq:threshold}.
\end{proof}

Denote by $m_W$ the mass corresponding to $W_n$. By \eqref{eq:two}
and Proposition~\ref{prop:U} we have
\[
 \log\frac{m_W}{m_+}=\frac n3\log\frac{W_n}{U_n}
 =\frac n3\log\left(1+\frac{s_0}{10000(s_0-4)}\right)+O(1).
\]
Thus $m_W/m_+$ also grows exponentially in $n$.

\section{Comparison with a spherical cap}\label{sec:orbit}

Our aim is to prove the
lower bound in Theorem~\ref{thm:main}. An estimate
of the form $d_P\ge(8/n)d_C-O(n^{-2})$ would tell us nothing even
for the example $A_{1/2}$, since both deficits are exponentially
small. We need the error to be small compared with the decrease
in interaction, however small the latter may be.

It is convenient to consider first the analogous problem on the
sphere. The advantage is that conformal transformations take caps
into caps. Thus we can vary the mass of a set and compare each of
its images with the cap of the new mass. We will also use this
freedom to fill a part of the cap which is missing from the set.
\subsection{The spherical inequality}\label{sub:sphere}
On the unit sphere $\Sn\subset\R^{n+1}$ we use the probability
measure $\dd\sigma=\dd\Ha^n/S_n$, where $S_j=\Ha^j(\mathbb S^j)$, and
put $\Ps(E)=\Ha^{n-1}(\partial^*E)/S_n$, where $\partial^*E$ denotes
the reduced boundary of $E$. Denote by $\As=-\Delta_{\Sn}$
the positive Laplacian, with inverse equal to zero on constants.
We set
\[
 \Cs(E)=\frac12\int_E\As^{-1}\1_E\dd\sigma,\qquad
 v=\sigma(E),\qquad b_E=\int_E x\dd\sigma .
\]
Thus mass, perimeter, first moment and energy are all divided by
$S_n$ with respect to the corresponding quantities defined using
area measure. Indeed $\As^{-1}\1_E$, the solution with zero mean
of the equation with right-hand side $\1_E-v$, is unchanged.

Put $t=x\cdot e$ and let $H=\{t>\tau\}$ be a cap of mass $v\in(0,1)$,
where $e$ is the direction of $b_E$ if $b_E\ne0$, and any unit
vector otherwise. We write $\tau=\cos\phi$, $r=\sin\phi$, where
$\phi$ is the opening angle of $H$. By integration in spherical
coordinates,
\[
 I(v):=\Ps(H)=\frac{n\omega_n}{S_n}r^{n-1},\qquad
 b_v:=|b_H|=\frac{I(v)r}{n}.
\]
We denote by $D(E)$ and $W(E)$ the two deficits
\[
 D(E)=\Ps(E)-I(v),\qquad W(E)=\Cs(H)-\Cs(E).
\]
Throughout this section and the next, all scalar products and norms
of functions on $\Sn$ refer to $\sigma$. We write
\[
 f_*=\1_H,\qquad f=\1_E,\qquad g=f_*-f,\qquad
 \Q(h)=\tfrac12\av{h,\As^{-1}h}.
\]
Thus $\Cs(E)=\Q(f)$. Both deficits are nonnegative by isoperimetry
and rearrangement, as recalled below.

\begin{theorem}[Uniform comparison for small caps]\label{thm:smallcaps}
There is an absolute constant $M_0>0$ such that for all sufficiently
large $n$, every $\eps\in[M_0/n,1)$ and every set $E\subset\Sn$ of
finite perimeter with $0<v<1$, we have
\begin{equation}\label{eq:sharp-cap}
 D(E)\ge (1-\eps)n^2K(\tau)W(E),\qquad
 K(\tau)=
 \begin{cases}
  \tau(9\tau^2-1)/r^3&\text{if }\tau>1/3,\\
  0&\text{if }\tau\le1/3 .
 \end{cases}
\end{equation}
\end{theorem}

Only the limit $\tau\uparrow1$ will enter the proof of
Theorem~\ref{thm:main}. In this limit $r^3 K(\tau)\to8$.
To see how one can obtain this constant, let us first introduce
a third deficit. Write
\[
 s=\frac{|b_E|}{b_v},\qquad q=s^2,\qquad w=1-q .
\]
Since $\int g\dd\sigma=0$ and $(t-\tau)g\ge0$, we have
\begin{equation}\label{eq:mombeta}
 \beta(E):=b_v-|b_E|
  =\int_{\Sn}|t-\tau|\,|g|\dd\sigma=b_v(1-s).
\end{equation}
In particular $0\le s\le1$, and $\beta(E)=0$ only if $E=H$ up to a
null set, since $|t-\tau|>0$ almost everywhere. For $\tau\ge0$ we
have $\tau v\le b_v\le v$ and $\beta(E)\le vw$. If $\tau\ge1/3$,
then $vw\le6\beta(E)$. We write $\beta=\beta(E)$ when the set
is clear. The constants $C,c>0$
below are absolute and may change from line to line.

To prove \eqref{eq:sharp-cap} we consider $\eps=M_0/n$ and
minimize over \emph{all} masses the quantity
\begin{equation}\label{eq:functional}
 \V(E)=\frac{D(E)-(1-\eps)n^2K(\tau)W(E)}{\sqrt{I(v)}} .
\end{equation}
The negative part of $\V$ tends to zero as $v$ tends to either
endpoint (for $\tau\le1/3$ we have $K=0$ and $\V\ge0$, and for
$\tau>1/3$ see~\eqref{eq:Vbound}).
We choose the denominator $\sqrt I$ so that at a negative
minimum its contribution to the second variation has the right
sign when $s$ is close to one, see Section~\ref{sub:weightend}.

Let us describe how we will exclude such a minimum. Along the
family of conformal images of $E$ the equation for $D$ has a
right-hand side proportional to $Iw$, see \eqref{eq:source}. To
compare it with the equation for $KW$, we must estimate the
derivatives of $W$ with errors of order $r^2\beta/n$, as in
\eqref{eq:sharp-orbit}. We first estimate the potential of $g$
in $L^2$ and its contribution outside the cap, see
\eqref{eq:sharp-small}. Inside the cap we need in addition a
bound on the second moment of the missing part. This is the only
one of these estimates which uses minimality. We obtain it by filling
the part of $H\setminus E$ above a suitable latitude,
see~\eqref{eq:sharp-noholes}. Comparing the change in the perimeter
deficit with the interaction added leads us again to the function
in~\eqref{eq:fixedh}, whose minimum is $8$. An averaging argument
then selects the latitude.

Where $K>0$ these two variations impose different conditions on $K$.
For the filling comparison we use the sufficient bound $K\le8\cot^3\phi$,
whereas in the conformal variation we need $r^2 K'-3K/\tau=2/r$. We will see
in Section~\ref{sub:weightend} how they lead to \eqref{eq:sharp-cap}.

\subsection{The variation of the perimeter}
We use the conformal perimeter calculation of \cite[Proposition~4.1]{Wang}
and \cite[\S4.1]{Xu}. Write $\D$ for the Laplacian, with sign
$\operatorname{div}\nabla$, on the hyperboloid
$\HH^{n+1}=\{z=(z_0,z'):\ z_0^2-|z'|^2=1,\ z_0>0\}$.
We use the metric induced by $-dz_0^2+|dz'|^2$ and only proper
Lorentz transformations preserving the time orientation. We call
$(1,0)$ the origin and identify the tangent space at this point with
$\R^{n+1}$.
A Lorentz isometry carrying $z$ to $(1,0)$ sends a null ray $(1,x)$
to $k_z(x)^{-1}(1,y)$, where $k_z(x)=(z_0-z'\cdot x)^{-1}$.
Taking the Lorentz norm of its differential gives $|dy|=k_z|dx|$.
The image $E_z$ of $E$ is defined up to rotation. Along this orbit,
\[
 v(z)=\int_E k_z^n\dd\sigma,\qquad
 \Ps(z)=S_n^{-1}\int_{\partial^* E} k_z^{n-1}\dd\Ha^{n-1}.
\]
At a general base point $z$ we first fix such an isometry and write
$E$ for the image $E_z$ in the resulting frame. Differentiating along
$z(a)=(\cosh a,u\sinh a)$ for unit vectors $u$ gives
\[
 \nabla v=nb_E,\qquad \D v=0,\qquad \D\Ps=-(n-1)\Ps .
\]
Indeed $k_{z(a)}(x)=(\cosh a-(u\cdot x)\sinh a)^{-1}$, so the first
two derivatives of $k_{z(a)}(x)^j$ at $a=0$ are $j(u\cdot x)$ and
$j(j+1)(u\cdot x)^2-j$. The second sums to $j(j-n)$ over an
orthonormal basis. Since $\mathrm dv/\mathrm d\tau=-I/r$, we have
\[
 I'=(n-1)\tau/r,\qquad I''=-\frac{n-1}{Ir^2},\qquad
 \tau'=-\frac{r^2}{nb_v},\qquad \tau''=\frac{(n-2)\tau}{I^2}
\]
as functions of $v$. Thus $b_E=b_v s e$ and $\D v=0$ give
\[
 |\nabla v|^2=I^2r^2q,\qquad
 \D(I\circ v)=I''|\nabla v|^2=-(n-1)Iq .
\]
We obtain
\begin{align}
 (\D+n-1)D&=-(n-1)Iw,\label{eq:source}\\
 \nabla\tau=-r^2s e,\qquad \D\tau&=(n-2)\tau r^2 q,\qquad
 \nabla\log I=(n-1)\tau s e .\label{eq:tau}
\end{align}
Observe that the right-hand side of \eqref{eq:source} vanishes
on caps and is strictly negative on every other set. Our aim is
to compare it with the corresponding expression for $K W$.

\subsection{The variation of the interaction}
We start with a smooth density $f$ and denote by $f_z$ its composition
with the inverse conformal map. Along $z(a)$ we choose the Lorentz
boost carrying $z(a)$ to $(1,0)$ and acting as the identity on $u^\perp$
in the spatial variables. This is permitted since volume, perimeter
and interaction are invariant under rotations of the image. At a
general base point we take the boosts in the frame fixed above.
The inverse boundary maps
\[
 T_a(x)=\frac{x+\big((\cosh a-1)(u\cdot x)+\sinh a\big)u}
              {\cosh a+(u\cdot x)\sinh a}
\]
satisfy $T_a\circ T_{a'}=T_{a+a'}$ and have initial velocity
$u-(u\cdot x)x=\grad(u\cdot x)$. Thus the first two derivatives of
$f\circ T_a$ at $a=0$ are $D_uf$ and $D_u^2f$, where
$D_u=\grad(u\cdot x)\cdot\grad$.

Write $X_i=\grad x_i$ and $D_i=X_i\cdot\grad$. Since
$\grad^2 x_i=-x_i\,\mathrm{Id}$, $\sum_i x_iX_i=0$ and
$\sum_i X_i\otimes X_i=\mathrm{Id}$ on the tangent space,
\[
 \sum_i D_i^2 f=\sum_i\big(\grad^2 f(X_i,X_i)-x_iD_i f\big)=-\As f .
\]
Twice differentiating the energy gives
\begin{equation}\label{eq:lapR}
 \D \Q(f)=\sum_i\langle D_i f,\As^{-1}D_i f\rangle
       -\norm{f-\int f\dd\sigma}_2^2
       =\langle f,Rf\rangle .
\end{equation}
Here $R$ is the self-adjoint operator defined by this quadratic
form. By rotation invariance it acts on spherical harmonics of
degree $k$ by a scalar $R_k$. We have $R_0=0$,
$R_1=n/[2(n+1)^2]-1$ and, for $k\ge2$ and $\lambda_k=k(k+n-1)$,
\begin{equation}\label{eq:multiplier}
 R_k=\frac{n^2}{n-1}\frac1{\lambda_k-n}
      +\frac{n-2}{n-1}\frac1{\lambda_k+n-2}.
\end{equation}
To see this take a homogeneous harmonic polynomial $Y$ of degree $k$.
On $\Sn$, $x_iY$ decomposes into a harmonic of degree $k+1$ and
$\partial_iY/(2k+n-1)$, as follows by applying the ambient Laplacian.
Using $D_iY=\partial_iY-kx_iY$ and
$\sum_i\norm{\partial_iY}_2^2=k(2k+n-1)\norm{Y}_2^2$, the two degrees
$k-1,k+1$ in the derivatives have total squared norms per unit
$\norm{Y}_2^2$ equal respectively to
\[
 \frac{k(k+n-1)^2}{2k+n-1},\qquad \frac{k^2(k+n-1)}{2k+n-1}.
\]
Divide by the corresponding eigenvalues, omitting degree zero, and
subtract one. The multiplier of $S=R-(n+2)\As^{-1}$ in degree
$k\ge1$ is $R_k-(n+2)/\lambda_k$. For $k\ge2$ it equals
\[
 \frac{n^3}{(n-1)\lambda_k(\lambda_k-n)}
     -\frac{(n-2)^2}{(n-1)\lambda_k(\lambda_k+n-2)} .
\]
Since $\lambda_1=n$ and $\lambda_k\ge2(n+1)$ for $k\ge2$, we obtain
\begin{equation}\label{eq:spec}
 |R_k|\le Cn/\lambda_k,\qquad
 |R_k-(n+2)/\lambda_k|\le C n^2/\lambda_k^2\qquad(k\ge1).
\end{equation}
The calculations hold for $f\in L^2$, in particular for indicators,
by smooth approximation. Along each geodesic the first and second
derivatives in $a$ of the transported approximations converge in
$H^{-1}$ and $H^{-2}$ respectively, uniformly on compact intervals.
This follows by applying the smooth differential operators to the
transported approximations, which converge locally uniformly in $L^2$.
Both pairings in the second derivative pass to the limit since
$\As^{-1}$ maps $H^{-1}$ to $H^1$ and $L^2$ to $H^2$. With a smooth
local choice of isometries the same argument applies to mixed second
derivatives in local coordinates. Thus $z\mapsto\Q(f_z)$ is $C^2$
on $\HH^{n+1}$.

Let $U=\As^{-1}f_*$, $U_g=\As^{-1}g$. We denote by $\partial_e$
the derivative along the geodesic in the direction $e$ and set
\[
 D_e=\grad t\cdot\grad,\qquad J(f)=\av{D_e f,\As^{-1}f},
\]
so that $\partial_e\Q(f)=J(f)$ for $f\in L^2$.
Since images of caps are caps, their energy is a function of $v$ only.
Along the geodesic in direction $e$ the energy is $C^2$ and the volume derivative
is $nb_v>0$. Hence the cap energy is $C^2$ as a function of $v\in(0,1)$.
To compute the first derivative, let $p_j$ denote the density of
one coordinate for the uniform probability measure on $\mathbb S^j$.
Thus
\[
 p_j(t)=c_j(1-t^2)^{j/2-1},\qquad
 c_j=\frac{S_{j-1}}{S_j},\qquad
 J_j(t)=\int_{-1}^t p_j(\xi)\dd\xi .
\]
In particular $c_n=n\omega_n/S_n$. Write $\delta_\tau(t)=\delta(t-\tau)$
for the one-dimensional Dirac mass in the variable $t$. Its pairing
with an axial test function $\chi$ relative to $\sigma$ is
$p_n(\tau)\chi(\tau)$. Thus $D_e f_*=r^2\delta_\tau$ has mass $nb_v$.
Since $U$ is continuous at $\tau$ by~\eqref{eq:deriv}, we have
$\av{r^2\delta_\tau,U}=nb_v U(\tau)$, so the derivative of the cap
energy with respect to $v$ is $U(\tau)$.
The second derivative with respect to $v$ is
$\av{f_*,Rf_*}/(nb_v)^2$ by \eqref{eq:lapR} applied at the cap,
since $\D v=0$ there. Using $|\nabla v|^2=(nb_v)^2 q$ at $E$ and
$J(f_*)=nb_v U(\tau)$ we conclude that
\begin{equation}\label{eq:orbitW}
 \D W=q\langle f_*,Rf_*\rangle-\langle f,Rf\rangle,\qquad
 \partial_e W=sJ(f_*)-J(f).
\end{equation}
These identities are valid also for $b_E=0$.

We record two identities to be used in estimating $J(g)$. Integration
by parts with $D_e^*=nt-D_e$ and $g=\As U_g$ gives
\begin{subequations}\label{eq:Jg}\begin{align}
 J(g)&=(n/2+1)\int t|\grad U_g|^2\dd\sigma
                 +(n^2/2)\int t U_g^2\dd\sigma,\label{eq:Jga}\\
 \int(t-\tau)|\grad U_g|^2\dd\sigma
 &=\int(t-\tau)gU_g\dd\sigma-\tfrac n2\int t U_g^2\dd\sigma.\label{eq:Jgb}
\end{align}\end{subequations}
Indeed, for the first identity we use $\grad^2 t=-t\,\mathrm{Id}$
to obtain
\[
 \av{g,D_eU_g}=\left(\frac n2-1\right)
                    \int t|\grad U_g|^2\dd\sigma .
\]
The second one follows by testing the equation for $U_g$ with
$(t-\tau)U_g$. Both identities hold for $g=f_*-f$ by approximation,
since $U_g\in H^2$.

\subsection{The potential of a cap}\label{sub:capestimate}
We next estimate $U$ uniformly as the radius of $H$ tends to zero.
Note that $v=1-J_n(\tau)$. We define $d$ on $(-1,1)$ by the quotient
below. For $0<t<1$ we have
\begin{equation}\label{eq:tail}
 \frac1n\le d(t)=\frac{1-J_n(t)}{(1-t^2)p_n(t)}\le\frac1{nt}.
\end{equation}
Indeed, $\int_t^1\xi p_n(\xi)\dd\xi=(1-t^2)p_n(t)/n$. We have
$d(0)=1/(2c_n)$ and $d(1):=\lim_{t\uparrow1}d(t)=1/n$. Also $d$ is
decreasing by~\eqref{eq:tail} and $(1-t^2)d'=ntd-1$. In particular,
if $1/8\le t<1$, integration of the logarithmic derivative of $1-J_n$ gives
\[
 \frac{1-J_n(t+y)}{1-J_n(t)}
 \le \exp\left(-\frac{ny}{8(1-t^2)}\right),\qquad 0\le y\le1-t .
\]
Thus the averages of $x\cdot e-t$ and $(x\cdot e-t)^2$ over the cap
$\{x\cdot e>t\}$ are bounded by $C(1-t^2)/n$ and $C(1-t^2)^2/n^2$,
respectively.
In particular, $b_v/v=\tau+O(r^2/n)$ for $\tau\ge1/4$.

For any cap the equation
$-((1-t^2)p_n U')'=p_n(\1_{\{t>\tau\}}-v)$ gives
\begin{equation}\label{eq:deriv}
 U'(t)=
 \begin{cases}
 vJ_n(t)/((1-t^2)p_n(t))&\text{if }t<\tau,\\
 (1-v)d(t)&\text{if }t>\tau .
 \end{cases}
\end{equation}
For negative $t$ and $\tau>0$ we use
$U'(t)=vd(-t)\le vd(0)=U'(0)$. On $[0,\tau]$ the derivative
increases and above $\tau$ it decreases. Thus for $\tau>0$ we have
$0\le U'\le U'(\tau)=(1-v)d(\tau)\le1/(n\tau)$.

For the moment we allow $\tau\ge1/4$, and in the estimates below we
assume $n\ge5$. We claim that
\begin{equation}\label{eq:capnorm}
 |U(t)|\le C\left(\frac{r^2}{n^2}+\frac{(t-\tau)_+}{n}\right),
 \qquad
 \int_{\Sn}U^2\dd\sigma\le C\frac{vr^4}{n^4}.
\end{equation}
To see this, subtract $U(1/8)$ and denote the difference by $u_0$.
For $t\le1/8$ we have $|u_0|\le Cv(64/63)^{n/2}$ by
\eqref{eq:deriv}. The square of this bound is at most $Cvr^4/n^4$.
Indeed, since $v\le4c_n r^n/n$, $c_n\asymp\sqrt n$ and $r^2\le15/16$,
\[
 \frac{n^4v^2(64/63)^n}{vr^4}
 \le Cn^{7/2}r^{n-4}(64/63)^n
 \le Cn^{7/2}\big((64/63)\sqrt{15/16}\big)^n\le C .
\]

For $1/8\le t\le\tau$ set $\zeta=(1-t^2)/r^2$. By~\eqref{eq:deriv}
we have $U'\le C\zeta^{-n/2}/n$. Integrating and using
$|\dd t|\le4r^2|\dd\zeta|$ we obtain
\[
 |u_0(t)|\le\frac{Cr^2}{n^2}\zeta^{1-n/2}.
\]
Since $p_n(t)=p_n(\tau)\zeta^{n/2-1}$, the exponent in the integral
is $2-n+(n/2-1)=1-n/2$. Thus
\[
 \int_{1/8}^{\tau}u_0^2p_n\dd t
 \le\frac{Cr^4}{n^4}r^2p_n(\tau)
             \int_1^\infty\zeta^{1-n/2}\dd\zeta\le\frac{Cvr^4}{n^4},
\]
since $\int_1^\infty\zeta^{1-n/2}\dd\zeta=2/(n-4)$ for $n\ge5$ and
$r^2p_n(\tau)=nb_v\le nv$. Finally, on $H$ we have
$|u_0(t)|\le C(r^2/n^2+(t-\tau)/n)$ and use the second moment
estimate following \eqref{eq:tail}. This proves \eqref{eq:capnorm}
since $U=u_0-\int u_0\dd\sigma$ and
\[
 \left|\int u_0\dd\sigma\right|\le\norm{u_0}_2\le C\sqrt v\,r^2/n^2 .
\]
Integrating on $H$ gives $\Cs(H)\le Cvr^2/n^2$.

We shall also need an estimate for the difference between the
energies. Expanding $\Q(f_*-g)$ and subtracting the constant
$U(\tau)$, we get by \eqref{eq:mombeta} and \eqref{eq:deriv}
\begin{equation}\label{eq:Qbound}
 W+\Q(g)=\int g\big(U(t)-U(\tau)\big)\dd\sigma
       \le\frac{\beta}{n\tau},\qquad 0\le W\le\Cs(H).
\end{equation}
The lower bound on $W$ is the rearrangement inequality proved below,
and the upper bound follows from $\Q(f)\ge0$.

We return to $\tau\ge1/3$ and assume that $n$ is sufficiently large.
For every set $F$ of mass $y\le2v$ we have
\begin{equation}\label{eq:sharp-any}
 \Cs(F)\le C\frac{yr^2}{n^2},\qquad
 \norm{\As^{-1}\1_F}_2^2\le C\frac{yr^4}{n^4}.
\end{equation}
Indeed, integrating the bound $-(\log(1-J_n))'\ge nt/(1-t^2)$
from~\eqref{eq:tail} over $[1/4,1/3]$ gives
\[
 \frac{1-J_n(1/4)}{1-J_n(1/3)}
 \ge\left(\frac{135}{128}\right)^{n/2}\ge2\qquad(n\ge27).
\]
Thus for $0<y\le2v$ the cap of mass $y$ has height parameter
$\tau_y\ge1/4$. The sine radius satisfies $r_y\le2r$, since
$c_n r_y^n/n=b_y\le y\le2v\le6c_n r^n/n$. It suffices therefore to
apply rearrangement to the quadratic forms of $\As^{-1}$ and
$\As^{-2}$ and use \eqref{eq:capnorm}.

For completeness, let $G_{\Sn}(x,y)=G_{\Sn}(\xi)$, $\xi=x\cdot y$,
be the kernel of $\As^{-1}$ with respect to $\sigma$. It has zero
mean and by the radial equation
\[
 G_{\Sn}'(\xi)=\frac{J_n(\xi)}{(1-\xi^2)p_n(\xi)} .
\]
Thus its minimum $G_{\Sn}(-1)$ is negative. Subtracting it gives
the nonnegative kernel $G_+=G_{\Sn}-G_{\Sn}(-1)$ of
$\As^{-1}-G_{\Sn}(-1)\Pi_0$, where $\Pi_0 f=\int f\dd\sigma$.
Since $\As^{-1}\Pi_0=\Pi_0\As^{-1}=0$, the square of this operator is
$\As^{-2}+G_{\Sn}(-1)^2\Pi_0$. Its kernel
\[
 \int_{\Sn}G_+(x,y')G_+(y',y)\dd\sigma(y')\qquad(x\ne y)
\]
is again increasing in the scalar product.
Indeed by the layer cake formula it suffices to observe that the
intersection of two caps increases in measure as we bring their
centers closer. Reflecting in the hyperplane bisecting the old and
new centers of the moving cap pairs the part lost with the part gained,
the latter being closer to the center of the fixed cap. The argument
applies first to truncated kernels and then by monotone convergence.
Since the shift adds only a constant kernel also to the square, the
spherical rearrangement inequality \cite[Theorem~2]{BH} applies to
both forms, with two copies of $\1_F$ and the product as integrand.

\subsection{The potentials in the variation formulas}
We will use \eqref{eq:orbitW} by expanding both quadratic forms
around $f_*$. For the term linear in $g$ we need a pointwise
estimate on the cap. There are two potentials besides $U$ to
consider. The first is obtained by differentiating $f_*$ in the
direction $e$, the second by inverting the first denominator
in \eqref{eq:multiplier}. Set
\[
 L=\As^{-1}(r^2\delta_\tau),\qquad
 u=(\As-n)^{-1}(f_*-v-bt),\qquad b=(n+1)b_v=p_{n+2}(\tau),
\]
where $u$ is orthogonal to constants and to the first harmonics.
Indeed, writing $\Pi_1$ for the orthogonal projection onto the
harmonics of degree one, we have
\[
 \Pi_1 f_*=\frac{\int_H t\dd\sigma}{\int_{\Sn}t^2\dd\sigma}\,t
          =(n+1)b_vt=bt .
\]
For axial functions we write $\As_j=-(1-t^2)\partial_{tt}+jt\partial_t$,
so that $\As=\As_n$. As in \eqref{eq:deriv}, we find
\begin{equation}\label{eq:UL}
 L'=\begin{cases}(nb_v/v)U'&\text{if }t<\tau,\\
                 -nb_v d(t)&\text{if }t>\tau.\end{cases}
\end{equation}
For a smooth axial function $\chi$ we have
\[
 (\As_n\chi)'=(\As_{n+2}+n)\chi',\qquad
 c_{n+2}=\frac{n+1}n c_n,\qquad
 p_{n+2}(t)=\frac{n+1}n(1-t^2)p_n(t).
\]
Thus differentiating the equation for $u$ gives
$\As_{n+2}u'=\delta_\tau-b$. The solvability condition is precisely
$b=p_{n+2}(\tau)=(n+1)b_v$, since the right-hand side must have
zero mean in dimension $n+2$. Integrating gives
\begin{equation}\label{eq:u}
 u''=\frac{b(J_{n+2}(t)-\1_{\{t>\tau\}})}{(1-t^2)p_{n+2}(t)}
 \quad\text{for }t\ne\tau,
 \qquad \int_{-1}^1u'p_{n+2}\dd t=0 .
\end{equation}
We take the values at the poles by continuity.
The last equality follows from $\av{u,t}=0$ by integration by parts.

For $\tau\ge1/4$ we claim that
\begin{equation}\label{eq:strongcap}
\begin{aligned}
 |U(t)|+|u(t)|&\le C\big[r^2/n^2+(t-\tau)_+/n\big],
 &\Cs(H)&\le Cvr^2/n^2,\\
 \norm{U'}_\infty+\norm{u'}_\infty&\le C/n,
 &\sup_{t\le1/8}(|U'|+|u'|)&\le Cr^2 \mathrm e^{-cn}.
\end{aligned}
\end{equation}
Indeed $b=c_{n+2}r^n$ and $v\le 4c_n r^n/n$. Since $r^2\le15/16$,
we obtain the uniform bound $b+v\le Cr^2 \mathrm e^{-cn}$. For $t\le1/8$,
\eqref{eq:deriv} and \eqref{eq:u} bound $U'$ and $u''$ by
$Cr^2 \mathrm e^{-cn}$. For negative $t$ we use the argument
following~\eqref{eq:deriv} in dimensions $n$ and $n+2$. On $[0,1/8]$ we
compare the densities at $1/8$ and $\tau$. On $[1/8,\tau)$ put
$\zeta=(1-t^2)/r^2$. Then
\[
 |U'|\le C\zeta^{-n/2}/n,\qquad |u''|\le r^{-2}\zeta^{-1-n/2}.
\]
On $(\tau,1]$ one has $|u''|\le Cb/n$ by~\eqref{eq:tail} in dimension
$n+2$. Thus $\int |u''|\le C/n$.
To control the integration constant in $u'$, apply Fubini to its zero
mean in~\eqref{eq:u} to obtain
\[
 u'(1/8)=\int_{-1}^{1/8}u''(\xi)J_{n+2}(\xi)\dd\xi
          -\int_{1/8}^1u''(\xi)\big(1-J_{n+2}(\xi)\big)\dd\xi .
\]
The second integral is bounded in absolute value by
$\int_{1/8}^1 |u''(\xi)|(1-J_{n+2}(\xi))\dd\xi\le8b/(n+2)$
by the upper tail bound.
This proves exponential smallness of $u'$ below $1/8$. On $[1/8,\tau]$
it gives $|u'|\le Cr^2 \mathrm e^{-cn}+C\zeta^{-n/2}/n$ by integration.
The oscillations below $\tau$ are therefore $O(r^2/n^2)$.
Using the zero means of $U,u$ and the cap tail bound gives
\eqref{eq:strongcap}, including the estimate for $\Cs(H)$ by integration
on $H$.

The estimate for the error in replacing $R$ by $(n+2)\As^{-1}$
will involve the following two derivatives. Put
$V_*=\As^{-2}f_*$ and $a_t=(t-\tau)_+$. For $S=R-(n+2)\As^{-1}$
we have
\begin{equation}\label{eq:sharp-pot}
 n^2 |V_*'(t)|+|(Sf_*)'(t)|\le C(a_t+r^2/n).
\end{equation}
Indeed, for $1/8\le t<1$ let $\bar U(t)$ and $\bar u(t)$ denote the
means of $U$ and $u$ over $\{x\cdot e>t\}$ with respect to $\sigma$.
Integrating $\As V_*=U$ and $\As(u-U)=nu-bt$ from $t$ to $1$ gives
\[
 V_*'(t)=d(t)\bar U(t),\qquad
 u'(t)-U'(t)=n d(t)\bar u(t)-\frac bn .
\]
The pointwise bound
$|u|+|U|\le C(a_t/n+r^2/n^2)$ applies. The conditional mean of
$(x\cdot e-\tau)_+$ on $\{x\cdot e>t\}$ is at most
$a_t+Cr^2/n$, by the cap tail estimate at $\max(t,\tau)$.
Since $d(t)\le8/n$ and the term $b/n$ contributes only
$b\le Cr^2\mathrm e^{-cn}$ to $n|u'-U'|$, this gives, up to $t=1$
by continuity,
\[
 n^2|V_*'|+n|u'-U'|\le C(a_t+r^2/n).
\]
For $t\le1/8$ use the exponential estimates for $u'$ and $U'$.
For $V_*'$ we apply the maximum principle to $(\As_{n+2}+n)V_*'=U'$ on
$\{t\le1/8\}\subset\mathbb S^{n+2}$. The boundary estimate just proved
is $n^2|V_*'(1/8)|\le Cr^2/n$, and the forcing is
$O(r^2\mathrm e^{-cn})$. Thus a constant barrier for both signs is
\[
 \max\left\{|V_*'(1/8)|,\ \frac1n\sup_{t\le1/8}|U'|\right\}
 \le\frac{Cr^2}{n^3}.
\]
The south pole is an interior point and $V_*'$ is smooth across it,
since the axial equations give smooth functions $U,V_*$ of $t$ on
$[-1,1/4)$. This yields the same bound on the entire lower interval.
For $Z=(\As+n-2)^{-1}(f_*-v)$, differentiation of the axial
equation and positivity of the resolvents give
\[
 0\le U'-Z'=(n-2)(\As_{n+2}+2n-2)^{-1}U'
 \le(n-2)(\As_{n+2}+n)^{-1}U'=(n-2)V_*'.
\]
Since the two coefficients in~\eqref{eq:multiplier} sum to $n+2$ and
$\Pi_1 f_*=bt$, we have
\[
 Sf_*=\frac{n^2}{n-1}(u-U)+\frac{n-2}{n-1}(Z-U)
       +\left(R_1-\frac{n-2}{2(n-1)^2}\right)bt .
\]
The last term has derivative $O(b)$. This proves~\eqref{eq:sharp-pot}.

\section{Filling the cap and passing to Euclidean space}\label{sec:fill}
We prove Theorem~\ref{thm:smallcaps} by minimizing the normalized
difference of its two sides over all masses. At a hypothetical negative
minimum, filling a portion of the cap controls the distribution of the
missing mass. We then apply the orbit equations at that same minimum.
The first two estimates below hold for every competitor, before the
minimization.

\subsection{Two estimates for the potential of the signed difference}

The estimates of Section~\ref{sub:capestimate} involve the mass $v$
of the whole cap. We need two bounds which are small compared with
the moment deficit, even if $E$ is arbitrarily close to $H$.
For every set $E$ with $\tau\ge1/3$ (no minimality is assumed) and
all sufficiently large $n$ we prove, with absolute constants,
\begin{equation}\label{eq:sharp-small}
 \norm{U_g}_2^2\le C r^2\beta/n^3,\qquad
 \int_{\{t<\tau\}}(\tau-t)|g|\,|U_g|\dd\sigma\le C r^2\beta/n^2.
\end{equation}

\smallskip
\noindent\emph{The square of the potential.}
Put $\mathcal P=H\setminus E$, $\mathcal N=E\setminus H$, so that
$g=\1_{\mathcal P}-\1_{\mathcal N}$ and
$\sigma(\mathcal P)=\sigma(\mathcal N)\le v$. Denote their parts
outside the strip $|t-\tau|\le r^2/n$ by $\mathcal P',\mathcal N'$.
By \eqref{eq:mombeta},
$\sigma(\mathcal P')+\sigma(\mathcal N')\le n\beta/r^2$.
Inside the strip we use the cancellation between the two signs of $g$.
Choose $\mathcal P_0\subset\mathcal P$, $\mathcal N_0\subset\mathcal N$
in the strip with
\[
 \sigma(\mathcal P_0)=\sigma(\mathcal N_0)
 =\sigma(\mathcal P)-\max\{\sigma(\mathcal P'),\sigma(\mathcal N')\}.
\]
Put $g_0=\1_{\mathcal P_0}-\1_{\mathcal N_0}$. Then $f_*-g_0$ is the
indicator of $(H\setminus\mathcal P_0)\cup\mathcal N_0$, of mass $v$.
Rearrangement for $\As^{-2}$ gives
$\norm{\As^{-1}(f_*-g_0)}_2\le\norm{\As^{-1}f_*}_2$.
Expanding the square and using $\int g_0\dd\sigma=0$ gives, with
$V_*=\As^{-2}f_*$,
\[
 \norm{\As^{-1}g_0}_2^2
 \le 2\int_{\Sn}g_0\big(V_*(t)-V_*(\tau)\big)\dd\sigma .
\]
On the strip, \eqref{eq:sharp-pot} gives $|V_*'|\le Cr^2/n^3$.
Thus the integral is at most $Cr^2\beta/n^3$ by \eqref{eq:mombeta}.
Each of $\mathcal P\setminus\mathcal P_0$ and
$\mathcal N\setminus\mathcal N_0$ has mass
$\max\{\sigma(\mathcal P'),\sigma(\mathcal N')\}
\le\min\{v,n\beta/r^2\}\le2v$. Hence \eqref{eq:sharp-any} bounds
the squared norm of the potential of each discarded set by
$C(r^4/n^4)(n\beta/r^2)=Cr^2\beta/n^3$. The triangle inequality gives
the first inequality in \eqref{eq:sharp-small}.

\smallskip
\noindent\emph{The contribution from the exterior.}
Recall the nonnegative kernel $G_+$ of Section~\ref{sub:capestimate}.
Its derivative in $\xi=x\cdot y$ equals $J_n(\xi)/((1-\xi^2)p_n(\xi))$,
so the shift $-G_{\Sn}(-1)$, which is the mean
$\int G_+(x,y)\dd\sigma(y)$, equals by Fubini's theorem
\[
 \int_{-1}^1\frac{J_n(\xi)(1-J_n(\xi))}{(1-\xi^2)p_n(\xi)}\dd\xi\le2 .
\]
In fact the integrand is bounded by $d(|\xi|)\le d(0)\le1$
(since $d(0)=1/(2c_n)$ and $c_n\ge1/2$).
For $1/4\le\xi_0\le1$ we have $1-J_n(\xi_0)\le C(1-\xi_0^2)/n^2$
by \eqref{eq:tail} and $1-\xi_0^2\le15/16$. In particular
$v\le Cr^2/n^2$, so for any set $\Omega$ with $\sigma(\Omega)\le2v$
we have by \eqref{eq:sharp-any}
\[
 \iint_{\Omega\times\Omega}G_+\dd\sigma\dd\sigma
 \le2\Cs(\Omega)+2\sigma(\Omega)^2\le C\sigma(\Omega)r^2/n^2 .
\]
The shift has no effect on $U_g$, since $\int g=0$. Thus
\[
 |U_g(x)|\le\int G_+(x,y)|g(y)|\dd\sigma(y).
\]
Write $t_x=x\cdot e$ and $\rho(x)=|x-e|$. By symmetry the exterior
integral in \eqref{eq:sharp-small} is bounded by
\[
 2\iint_{\{t_x<\tau,\ t_y\ge t_x\}}
  (\tau-t_x)|g(x)|G_+(x,y)|g(y)|\dd\sigma(x)\dd\sigma(y).
\]
Indeed on $t_y<t_x<\tau$ one has $\tau-t_x\le\tau-t_y$, so one can
interchange the points there.

For a cap whose boundary passes through $x$, the potential at $x$
is small by \eqref{eq:strongcap}, provided the cap is sufficiently
small. This explains the order imposed on $t_x$ and $t_y$.

Suppose first that $\rho(x)\le8r$. For $t_x\ge1/4$ bound the inner integral
in $y$ by the shifted potential of the entire cap $\{t_y\ge t_x\}$
at its boundary. By \eqref{eq:strongcap} and the cap mass bound above
this is at most $C(1-t_x^2)/n^2=O(r^2/n^2)$, since
$1-t_x^2\le\rho(x)^2\le64r^2$. For $t_x<1/4$ we have
$64r^2\ge2(1-t_x)>3/2$, so $r^2>3/128$.
The part with $t_y\ge7/24$ is bounded by the shifted potential of that
cap outside it, hence by $C/n^2=O(r^2/n^2)$ as above. If $t_y<7/24$,
both points contributing to the integral lie in
$\Omega=\{|g|=1,\ t<7/24\}$. On $\Omega$ we have
$\tau-t\ge1/3-7/24=1/24$, so $\sigma(\Omega)\le\min(2v,24\beta)$
by \eqref{eq:mombeta}. By the shifted kernel estimate above, this
part is bounded by $C\iint_{\Omega\times\Omega}G_+\dd\sigma\dd\sigma
\le C r^2\beta/n^2$.

It remains to consider $\rho(x)>8r$, so $r<1/4$.
For $|x-y|\ge4r$ one has
\begin{equation}\label{eq:sharp-kernel}
 vG_+(x,y)\le Cr^2/n^2 .
\end{equation}
In fact $\xi\le1-8r^2$ and integrating the derivative gives
$G_+\le C+C(4/3)^{n/2}/c_n+C(2r)^{2-n}/(nc_n)$.
Use the intervals $[-1,0]$, $[0,1/2]$, and $[1/2,\xi]$ when present.
For $\xi\ge1/2$, $1-\xi^2\ge4r^2$ and
\[
 \int_{1/2}^\xi\frac{\dd\xi'}{c_n(1-(\xi')^2)^{n/2}}
 \le\frac1{c_n}\int_{1-\xi^2}^{3/4}\nu^{-n/2}\dd\nu
 \le\frac{2(1-\xi^2)^{1-n/2}}{(n-2)c_n}.
\]
This proves
\eqref{eq:sharp-kernel} since $v\le Cc_n r^n/n$.
The resulting contribution is $O(r^2\beta/n^2)$.

It remains to consider pairs of nearby points far from $e$. Here
we use that their distances from $e$ are comparable.
For $|x-y|<4r$ split the range of $x$ into the annuli
$2^j r<\rho(x)\le 2^{j+1}r$, $j\ge3$.
Both $x$ and $y$ then belong to the enlarged annulus
$2^{j-1}r<\rho\le2^{j+2}r$. Write $\Omega_j$ for its intersection
with $\{|g|=1\}$. Since $\sigma(\Omega_j)\le2v$, the bound above gives
\[
 \iint_{\Omega_j\times\Omega_j}G_+\dd\sigma\dd\sigma
 \le C\sigma(\Omega_j)r^2/n^2.
\]
Since $\rho(x)^2=2(1-t_x)$ and $1-\tau=r^2/(1+\tau)$, we have
$\frac7{64}(2^jr)^2\le\tau-t\le8(2^jr)^2$ on $\Omega_j$.
We multiply by $C(2^jr)^2$ and sum. Each point belongs to at most
three enlarged annuli, so \eqref{eq:mombeta} gives the second
estimate of \eqref{eq:sharp-small}.

\subsection{Minimization over all masses}\label{sub:fillcut}
We now begin the proof of Theorem~\ref{thm:smallcaps}. Since
$W\ge0$, it suffices to prove \eqref{eq:sharp-cap} for $\eps=M_0/n$.
Recall that $\beta=\beta(E)$ denotes the deficit in \eqref{eq:mombeta}.
The constants in the proof are independent of $M_0$. We will first
choose $M_0$ sufficiently large and then take $n$ large, in particular
$n>2M_0$. All lower bounds on $M_0$ imposed below involve only
absolute constants and are part of this initial choice.
For $\tau>1/3$ we check directly that
\begin{equation}\label{eq:sharp-K}
 0<K\le8\cot^3\phi,\qquad
 r^2K'-3K/\tau=2/r,\qquad \tau=\cos\phi .
\end{equation}
Indeed $8\cot^3\phi-K=\tau/r$ and $r^5K'=25\tau^2-1$.
The upper bound for $K$ will be used in filling the cap. The
identity will be used when we differentiate $KW$.

Assume by contradiction that the infimum of \eqref{eq:functional}
is negative and write $\Lambda=(1-\eps)n^2$. By \eqref{eq:Qbound}
and \eqref{eq:strongcap}
we have $0\le W\le\Cs(H)\le Cvr^2/n^2$ when $\tau>1/3$.
In this range $K\le8/r^3$ and $I=nb_v/r\ge nv/(3r)$. Hence
\begin{equation}\label{eq:Vbound}
 0\le\Lambda KW\le CI/n,\qquad \V(E)\ge-C\sqrt I/n.
\end{equation}
For $\tau\le1/3$ these bounds hold since $K=0$. Take a minimizing
sequence $E_j$ with $\V(E_j)\le0$ and write $v_j=\sigma(E_j)$.
By \eqref{eq:Vbound}, $\Ps(E_j)\le(1+C/n)I(v_j)$, and since
$I$ tends to zero at both endpoints and the infimum is negative,
the masses stay in a compact subinterval of $(0,1)$ for fixed $n$.
By compactness in $BV$ a subsequence of the indicators converges
in $L^1$, hence in $L^2$, with $v_j\to v\in(0,1)$.
We can give the comparison caps a common center since their energies
depend only on the mass. Then $\1_{H_{v_j}}\to\1_{H_v}$ in $L^2$.
The inverse Laplacian is bounded on $L^2$, so both energies converge.
The functions $I(v)$, $\tau_v$, $\Cs(H_v)$ and $K(\tau_v)$ are
continuous on $(0,1)$ (in particular, $K(\tau)\to0$ as
$\tau\downarrow1/3$).
Lower semicontinuity of the perimeter now gives lower semicontinuity
of $\V$ along the sequence, so the minimum is attained.

Let $E$ be a minimizing set. Then $\tau>1/3$, $W>0$ and $\beta>0$.
Indeed $\V(E)<0$ forces $\Lambda KW>D(E)\ge0$, hence $K>0$ and
$W>0$, while $\beta=0$ would give $E=H$ and $W=0$.
We want to estimate the integrals of $g$ against functions whose
derivatives are bounded by $C((t-\tau)_++r^2/n)$, as in
\eqref{eq:sharp-pot}. The term $r^2/n$ gives the desired bound by
\eqref{eq:mombeta}. For the first term we need to prove
\begin{equation}\label{eq:sharp-noholes}
 \int_{H\setminus E}(t-\tau)^2\dd\sigma
       \le \frac{Cr^2}{n}\,\beta(E).
\end{equation}
The definition of $\beta$ alone gives this estimate without the
factor $1/n$. To gain this factor we use minimality.
We fill the part of $H\setminus E$
above a given latitude. To estimate the cost in interaction we can
rearrange the added mass and $E$ into concentric caps. This bound is
good when the missing mass lies well inside $H$. For mass close to
the boundary it may be too large, since rearrangement moves this
mass to a region of higher potential. We will therefore estimate
the interaction of this part at its actual position and rearrange
only the remaining part.

\subsection{Comparison with the set obtained by filling the cap}
For almost every $t_0\in(\tau,1)$ put
\[
 M=\{t>t_0\}\setminus E,\qquad a=\sigma(M),\qquad F=E\cup M,
\]
and denote by $T(t_0)$ the $(n-1)$-dimensional measure of the part
of the latitude $\{t=t_0\}$ missing from $E$, divided by $S_n$.
In passing from $E$ to $F$ we remove the boundary above the cut and
add the missing part of the latitude. Since this latter part is also
counted in $\Ps(M)$, we have
\begin{equation}\label{eq:sharp-cut}
 \Ps(F)-\Ps(E)=2T(t_0)-\Ps(M)\le2T(t_0)-I(a).
\end{equation}
Here we set $I(0)=0$ and use the trace formula. We call a level
$t_0$ admissible if the perimeter measure of $E$ does not charge the
latitude and the two traces of $\1_E$ agree there. We use the common
trace to measure the missing part in $T(t_0)$. For almost every $t_0$
the level is admissible and the common trace agrees with the slice.

\smallskip
\noindent\emph{The change of mass.}
Let us assume first that $a>0$. There is an advantage in comparing
sets of different masses. In addition to the term $I(a)$ gained in
\eqref{eq:sharp-cut}, we gain the increase of the perimeter of the
comparison cap. To see this, denote by $H_y$ the cap of mass $y$
centered at $e$, and set $\mathcal C(y)=\Cs(H_y)$, $K_y=K(\tau_y)$.
Although filling may change the direction of the barycenter, we can
keep the center $e$ fixed since $I$, $\mathcal C$ and $K_y$ depend
only on the mass.
Since $a\le\sigma(H\setminus E)\le v$, the comparison following
\eqref{eq:sharp-any} gives $\tau_y\ge1/4$ and $r\le r_y\le2r$
for $v\le y\le v+a\le2v$. In this range we have
\[
 \frac{\dd\tau_y}{\dd y}=-\frac{r_y^2}{nb_y},\qquad
 I'(y)=(n-1)\frac{\tau_y}{r_y},\qquad
 \mathcal C'(y)=(\As^{-1}\1_{H_y})(\tau_y).
\]
We proved the last identity in computing \eqref{eq:orbitW}.
Since $(\tau_y/r_y)'=-1/(nb_yr_y)$ and $b_y\ge y/4$, integration
gives $I(v+a)-I(v)\ge(n-1)a\cot\phi-2a^2/(vr)$. Using $a\le v$,
we obtain
\begin{align*}
 I(v+a)-I(v)&\ge na\cot\phi-Ca/r,&
 0\le\sqrt{I(v+a)}-\sqrt I&\le C\sqrt I\,a/v,\\
 |\mathcal C(v+a)-\mathcal C(v)|&\le Car^2/n^2,&
 |K_{v+a}-K_v|&\le Ca/(nvr^3).
\end{align*}
In the last inequality we use $|K'(\tau_y)|\le C/r^5$ on the
positive branch and continuity at the cutoff $1/3$.

Multiplying $\V(F)\ge\V(E)$ by $\sqrt{I(v+a)}$ and subtracting
$\sqrt{I(v)}\,\V(E)=D(E)-\Lambda K_vW(E)$ we obtain
\begin{align*}
 \Ps(F)-\Ps(E)\ge{}&I(v+a)-I(v)-\Lambda K_v\big(\Cs(F)-\Cs(E)\big)\\
 &+\Lambda K_v\big(\mathcal C(v+a)-\mathcal C(v)\big)
    +\Lambda(K_{v+a}-K_v)W(F)\\
 &+\V(E)\big(\sqrt{I(v+a)}-\sqrt I\big).
\end{align*}
Here $0\le W(F)\le\Cs(H_{v+a})\le C(v+a)r_{v+a}^2/n^2\le Cvr^2/n^2$
by \eqref{eq:Qbound} and \eqref{eq:strongcap}, since $\tau_{v+a}\ge1/4$.
By this bound, the preceding estimates and $-C\sqrt I/n\le\V(E)<0$,
the terms on the last two lines are bounded in absolute value by
$Ca/r$. Thus
\begin{equation}\label{eq:sharp-add}
 \Ps(F)-\Ps(E)\ge na\cot\phi-Ca/r
          -\Lambda K_v\big(\Cs(F)-\Cs(E)\big).
\end{equation}
Together with \eqref{eq:sharp-cut} this yields
\begin{equation}\label{eq:cutcost}
 I(a)+na\cot\phi
 \le 2T(t_0)+Ca/r+\Lambda K(\tau)\big(\Cs(F)-\Cs(E)\big).
\end{equation}

\smallskip
\noindent\emph{The cost in interaction.}
Let $\theta$ be the opening angle of $H_a$. Since
$M\subset\{t>t_0\}$, we have $0<\theta\le\arccos t_0<\phi$.
We apply \cite[Theorem~2]{BH} to $\1_E$, $\1_M$ and the shifted
kernel $G_+$ of Section~\ref{sub:capestimate}. Shifting the Green
kernel adds the same constant times $av$ on both sides.
Thus, by \eqref{eq:sharp-any},
\begin{align}
 \Cs(F)-\Cs(E)
 &=\int_M\As^{-1}\1_E\dd\sigma+\Cs(M)\notag\\
 &\le\int_{H_a}U\dd\sigma+Car^2/n^2\notag\\
 &\le\frac an\log\frac{\cos\theta}{\cos\phi}+Car^2/n^2 .
 \label{eq:added}
\end{align}
Indeed, by \eqref{eq:deriv} and \eqref{eq:tail},
$U(t)\le U(\tau)+n^{-1}\log(t/\tau)$ for $t>\tau$. On $H_a$ we have
$\log(t/\cos\theta)\le3(t-\cos\theta)$, and the first moment bound
following \eqref{eq:tail} gives a mean excess of $t$ over $\cos\theta$
of at most $Cr^2/n$. Also $|U(\tau)|\le Cr^2/n^2$.

The point is now to compare the logarithm in \eqref{eq:added} with
the two perimeters on the left of \eqref{eq:cutcost}. Since
$I(a)=nb_a/\sin\theta\ge na\cot\theta$, we have to compare
$\cot\theta+\cot\phi$ with $K(\tau)\log(\cos\theta/\cos\phi)$.
Set $k=\tan\phi/\tan\theta>1$. We have
\begin{align}
 \frac{\cot\theta+\cot\phi}{\cot^3\phi\log(\cos\theta/\cos\phi)}
 &=\frac{2(k+1)\tan^2\phi}
        {\log(1+\tan^2\phi)-\log(1+\tan^2\phi/k^2)}
 \notag\\
 &\ge\frac{2k^2}{k-1}=8+\frac{2(k-2)^2}{k-1} .
 \label{eq:sharp-scalar}
\end{align}
For the inequality we bounded the difference of the logarithms by
$(1-k^{-2})\tan^2\phi$. The bound $2k^2/(k-1)$ is the value at $1/k$ of
the function in \eqref{eq:fixedh}, which we minimized in the
Introduction.
Here the same constant $8$ allows us to fill part of the cap.

Since $K\le8\cot^3\phi$, estimates \eqref{eq:cutcost}--\eqref{eq:sharp-scalar}
give
\begin{equation}\label{eq:sharp-fullcut}
 \eps na(\cot\phi+\cot\theta)\le2T(t_0)+Ca/r .
\end{equation}
We will use this estimate for one suitably chosen latitude. To choose
it we first need a stronger estimate near the boundary.

\subsection{The mass close to the boundary}
Let $z=(t-\tau)_+/r^2$, $z_*=1/50$, and set
\[
 M_b=M\cap\{z\le z_*\},\qquad a_b=\sigma(M_b).
\]
Since $\eps n=M_0$, the coefficient of $a$ on the left of
\eqref{eq:sharp-fullcut}, after multiplication by $r$, may be only
of order one with respect to $n$. We claim that for $a_b$ we can
gain a factor $n$. More precisely,
\begin{equation}\label{eq:sharp-level}
 (cM_0-C)a+cn a_b\le 2rT(t_0)
       +\frac{Cn^3}{r^4}\int_{M_b} U_g^2\dd\sigma .
\end{equation}

There are two cases in which this already follows from the preceding
computation. If $k\notin[3/2,3]$ then $2k^2/(k-1)\ge9$, since
$2k^2/(k-1)-9=(2k-3)(k-3)/(k-1)$. If
$Kr^3\le1/10$ then $K/(8\cot^3\phi)\le27/80$ since $\tau>1/3$.
In either case \eqref{eq:sharp-K} and \eqref{eq:sharp-scalar} bound
the ratio of $K\log(\cos\theta/\cos\phi)$ to $\cot\theta+\cot\phi$ by $8/9$.
Since $\eps<1/2$, we obtain with $c=1/18$
\[
 \cot\theta+\cot\phi-(1-\eps)K\log\frac{\cos\theta}{\cos\phi}
 \ge(\eps+c)(\cot\theta+\cot\phi).
\]
Thus we obtain \eqref{eq:sharp-level} even with $a$ in place of
$a_b$ on the left, since $\cot\phi\ge1/(3r)$.

Assume now that $3/2\le k\le3$ and $Kr^3>1/10$. In this case the
cap $H_a$ lies well above the boundary layer $\{0<z\le z_*\}$.
Set $m_k=(k^2\tau^2+r^2)^{1/2}\le k$.
Then $\tau_a=k\tau/m_k$ and
\[
 \frac{\tau_a-\tau}{r^2}=
 \frac{\tau(k^2-1)}{m_k(k+m_k)}
 \ge\frac{k^2-1}{6k^2}\ge\frac5{54}.
\]
For $t_b=\tau+z_*r^2$, \eqref{eq:tail}, \eqref{eq:deriv} and $v<1/2$ give
\begin{equation}\label{eq:saving}
 U(\tau_a)-U(t_b)\ge\frac{1-v}{n}(\tau_a-t_b)\ge\frac{49r^2}{1350n}.
\end{equation}

Let us repeat the estimate of the first integral in \eqref{eq:added},
rearranging only $M\setminus M_b$ against $E$. On $M_b$ we use
$\As^{-1}\1_E=U-U_g$. Since $U$ is increasing, with $H_0=\varnothing$,
\begin{align*}
 \int_M\As^{-1}\1_E\dd\sigma
 &\le\int_{H_{a-a_b}}U\dd\sigma+a_b U(t_b)+\int_{M_b}|U_g|\dd\sigma\\
 &\le\int_{H_a}U\dd\sigma-\frac{cr^2}n a_b+\int_{M_b}|U_g|\dd\sigma .
\end{align*}
Indeed $H_a\setminus H_{a-a_b}$ has exactly the mass of $M_b$ and
on this set $U\ge U(\tau_a)$, see Figure~\ref{fig:latitude}.
Thus \eqref{eq:saving} measures what
we gain by evaluating the interaction on $M_b$ before rearrangement.
The competitor $F=E\cup M$ is the same in both comparisons.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth]
 \draw[->] (-.15,0)--(13.45,0) node[right] {$t$};
 \draw[line width=2.2pt] (1.35,0)--(3.9,0) (8.65,0)--(11.45,0);
 \foreach \x/\lab in {0/\tau,1.35/t_0,3.9/t_b,8.65/\tau_a,
                    11.45/{\tau_{a-a_b}},12.85/1}{
   \draw (\x,.10)--(\x,-.10) node[below] {$\lab$};
 }
 \node at (2.625,.5) {$M_b$};
 \node at (10.05,.5) {$H_a\setminus H_{a-a_b}$};
 \draw[densely dotted] (3.9,.12)--(3.9,.73) (8.65,.12)--(8.65,.73);
 \draw[<->] (3.9,.5)--(8.65,.5) node[midway,fill=white,inner sep=3pt]
   {$\ge (5/54-1/50)r^2$};
\end{tikzpicture}
\caption{The allowed heights of $M_b$ and the heights of
$H_a\setminus H_{a-a_b}$, drawn schematically in the case
$3/2\le k\le3$, $Kr^3>1/10$ and $0<a_b<a$. The sets have equal mass, but every
point of $M_b$ has smaller potential $U$ than every point of the
annulus on the right.}
\label{fig:latitude}
\end{figure}

Here we use the assumption $Kr^3>1/10$. It gives
$n^2/(20r^3)<\Lambda K\le Cn^2/r^3$, so substituting the improved
estimate in \eqref{eq:cutcost} and multiplying by $r$ gives the
additional term $cn a_b$ on the left. The error on the right is
bounded by
\[
 \frac{Cn^2}{r^2}\int_{M_b}|U_g|\dd\sigma
 \le\frac{cn}{2}a_b+\frac{C'n^3}{r^4}\int_{M_b}U_g^2\dd\sigma .
\]
This proves \eqref{eq:sharp-level}. The case $a=0$ is immediate.

\subsection{The choice of the latitude}
Put $\mu=\beta/r^2$. By our initial choice of $M_0$ we have $cM_0-C>0$
in \eqref{eq:sharp-level}. To choose the latitude we use the factor
$n$ in front of $a_b$ in this inequality. Once the latitude is chosen,
we estimate the missing mass above the cut by \eqref{eq:sharp-fullcut},
which has no error involving $U_g$. Put $t_0=\tau+r^2z_0$, multiply
\eqref{eq:sharp-level} by $2z_0$ and integrate over $0<z_0<z_*$.
By Fubini, the integral
of $a_b$ with this weight is
\[
 J_b:=\int_{(H\setminus E)\cap\{z\le z_*\}} z^2\dd\sigma .
\]
Indeed a missing point of height $z$ in the boundary layer
$\{0<z\le z_*\}$ is counted for $0<z_0<z$. By the coarea formula,
\[
 \int_0^{z_*}2z_0\,rT(\tau+r^2z_0)\dd z_0
 \le\frac2r\int_{H\setminus E} z|\grad t|\dd\sigma\le2\mu ,
\]
where we used $|\grad t|\le r$ on $H$. By \eqref{eq:sharp-small}
the last term in \eqref{eq:sharp-level} is bounded by
$Cn^3\norm{U_g}_2^2/r^4\le C\mu$. It follows that
\begin{equation}\label{eq:stripmoment}
 J_b\le C\mu/n .
\end{equation}

We can now choose a latitude for which $rT(t_0)$ is small. Indeed,
a second application of coarea gives
\[
 \int_{z_*/4}^{z_*/2}rT(\tau+r^2z_0)\dd z_0
 \le\int_{\{z_*/4<z<z_*/2\}}|g|\dd\sigma
 \le\frac{16}{z_*^2}J_b .
\]
Hence there is an admissible cut in this interval with
$rT(t_0)\le C\mu/n$. If $a=0$ the mass estimate is immediate.
Otherwise we return to
\eqref{eq:sharp-fullcut}. It gives
\[
 (M_0/3-C)a\le 2rT(t_0)\le C\mu/n .
\]
Since $M_0/3-C\ge1$ by our initial choice, we have
$\sigma(\{z>z_*\}\setminus E)\le a\le C\mu/n$. Since $0\le z\le1$,
by \eqref{eq:stripmoment} we conclude that
\[
 \int_{H\setminus E}(t-\tau)^2\dd\sigma
 \le r^4\big(J_b+\sigma(\{z>z_*\}\setminus E)\big)
 \le C\frac{r^2}{n}\,\beta .
\]

\subsection{The derivatives at the minimum}\label{sub:weight}
We have proved \eqref{eq:sharp-noholes}. Subtracting $h(\tau)$,
we obtain for every absolutely continuous function $h$ with
$|h'(t)|\le C((t-\tau)_++r^2/n)$
\begin{equation}\label{eq:sharp-linear}
 \left|\int_{\Sn}g h(t)\dd\sigma\right|
 \le C\int_{H\setminus E}(t-\tau)^2\dd\sigma
       +C\frac{r^2}{n}\beta
 \le C\frac{r^2}{n}\beta .
\end{equation}
Similarly, by Cauchy--Schwarz and \eqref{eq:sharp-small},
\[
 \int_{H\setminus E}(t-\tau)|U_g|\dd\sigma
 \le\left(\int_{H\setminus E}(t-\tau)^2\dd\sigma\right)^{1/2}
      \norm{U_g}_2\le C\frac{r^2}{n^2}\,\beta .
\]
This gives the analogue of the second bound of \eqref{eq:sharp-small}
inside the cap.

We claim that at this same minimum
\begin{equation}\label{eq:sharp-orbit}
 \D W=2(n+2)W+O(r^2\beta/n),\qquad
 \partial_e W=(n+2)\tau W+O(r^2\beta/n).
\end{equation}
To see the first identity write $R=(n+2)\As^{-1}+S$. By
\eqref{eq:orbitW} we have
\[
 \D W-2(n+2)W
 =-w\av{f_*,Rf_*}+2\av{g,Sf_*}-\av{g,Sg}.
\]
The first term is bounded in absolute value by $Cnw\Cs(H)$ by
\eqref{eq:spec}, hence by $Cr^2\beta/n$ since $vw\le6\beta$.
For the second we apply \eqref{eq:sharp-pot} and \eqref{eq:sharp-linear}.
For the last we use \eqref{eq:spec} again, obtaining
$|\av{g,Sg}|\le Cn^2\norm{U_g}_2^2\le Cr^2\beta/n$.

For the second identity put $\Phi=J-(n+2)\tau\Q$ with $\tau$ held
fixed. Since $D_e^*=nt-D_e$ and $D_e f_*=r^2\delta_\tau$, the
linearization of $\Phi$ at $f_*$ is the pairing with $h$, where
\begin{align*}
 h&=ntU-(1-t^2)U'+L-(n+2)\tau U,\\
 h'&=nU+[2(t-\tau)-n\tau]U'+f_*-v+L'.
\end{align*}
Here $L=\As^{-1}(r^2\delta_\tau)$, and the formula for $h'$ follows
from the axial Poisson equation away from $\tau$. By \eqref{eq:orbitW}
and the quadratic expansion of $\Phi(f_*-g)$,
\[
 \partial_e W-(n+2)\tau W=\av{g,h}-\Phi(g)-(1-s)J(f_*).
\]
By \eqref{eq:deriv} and \eqref{eq:UL}, writing $d=d(t)$, we have
\[
 h'=\begin{cases}
 nU+\big[2(t-\tau)+n(b_v/v-\tau)\big]U'-v,&t<\tau,\\[2pt]
 nU+2(t-\tau)(1-v)d+(1-v)(1-n\tau d)-nb_vd,&t>\tau .
 \end{cases}
\]
For $\tau<t<1$ we use
\[
 0\le 1-n\tau d(t)\le C(t-\tau+r^2/n).
\]
Indeed $1/(nd(t))$ is the mean of $x\cdot e$ over the cap
$\{x\cdot e>t\}$, so we apply the first moment bound following
\eqref{eq:tail}. On $t<\tau$ we use $n(b_v/v-\tau)\le Cr^2$ and
$(\tau-t)U'\le Cr^2/n$. For the latter bound, on $[1/8,\tau]$ we have
$\tau-t\le Cr^2(\zeta-1)$ and $U'\le C\zeta^{-n/2}/n$ with
$\zeta=(1-t^2)/r^2$ as in the proof of \eqref{eq:capnorm}.
For $t<1/8$ we use $|U'|\le Cr^2\mathrm e^{-cn}$ from
\eqref{eq:strongcap}. Since $b_v\le v\le Cr^2\mathrm e^{-cn}$ and
$n|U|\le C(r^2/n+(t-\tau)_+)$, we get
$|h'|\le C((t-\tau)_++r^2/n)$ on both sides of $\tau$.
Since $U\in C^1$ and $L$ is continuous, the traces of $h$ agree
at $\tau$. Thus $h$ is absolutely continuous and
\eqref{eq:sharp-linear} applies.

For the quadratic term \eqref{eq:Jga} and \eqref{eq:Jgb} give
\begin{align*}
 \Phi(g)&=\frac{n+2}{2}\int(t-\tau)|\grad U_g|^2\dd\sigma
  +\frac{n^2}{2}\int tU_g^2\dd\sigma\\
 &=\frac{n+2}{2}\int(t-\tau)gU_g\dd\sigma
  +\frac{n(n-2)}4\int tU_g^2\dd\sigma .
\end{align*}
Estimating the first integral on the last line separately inside
and outside the cap as above and using \eqref{eq:sharp-small} for
the second gives $\Phi(g)=O(r^2\beta/n)$. Finally
$(1-s)|J(f_*)|=(1-s)nb_v|U(\tau)|\le Cr^2\beta/n$.
This proves \eqref{eq:sharp-orbit}.

\subsection{The choice of the coefficient and the contradiction}\label{sub:weightend}
Let us see how the two conditions in \eqref{eq:sharp-K} enter
the proof. By \eqref{eq:Qbound}, $n\tau W\le\beta-n\tau\Q(g)\le\beta$.
Moreover $W\le\Cs(H)\le Cvr^2/n^2$ by \eqref{eq:Qbound} and
\eqref{eq:strongcap}, and $b_v\ge v/3$. Hence
\[
 2n\tau W=(1+s)n\tau W+(1-s)n\tau W
 \le (1+s)\beta+C(1-s)vr^2/n
 \le (1+C/n)b_v w.
\]
Recall that $I=nb_v/r$. Thus, to compare $n^2(\D+n-1)(KW)$
with \eqref{eq:source}, we would like the leading term of
$(\D+n-1)(KW)$ to be $-2n\tau W/r$.

By \eqref{eq:tau},
\[
 \nabla K=-K'r^2s e,\qquad
 \D K=q\big[(n-2)\tau r^2K'+r^4K''\big].
\]
In the product rule
\[
 \D(KW)=W\D K+2\nabla K\cdot\nabla W+K\D W
\]
the middle term is $-2K'r^2s\,\partial_e W$. Using
\eqref{eq:sharp-orbit} and the derivative bounds for $K$ computed
below, we obtain
\begin{align*}
 (\D+n-1)(KW)&=\Gamma(s)W+O(\beta/(nr)),\\
 \Gamma(s)&=3(n+1)K+s^2\big[(n-2)\tau r^2K'+r^4K''\big]
           -2s(n+2)\tau r^2K'.
\end{align*}
For $s=1$ the terms of order $n$ are $n(3K-\tau r^2K')$.
To obtain $-2n\tau/r$ we impose $r^2K'-3K/\tau=2/r$. Thus
$K=(\ell\tau^3-\tau)/r^3$. On the other hand, in filling the cap we
used $K\le8\cot^3\phi$, see \eqref{eq:sharp-scalar}. The largest
possible $\ell$ as $\tau\uparrow1$ is therefore $9$. Taking the positive
part of this expression for $0<\tau<1$ and setting $K=0$ for
$\tau\le0$ gives precisely \eqref{eq:sharp-cap}.

Direct differentiation gives
\begin{gather*}
 r^5K'=25\tau^2-1,\qquad r^7K''=45\tau+75\tau^3,\\
 3K-6\tau r^2K'+r^4K''=48\tau/r,\qquad \Gamma(1)=(48-2n)\tau/r.
\end{gather*}
Thus $|K|+r^2|K'|+r^4|K''|\le C/r^3$ and $K'>0$ for $\tau>1/3$.
In particular
\begin{align*}
 \Gamma(s)-\Gamma(1)
 &=n(1-s)^2\tau r^2K'+[2w+4(1-s)]\tau r^2K'-wr^4K''\\
 &=n(1-s)^2\tau r^2K'+O(w/r^3)\ge-Cw/r^3 .
\end{align*}
Since $W\le Cvr^2/n^2$ and $vw\le6\beta$, the last error multiplied
by $W$ is $O(\beta/(n^2r))$. We obtain
\begin{equation}\label{eq:sharp-sign}
 (\D+n-1)(KW)\ge -(1+O(1/n))b_v w/r .
\end{equation}

This is the desired bound. Let $\psi=\sqrt I$ and let $C_1/n$ bound
the absolute value of the $O(1/n)$ in \eqref{eq:sharp-sign}.
By our initial choice $M_0\ge2(1+C_1)$. Recalling that
$\eps=M_0/n$ and $I=nb_v/r$, we obtain from \eqref{eq:source} and
\eqref{eq:sharp-sign}
\[
 (\D+n-1)(\psi\V)
 \le -(n-1)Iw+(1-\eps)(1+O(1/n))nIw
 \le -\tfrac12\eps n Iw .
\]
By rotation invariance $z\mapsto\V(E_z)$ on $\HH^{n+1}$ is well defined.
It has a minimum at the origin since $E$ minimizes $\V$ among all sets.
As $\tau>1/3$, the orbit stays locally on the smooth branch of $K$.
Thus near the origin the function is $C^2$ along each geodesic by
the calculations leading to \eqref{eq:source} and \eqref{eq:orbitW}.
At the origin its first derivative vanishes in every direction and
its second derivative is nonnegative. Hence $\nabla\V=0$, and summing
the second derivatives over an orthonormal basis gives $\D\V\ge0$.
The product rule therefore yields
\[
 (\D+n-1)(\psi\V)\ge\V(\D+n-1)\psi .
\]
By \eqref{eq:source} and \eqref{eq:tau},
\[
 \frac{(\D+n-1)\psi}{\psi}
 =(n-1)\big[1-q/2-(n-1)\tau^2q/4\big].
\]
If $q\ge1/2$, the bracket is at most $3/4-(n-1)/72<0$ for $n\ge56$,
since $\tau>1/3$. Thus the lower bound is positive since $\V<0$.
If $q<1/2$, the quotient is at most $n-1$. As $\V\ge-C_2\psi/n$,
with $C_2$ the constant in \eqref{eq:Vbound}, we obtain a lower
bound of $-C_2 I$. But then $w>1/2$ and the upper bound is at most
$-M_0 I/4$. By our initial choice $M_0>4C_2$, so we reach a
contradiction in either case.
This completes the proof of Theorem~\ref{thm:smallcaps}.\qed

\subsection{Passage to Euclidean space}
\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
We fix $n$ sufficiently large and take a bounded set $A\subset\R^n$ of finite
perimeter with $|A|=\omega_n$. We identify $\R^n$ with the tangent
space at a point $o\in\Sn$ and set $E_\delta=\exp_o(\delta A)$
for small $\delta>0$.
The comparison cap may be centered at $o$ since its energy and
perimeter depend only on its mass. The volume element in the rescaled
coordinates is $(1+o(1))\delta^n/S_n$ as $\delta\to0$, uniformly
on bounded sets. Indeed the differential of $x\mapsto\exp_o(\delta x)$
has singular values $\delta$ radially and $\sin(\delta|x|)/|x|$
tangentially, with value $\delta$ at zero. Thus the volume Jacobian
is $\delta^n(1+O(\delta^2))$ and every hypersurface Jacobian is
$\delta^{n-1}(1+O(\delta^2))$.
Consequently the radius of the comparison cap divided by $\delta$
tends to one and so does $r_\delta/\delta$. The area formula gives
\[
 D(E_\delta)=\frac{\delta^{n-1}}{S_n}
 \big(P(A)-n\omega_n+o(1)\big).
\]
The mean-zero kernel of Section~\ref{sub:capestimate} has singularity
\[
 G_{\Sn}(x,y)\sim
 \frac{S_n}{n(n-2)\omega_n}\operatorname{dist}(x,y)^{2-n}
 \qquad(y\to x).
\]
Indeed, in the geodesic distance $\rho=\operatorname{dist}(x,y)$,
\[
 \frac{\mathrm d}{\mathrm d\rho}G_{\Sn}(\cos\rho)
 =-\frac{J_n(\cos\rho)}{c_n\sin^{n-1}\rho}
 \sim-\frac1{c_n\rho^{n-1}}\qquad(\rho\to0).
\]
We integrate from $\rho$ to a fixed distance, using $c_n=n\omega_n/S_n$.
Thus one of the two factors $1/S_n$ in the double integral cancels
and
\[
 W(E_\delta)=\frac{\delta^{n+2}}{S_n}
 \big(\CE(B)-\CE(A)+o(1)\big).
\]
Here we used dominated convergence. On a bounded coordinate ball
the geodesic distance between the images of $x$ and $y$ is
$(1+o(1))\delta|x-y|$, so the kernel at these images multiplied by
$\delta^{n-2}$ is bounded in absolute value by $C_n|x-y|^{2-n}$.
In rescaled normal coordinates the indicators of the comparison caps
converge almost everywhere to $\1_B$ and are eventually supported in $B_2$.

Fix $\eps\in[M_0/n,1)$. We multiply \eqref{eq:sharp-cap} by
$S_n/\delta^{n-1}$ and use
$\delta^3K(\tau_\delta)=(\delta/r_\delta)^3r_\delta^3K(\tau_\delta)\to8$.
Letting $\delta$ tend to zero we obtain
\begin{equation}\label{eq:lowerEuclidean}
 P(A)-n\omega_n\ge8(1-\eps)n^2\big(\CE(B)-\CE(A)\big).
\end{equation}
For an unbounded set we intersect with balls of radii $R_j\uparrow\infty$
chosen by coarea so that $\Ha^{n-1}(A\cap\partial B_{R_j})\to0$ and
the trace formula holds. The perimeters converge by this formula and
lower semicontinuity, and the energies by monotone convergence.
Restoring the volume by dilations tending to the identity preserves
both limits. Taking $\eps=M_0/n$, dividing by $n\omega_n$ and using
\eqref{eq:newton} we get
\[
 \ee(n)\ge 8\left(1-\frac{M_0}n\right)\frac{n}{n^2-4}.
\]
Only now do we let $n$ tend to infinity. The upper bound
\eqref{eq:half} is $8/n-8/(3n^2)+O(n^{-3})$. Combining the two
bounds with the positivity for each fixed $n$ proved after
\eqref{eq:local} and the comparisons following \eqref{eq:half}
proves Theorem~\ref{thm:main}.
\end{proof}

\section{Nonconvexity of minimizers}\label{sec:convex}

We return to the Newtonian interaction in $\R^n$ and use the notation
$p=P/P(B_1)$ and $c=\CE/\CE(B_1)$. By Theorem~\ref{thm:exist}, at
$\eta=\ee(n)$ the ball minimizes together with a set which is not a
ball, provided $n\ge15$. Can this other minimizer be convex?

\begin{theorem}\label{thm:nonconvex}
Fix $0<a<1/2$. For all sufficiently large $n$ and all $\eta$ with
\begin{equation}\label{eq:nonconvex-range}
 \ee(n)\le\eta\le\frac{a}{\log n},
\end{equation}
a non-ball minimizer exists and every such minimizer is nonconvex,
even up to null sets. In particular every minimizer is nonconvex
for $\ee(n)<\eta\le a/\log n$.
\end{theorem}

Let $K$ be a convex minimizer of volume $\omega_n$ and put
$\delta=p(K)-1$. Comparing with the ball we obtain
\[
 \delta\le\eta\big(1-c(K)\big).
\]
We first show that this inequality forces $\delta$ to be
exponentially small in $1/\eta$. The estimate uses the fact that
the intersection of $K$ with every line meeting $K$ is an interval.

\subsection{A chord estimate}

\begin{lemma}[Interaction of convex bodies]\label{lem:convex-energy}
Let $K$ be a convex body of volume $\omega_n$ and set
$\kappa=p(K)^{n/(n-1)}-1$. If $0<\kappa\le1$, then
\begin{equation}\label{eq:convex-energy}
 1-c(K)\le
 (n+2)(1+1/n)\kappa\left(1-\frac{n}{n+2}\kappa^{2/n}\right)
 \le 2(1+1/n)\kappa\log(\mathrm e/\kappa).
\end{equation}
\end{lemma}

\begin{proof}
For $\theta\in\mathbb S^{n-1}$ and $y\in\theta^\perp$ let
$\ell(y,\theta)$ be the length of the chord of $K$ on $y+\R\theta$,
with $\ell(y,\theta)=0$ if the line does not meet $K$.
We denote by $\E_\theta$ the average with respect to the uniform
probability measure on $\mathbb S^{n-1}$. By polar integration
and Fubini's theorem we have
\begin{align*}
 (n-2)\CE(K)
 &=\frac1{2n\omega_n}\int_K\int_K|x-y|^{2-n}\dd y\dd x\\
 &=\frac12\E_\theta\int_K\int_0^\infty
      r\1_K(x+r\theta)\dd r\dd x\\
 &=\E_\theta\int_{\theta^\perp}\frac{\ell(y,\theta)^3}{12}\dd y .
\end{align*}
Indeed, identifying the chord with $[0,\ell]$, its contribution
is $\frac12\int_0^\ell\int_0^{\ell-s}r\dd r\dd s=\ell^3/12$.

To compare this integral with the corresponding one for the ball
we observe that for $\ell>0$
\[
 \frac{\ell^3}{12}
 =\max_{u\in H^1_0(0,\ell)}\int_0^\ell(2u-|u'|^2)\dd s .
\]
The maximum is attained by $u(s)=s(\ell-s)/2$. Given a Lipschitz
function $u$ on $K$ vanishing on $\partial K$, we use its restriction
to each chord as a test function. Since
$\E_\theta|\nabla u\cdot\theta|^2=|\nabla u|^2/n$, we obtain
\begin{equation}\label{eq:chord-test}
 (n-2)\CE(K)\ge\int_K\left(2u-\frac{|\nabla u|^2}n\right)\dd x .
\end{equation}
In the case of the unit ball the function $(1-|x|^2)/2$ gives equality
on every chord. This suggests taking
\[
 D(x)=\operatorname{dist}(x,\partial K),\qquad
 u(x)=\frac{1-(1-D(x))^2}{2}.
\]
We have $D\le1$ by the volume constraint and $|\nabla D|=1$ almost
everywhere in $K$. Thus the integrand in \eqref{eq:chord-test} is
$1-(1+1/n)(1-D)^2$. Let
\[
 K_s=\{x\in K:D(x)\ge s\},\qquad z(s)=\frac{|K_s|}{\omega_n}.
\]
Writing $(1-D)^2=1-2\int_0^D(1-s)\dd s$ and subtracting the
estimate for $K$ from the equality for the ball we get
\begin{equation}\label{eq:chord-deficit}
 1-c(K)\le 2(n+2)(1+1/n)\int_0^1
 (1-s)\big((1-s)^n-z(s)\big)\dd s ,
\end{equation}
where we used $(n-2)\CE(B_1)=\omega_n/(n+2)$.

It remains to estimate from below the volumes of the inner parallel
sets $K_s$ (these are convex since $D$ is concave on $K$, and
$\{x\in K:D(x)=t\}=\partial K_t$ when $t\ge0$ is less than the
inradius).
Let $R=p(K)^{1/(n-1)}$, so that $P(B_R)=P(K)$ and
$R^n=1+\kappa$. Since $K_s+sB_1\subset K$, monotonicity of the
surface area of convex bodies and the Brunn--Minkowski inequality
for surface area \cite[(73) and (74) with $i=1$]{Gardner} give,
whenever $K_s$ has interior,
\[
 R\ge \left(\frac{P(K_s)}{n\omega_n}\right)^{1/(n-1)}+s .
\]
Since $R\ge1$ by isoperimetry, the coarea formula gives, for $0\le s\le1$,
\[
 z(s)\ge 1-n\int_0^s(R-t)^{n-1}\dd t
       =(R-s)^n-\kappa\ge (1-s)^n-\kappa .
\]
Here the coarea integrand is $P(K_t)$ below the inradius of $K$
and vanishes above it.
Using also $z(s)\ge0$, we bound the integral in
\eqref{eq:chord-deficit} by
\[
 \int_0^1 y\min(y^n,\kappa)\dd y
 =\frac{\kappa}{2}\left(1-\frac{n}{n+2}\kappa^{2/n}\right).
\]
This gives the first inequality in \eqref{eq:convex-energy}. For the
second we use $1-\kappa^{2/n}\le (2/n)\log(1/\kappa)$.
\end{proof}

\subsection{The transport from a convex body to the ball}

In this subsection $K$ is any convex body of volume $\omega_n$,
translated so that its barycenter is the origin. Let $T$ be the
Brenier map pushing the uniform probability on $K$ forward to the
uniform probability on $B_1$. In what follows we evaluate derivative
measures on the interior of $K$ and use interior traces on $\partial K$.
We write
\[
 \delta=p(K)-1,\qquad d=n\delta,\qquad W=T-\mathrm{Id}.
\]
We will estimate the mean displacement $\E_K|W|$, where $\E_K$ denotes
the average on $K$.
The factor $n$ in the definition of $d$ comes from the identity
$P(K)-P(B_1)=d\omega_n$. The same notation and conventions apply to
the centered convex bodies in the next two subsections.

Denote by $H(K)$ the best constant in the inequality
\[
 \E_K|u-\E_Ku|\le H(K)\E_K|\nabla u|
\]
for Lipschitz functions. For $u\in BV(\operatorname{int}K)$ we may
replace $\E_K|\nabla u|$ by $|Du|(\operatorname{int}K)/\omega_n$,
by strict approximation with functions smooth on a neighborhood of $K$.
Since the origin is an interior point of $K$, we obtain these by
mollifying the dilated functions $u(\,\cdot\,/(1+\eps))$, which are
defined on $(1+\eps)\operatorname{int}K\supset K$, and letting
$\eps\downarrow0$. By Milman's
equivalence of first moment concentration and Cheeger's inequality
\cite[Theorem~1.5 and Lemma~2.2]{Milman},
\[
 H(K)\le C\sup_{\operatorname{Lip}(u)\le1}\E_K|u-\E_Ku| .
\]
In \cite[Lemma~2.2]{Milman} Cheeger's inequality is written with a
median. Replacing it by the mean costs at most a factor two.
The corresponding supremum on $B_1$ is at most
$1/\sqrt{n+1}$. Indeed the uniform probability measure on
$\mathbb S^{n+1}$ projects onto the uniform law on $B_1$ in the first
$n$ coordinates, and we apply the Poincar\'e inequality on the sphere
to the composition of $u$ with this projection.

Extending $u$ from $K$ to $\R^n$ with the same Lipschitz constant,
we have for $\operatorname{Lip}(u)\le1$
\[
 \E_K|u-\E_Ku|\le \E_{B_1}|u-\E_{B_1}u|+2\E_K|u-u\circ T|.
\]
We conclude that
\begin{equation}\label{eq:cheeger}
 H(K)\le C\big(n^{-1/2}+2\E_K|W|\big).
\end{equation}
Conversely, we can estimate the displacement by applying the
inequality defining $H(K)$ to random linear combinations $Z\cdot W$
of the components of $W$, with $Z$ Gaussian. We do this
in such a way that the constant is independent of the dimension.

\begin{lemma}\label{lem:displacement}
Let $K\subset\R^n$ be a convex body of volume $\omega_n$ with
barycenter at the origin and let $T$ be the Brenier map from the
uniform probability measure on $K$ to that on $B_1$. Set
$\delta=p(K)-1$, $d=n\delta$ and $W=T-\mathrm{Id}$. There are
numerical constants $d_0,C>0$ such that if $d\le d_0$, then
\[
 H(K)\le C/\sqrt n,\qquad \E_K|W|\le C\sqrt{\delta}.
\]
\end{lemma}

\begin{proof}
We recall from the transport proof of the isoperimetric inequality
\cite[proof of Theorem~2.3]{FMP}, applied with $E=K$ and with the
unit ball as Wulff shape, that $DT$ is a positive semidefinite
matrix measure, $\det\nabla T=1$ almost everywhere in $K$ and
$|T|\le1$ also in the sense of traces. Thus, denoting by $\nu$ the
outer unit normal to $K$, we have
\begin{equation}\label{eq:flux}
 n\omega_n\le (\operatorname{tr} DT)(K)
 =\int_{\partial K} T\cdot\nu\dd\Ha^{n-1}
 \le(n+d)\omega_n.
\end{equation}
In fact the arithmetic--geometric mean inequality gives
$\operatorname{tr}\nabla T\ge n$ and the singular part of $DT$
has nonnegative trace.

We claim that we may write $DW=A\dd x+M$ with
\[
 \E_K|A|^2+\frac{|M|(K)}{\omega_n}\le C d ,
\]
where we use the Hilbert--Schmidt norm. Indeed, if $\lambda_i$ are
the eigenvalues of $\nabla T$, then
\[
 \sum_{i=1}^n(\lambda_i-1-\log\lambda_i)
 =\operatorname{tr}\nabla T-n .
\]
For $0<\lambda_i\le2$ the summand bounds a constant times
$(\lambda_i-1)^2$ from below, and for $\lambda_i>2$ it bounds a
constant times $\lambda_i-1$ from below. In the spectral decomposition
of $\nabla W$ we keep in $A$ the terms with $\lambda_i\le2$. The
remaining terms and the singular part of $DT$ give $M$. For both
contributions to $M$ we use that the Hilbert--Schmidt norm of a
positive semidefinite matrix is bounded by its trace. The claim
follows from \eqref{eq:flux}.

Since the two barycenters coincide we have $\E_K W=0$. Let $Z$ be
a standard Gaussian vector in $\R^n$. We apply the $BV$ inequality
to $Z\cdot W$ and average in $Z$. For any vector $w$ and matrix $N$
we have
\[
 \E|Z\cdot w|=\sqrt{2/\pi}\,|w|,\qquad
 \E|N^\top Z|\le(\E|N^\top Z|^2)^{1/2}=|N|.
\]
Using the latter estimate also for the density of $M$ with respect
to $|M|$, we obtain
\[
 \E_K|W|\le C H(K)\left(\E_K|A|+\frac{|M|(K)}{\omega_n}\right)
 \le C H(K)(\sqrt d+d).
\]
Substituting in \eqref{eq:cheeger} and choosing $d_0$ sufficiently
small we get $H(K)\le C/\sqrt n$ (note that $H(K)<\infty$ by
\eqref{eq:cheeger}, since $K$ is bounded). The last inequality now gives
$\E_K|W|\le C\sqrt{d/n}=C\sqrt\delta$, as desired.
\end{proof}

\subsection{A test in the Dirichlet principle}

When the deficit is exponentially small in $n$ we can use the
preceding lemma to estimate the tangential gradient of the radial
function of $K$. To see why this is useful, consider on each ray
the potential of the ball having the same radius as $K$ in that
direction. In the Dirichlet principle for this test function, we
only have to estimate the angular part of the Dirichlet integral.

\begin{lemma}[Convex bodies with exponentially small deficit]\label{lem:rigidity}
Fix $\gamma>0$. For all sufficiently large $n$ depending on $\gamma$,
if $K$ is a convex body of volume $\omega_n$ with
$\delta=p(K)-1\le\mathrm e^{-\gamma n}$, then
\begin{equation}\label{eq:convex-rigidity}
 1-c(K)\le C_\gamma\sqrt n\,\delta .
\end{equation}
\end{lemma}

\begin{proof}
As before we center $K$ at its barycenter. Let $Y$ be uniform on $K$
and $X=T(Y)$, so that $X$ is uniform on $B_1$. By
Lemma~\ref{lem:displacement} we have $\E|X-Y|\le C\mathrm e^{-\gamma n/2}$,
since $d=n\delta\le n\mathrm e^{-\gamma n}\le d_0$ for $n$ large,
depending on $\gamma$. We first show that for some
$0<r<R$ depending only on $\gamma$ we have
\begin{equation}\label{eq:radii}
 B_r\subset K\subset B_R .
\end{equation}
Indeed, if the support function of $K$ in some direction $e$ is
less than $r$, then $|X-Y|\ge r$ on the event $2r\le X\cdot e\le3r$.
For $3r<1$ the probability of this event is at least
\[
 r\,\frac{\omega_{n-1}}{\omega_n}(1-9r^2)^{(n-1)/2}.
\]
Choose $r$ so small that $1-9r^2>\mathrm e^{-\gamma}$. Since
$\omega_{n-1}/\omega_n\ge1/2$, the two bounds
\[
 r^2\frac{\omega_{n-1}}{\omega_n}(1-9r^2)^{(n-1)/2}
 \le\E|X-Y|\le C\mathrm e^{-\gamma n/2}
\]
are incompatible for large $n$.
On the other hand,
$|K\setminus B_2|/\omega_n\le\E|X-Y|$. If $y\in K$ and $|y|\ge R>5$,
then for $t=5/R$ we have
\[
 (1-t)(K\cap B_2)+ty\subset K\setminus B_2 .
\]
The set on the left has volume at least $(1-5/R)^n\omega_n/2$,
since $|K\cap B_2|\ge(1-\E|X-Y|)\omega_n\ge\omega_n/2$.
This exceeds the upper bound $C\mathrm e^{-\gamma n/2}\omega_n$
on $|K\setminus B_2|$ for large $n$ if $1-5/R>\mathrm e^{-\gamma/2}$.
In the rest of the proof the constants may depend on $\gamma$.

\smallskip
\noindent\emph{The displacement on the boundary.}
By \eqref{eq:flux} the trace of $T$ is close to the normal $\nu$ in
$L^2(\partial K)$. To compare $\nu$ with the position vector we have
to estimate also the trace of $W$. Set $G=|W|^2$ and $\overline G=\E_K G$.
We claim that
\[
 \frac{|DG|(K)}{\omega_n}\le C\big(\sqrt{\overline G\,d}+d\big).
\]
Indeed, write $DW=A\dd x+M$ as in the proof of
Lemma~\ref{lem:displacement}. Since $|W|\le 1+R$, we have $G=F(W)$
for the globally Lipschitz $C^1$ function
\[
 F(w)=|w|^2-(|w|-L)_+^2,\qquad L=1+R .
\]
Since $\nabla F(w)=2w$ for $|w|\le L$ and
$\operatorname{Lip}(F)=2L$, the $BV$ chain rule
\cite[Theorem~3.96]{AFP} gives $|DG-2A^\top W\dd x|\le 2L|M|$
as measures. Thus by Cauchy--Schwarz
\[
 \frac{|DG|(K)}{\omega_n}
 \le 2\sqrt{\overline G}\,(\E_K|A|^2)^{1/2}
      +2L\,\frac{|M|(K)}{\omega_n}
 \le C\big(\sqrt{\overline G\,d}+d\big).
\]
Since $F$ is Lipschitz, the interior trace of $G$ is the squared
norm of the interior trace of $W$.

A median of $G$ is at most $4(\E_K|W|)^2\le Cd/n$, and its distance
from $\overline G$ is at most $2\E_K|G-\overline G|$. Thus by
Lemma~\ref{lem:displacement},
\[
 \overline G\le C d/n+2\E_K|G-\overline G|
 \le C d/n+\frac C{\sqrt n}\big(\sqrt{\overline G\,d}+d\big).
\]
Absorbing $\overline G/2$ on the left gives $\overline G\le Cd/\sqrt n$. Since
$x\cdot\nu\ge r$ on $\partial K$ by \eqref{eq:radii}, integrating
the divergence of $xG$ gives
\[
 \frac{r}{n\omega_n}\int_{\partial K}G\dd\Ha^{n-1}
 \le \overline G+\frac{R}{n\omega_n}|DG|(K)\le C d/\sqrt n .
\]
On the other hand $|\nu-T|^2\le2(1-T\cdot\nu)$, whose integral
over $\partial K$ is bounded by $2d\omega_n$ by \eqref{eq:flux}.
Combining the two estimates yields
\begin{equation}\label{eq:normal-transport}
 \frac1{n\omega_n}\int_{\partial K}|\nu-x|^2\dd\Ha^{n-1}
 \le C d/\sqrt n .
\end{equation}

\smallskip
\noindent\emph{The angular derivatives.}
Denote by $\rho$ the radial function of $K$. It is positive and
Lipschitz by convexity and \eqref{eq:radii}. At $x=\rho(\theta)\theta$
we have almost everywhere
\[
 \nu\cdot\theta=(1+|\nabla_\theta\log\rho|^2)^{-1/2}\ge r/R,\qquad
 1-(\nu\cdot\theta)^2\le|\nu-x|^2 ,
\]
where $\nabla_\theta$ denotes the gradient on $\mathbb S^{n-1}$.
The latter inequality follows by projecting $\nu-x$ onto
$\theta^\perp$. The area element of the radial graph is
$\rho^{n-1}/(\nu\cdot\theta)$ times that of $\mathbb S^{n-1}$.
Hence \eqref{eq:normal-transport} gives
\[
 \E_\theta\rho^n|\nabla_\theta\rho|^2
 =\frac1{n\omega_n}\int_{\partial K}\rho^3
 \frac{1-(\nu\cdot\theta)^2}{\nu\cdot\theta}\dd\Ha^{n-1}
 \le C d/\sqrt n ,
\]
using $\rho\le R$ and $\nu\cdot\theta\ge r/R$.

We now use the Dirichlet principle
\[
 \CE(K)=\sup_{V\in\dot H^1(\R^n)}
 \left\{\int_K V\dd x-\frac12\int_{\R^n}|\nabla V|^2\dd x\right\},
\]
which follows by completing the square with $\nabla U_K$. Write
$U_{B_\rho}(s)$ for the value of the potential of the ball $B_\rho$
at distance $s$ from the origin, and take
$V(s\theta)=U_{B_{\rho(\theta)}}(s)$ for $s>0$. By \eqref{eq:newton},
$V$ is bounded near the origin and $|\nabla V|=O(s^{-1})$ there, so
$V\in H^1_{\mathrm{loc}}(\R^n)$ since $n\ge3$. At infinity
$V=O(s^{2-n})$ and $|\nabla V|=O(s^{1-n})$, so $V\in\dot H^1(\R^n)$.

On each ray the radial part of the calculation is the same as for a
ball. Thus
\[
 \int_K V\dd x=\int_{\R^n}|\partial_s V|^2\dd x
 =2\CE(B_1)\E_\theta\rho^{n+2}.
\]
For the angular part we differentiate the ball potential with respect
to its radius. By \eqref{eq:newton},
\[
 \partial_\rho U_{B_\rho}(s)=\frac{\rho}{n-2}
 \begin{cases}
  1&\text{if }s\le\rho,\\
  (\rho/s)^{n-2}&\text{if }s>\rho .
 \end{cases}
\]
Thus the two intervals give equal contributions,
\[
 \int_0^\rho|\partial_\rho U_{B_\rho}(s)|^2s^{n-3}\dd s
 =\int_\rho^\infty|\partial_\rho U_{B_\rho}(s)|^2s^{n-3}\dd s
 =\frac{\rho^n}{(n-2)^3}.
\]
Putting $\rho=\rho(\theta)$ and integrating in $\theta$ we obtain
\[
 c(K)\ge\E_\theta\rho^{n+2}
  -\frac{n(n+2)}{(n-2)^2}\E_\theta\rho^n|\nabla_\theta\rho|^2
 \ge 1-Cd/\sqrt n .
\]
In the last inequality we used $\E_\theta\rho^n=1$ and Jensen's
inequality. Since $d=n\delta$, this proves \eqref{eq:convex-rigidity}.
\end{proof}

\subsection{A cavity in a convex minimizer}

\begin{proof}[Proof of Theorem~\ref{thm:nonconvex}]
The existence of a non-ball minimizer follows from
Theorem~\ref{thm:exist} since $a/\log n<\beta_n<U_n$ for large $n$.
Suppose that along a sequence $n\to\infty$ there are parameters
in \eqref{eq:nonconvex-range} for which a non-ball minimizer agrees
almost everywhere with a convex set. The closure $K$ of this convex
set is a convex body since its volume is positive and finite.
Since $\partial K$ has zero Lebesgue measure, $K$ agrees almost
everywhere with the minimizer.
By isoperimetry and comparison with the ball,
\[
 0<\delta=p(K)-1\le\eta\big(1-c(K)\big)\le\eta=o(1).
\]
Thus $\kappa=(1+\delta)^{n/(n-1)}-1=(1+o(1))\delta$. Dividing by
$\delta$ and using Lemma~\ref{lem:convex-energy} we obtain
$1\le(2+o(1))\eta\log(\mathrm e/\kappa)$, i.e.,
\begin{equation}\label{eq:exp-convex}
 \delta\le\exp\left(-\frac{1-o(1)}{2\eta}\right).
\end{equation}

If $n\eta\le9$ along a subsequence, then $\delta\le\mathrm e^{-n/20}$
for large $n$. Applying Lemma~\ref{lem:rigidity} with $\gamma=1/20$
gives
\[
 0<\delta\le\eta(1-c(K))\le C\eta\sqrt n\,\delta=o(\delta),
\]
a contradiction.

It remains to consider $n\eta>9$. Here we use the assumption $a<1/2$.
Indeed, by \eqref{eq:exp-convex},
\[
 d=n\delta\le n^{1-1/(2a)+o(1)}=o(1).
\]
Center $K$ at its barycenter and let $Y$ be uniform on $K$ and
$X=T(Y)$. By Lemma~\ref{lem:displacement},
$\E|X-Y|\le C\sqrt{\delta}=o(n^{-1/2})$.

\smallskip
\noindent\emph{The part of a smaller ball contained in $K$.}
We first show that $K$ contains $B_{b/\sqrt n}$ for some numerical
$b>0$. Indeed, denoting by $h_K$ its support function, for every
unit vector $e$ we have $h_K(e)\ge0$ since $0=\E Y\in K$. Thus
\[
 h_K(e)\ge \E(e\cdot Y)_+\ge \E(e\cdot X)_+-o(n^{-1/2}).
\]
The error is uniform in $e$ and
$\E(e\cdot X)_+=\omega_{n-1}/[(n+1)\omega_n]\asymp n^{-1/2}$.
For fixed $0<h<1$ we now write
\[
 hX=hY+(1-h)\frac{h(X-Y)}{1-h}.
\]
On the event $|X-Y|\le b(1-h)/(h\sqrt n)$ this is a convex
combination of two points of $K$. Since $hX$ is uniform on $B_h$,
Markov's inequality gives
\begin{equation}\label{eq:convex-fill}
 \frac{|B_h\setminus K|}{|B_h|}
 \le \frac{h\sqrt n}{b(1-h)}\E|X-Y|=o(1).
\end{equation}
In particular the error is small compared with the volume of the
ball we wish to remove, even for $h=1/2$.

We also need an estimate on spheres. Let $f(r)$ be the fraction of
directions $\theta$ for which $r\theta\notin K$. Since $K$ is convex
and contains the origin, $f$ is nondecreasing. Integrating between
$g$ and $h$ gives
\[
 (1-(g/h)^n)f(g)\le |B_h\setminus K|/|B_h|\qquad(0<g<h<1).
\]
For each fixed $0<g<1$ take any fixed $h\in(g,1)$ in
\eqref{eq:convex-fill}. It follows that $f(r)=o(1)$ uniformly for
$0<r\le g$.

\smallskip
\noindent\emph{Removing the central part.}
Take $h=1/2$, fix $h<g<1$ and put
$K_{\mathrm{in}}=K\cap B_h$, $K_{\mathrm{out}}=K\setminus B_h$.
To estimate the decrease in interaction it suffices to consider the
interaction of $K_{\mathrm{in}}$ with $K\cap(B_g\setminus B_h)$. By
\eqref{eq:newton} the potential of $B_g\setminus B_h$ on $B_h$
is constant and equal to $(g^2-h^2)/(2(n-2))$. Thus
\begin{align*}
 \CE(K)-\CE(K_{\mathrm{out}})
 &\ge\int_{K_{\mathrm{in}}} U_{K\cap(B_g\setminus B_h)}\dd x\\
 &\ge |K_{\mathrm{in}}|\,\frac{g^2-h^2}{2(n-2)}
       -\int_{(B_g\setminus B_h)\setminus K}U_{B_h}\dd x\\
 &=(1-o(1))\omega_n h^n\frac{g^2-h^2}{2(n-2)}.
\end{align*}
Indeed we used symmetry of the kernel and $U_{K_{\mathrm{in}}}\le U_{B_h}$
for the second inequality. Since $U_{B_h}$ is radial, the last integral is at
most $f(g)$ times its integral over the entire annulus. By symmetry
the latter integral is $|B_h|(g^2-h^2)/(2(n-2))$, and
$|K_{\mathrm{in}}|=(1-o(1))|B_h|$ by \eqref{eq:convex-fill}.

Finally we restore the volume. Put $t=|K_{\mathrm{in}}|/\omega_n\le h^n$
and $\widetilde K_{\mathrm{out}}=(1-t)^{-1/n}K_{\mathrm{out}}$.
Since $P(K_{\mathrm{out}})\le P(K)+P(B_h)$
and $p(K)=1+o(1)$, we have
\[
 p(\widetilde K_{\mathrm{out}})-p(K)
 \le (1-t)^{-(n-1)/n}\big(p(K)+h^{n-1}\big)-p(K)
 \le h^n\left(1+\frac1h+o(1)\right).
\]
The increase in the weighted interaction due to the dilation is at
most $\eta((1-t)^{-(n+2)/n}-1)=O(\eta h^n)$, since
$c(K_{\mathrm{out}})\le c(K)\le1$.
Dividing the preceding estimate for the decrease in interaction by
$\CE(B_1)=\omega_n/(n^2-4)$ we conclude that
\[
 \frac{\F_\eta(\widetilde K_{\mathrm{out}})-\F_\eta(K)}{h^n}
 \le 1+\frac1h+o(1)
      -n\eta\left(\frac{g^2-h^2}{2}-o(1)\right).
\]
Choose $g\in(\sqrt{11/12},1)$. Then $9(g^2-h^2)/2>3=1+1/h$.
Since $n\eta>9$, the right-hand side is negative for large $n$,
contradicting the minimality of $K$.
\end{proof}

\section{Riesz interactions}\label{sec:riesz}

Let $\alpha=n-\lambda$, so that $0<\alpha<n$ and the Newtonian case
corresponds to $\alpha=2$. We use the deficits $d_P=p-1$ and $d_C=1-c$
from \eqref{eq:threshold}, with $c=D_\lambda/D_\lambda(B)$. For the
shells $A_h$ introduced in Section~\ref{sec:obstruction}, set
\[
 \esh(n,\lambda)=\inf_{h>0}\frac{d_P(A_h)}{d_C(A_h)},\qquad
 \kappa=\kappa_{n,\alpha}=\frac{2\alpha D_\lambda(B)}{n\omega_n^2}.
\]
Then $\eta_{n,\lambda}\le\esh(n,\lambda)$, and
$\esh(n,n-2)=\erad(n)$ by Theorem~\ref{thm:radial}. Whenever
$\esh(n,\lambda)<\beta_{n,\lambda}$, some shell satisfies the
strict comparison required in \eqref{eq:witness}. There is therefore
an open interval of masses containing $m_*$ on which minimizers
exist and none is a ball.

The interaction removed by making the cavity is determined by the
potential of the outer ball averaged over the inner one. We first
compute this average. We then use it to identify explicit dimensions
for the shell comparison and to determine how the best radius
depends on the kernel as the dimension grows.

\subsection{The interaction of two concentric balls}

Put $u=\alpha/2$ and $q=n/2$, and let $Z$ have the beta distribution
with parameters $q-u$ and $1+u$. For $0<s\le1$ we have
\begin{equation}\label{eq:mixed}
\begin{aligned}
 M(s)&:=\frac{\alpha}{n\omega_n|B_s|}
       \int_{B_s}\int_B|x-y|^{-\lambda}\dd y\dd x
       =\E(1-s^2 Z)^u,\\
 \kappa&=\frac{\Gamma(1+2u)\Gamma(1+q)}
              {\Gamma(1+u)\Gamma(1+q+u)} .
\end{aligned}
\end{equation}
To see this, define $f(x)=\alpha\int_B|x-y|^{-\lambda}\dd y/(n\omega_n)$.
Then $f$ is radial, $f(0)=1$ by polar integration, and its
distributional gradient is
\[
 \nabla f(x)=-\frac{\alpha}{n\omega_n}
        \int_{\partial B}|x-y|^{-\lambda}y\dd\Ha^{n-1}(y).
\]
The last integral is real analytic in $B$, since for $x$ in a compact
subset of $B$ and $y\in\partial B$ the difference $x-y$ stays away
from zero. Thus $f$ is real analytic in $B$. For the radial Taylor
coefficients, it suffices to compute the iterated Laplacians at zero.
In $\Delta^kf=\operatorname{div}(\Delta^{k-1}\nabla f)$ we use
$\Delta|x|^{-l}=l(l+2-n)|x|^{-l-2}$ off the origin. At $x=0$ the
divergence uses $\nabla_x|x-y|^{-l}\big|_{x=0}\cdot y=l$ for
$y\in\partial B$ and $l=\lambda+2k-2$. With the minus sign from the
boundary integral, this gives
\[
 \Delta^k f(0)=
 -\alpha(\lambda+2k-2)
    \prod_{j=0}^{k-2}(\lambda+2j)(\lambda+2j+2-n)
 =4^k(q-u)_k(-u)_k,\qquad k\ge1 .
\]
Here the product for $k=1$ is empty and $(a)_k$ is the rising
factorial. Since $\Delta^k|x|^{2k}=4^k k!(q)_k$ and the mean of
$|x|^{2k}$ on $B_s$ is $s^{2k}q/(q+k)$, the Taylor series of $M$ is
\[
 \sum_{k\ge0}\frac{(q-u)_k(-u)_k}{k!(q+1)_k}\,s^{2k}.
\]
On the other hand, $\E Z^k=(q-u)_k/(q+1)_k$. Inserting these moments
in the binomial series gives the first identity in \eqref{eq:mixed}
near zero. Both $M(s)=\omega_n^{-1}\int_B f(sx)\dd x$ and
$\E(1-s^2Z)^u$ extend real analytically to $(-1,1)$, so the identity
holds for $0<s<1$. For $s=1$ we pass to the
limit in both averages. The potential is bounded on $B$, since the
kernel is integrable on $B_2$. The beta integral for $\E(1-Z)^u$
then gives the stated formula for $M(1)=\kappa$. For $\alpha=2$, the
series stops after the quadratic term and gives
$M(s)=1-s^2(n-2)/(n+2)$ and $\kappa=4/(n+2)$.

We will also need a lower bound that does not involve the parameters
of the beta distribution. If $L(x,\theta)$ is the distance from
$x\in B$ to $\partial B$ along a unit direction $\theta$, polar
integration about $x$ expresses $f(x)$ as the spherical average of
$L(x,\theta)^\alpha$. The two distances in opposite directions satisfy
$L(x,\theta)L(x,-\theta)=1-|x|^2$. The arithmetic--geometric mean
inequality therefore yields
\begin{equation}\label{eq:ray}
 M(s)\ge \frac{1}{|B_s|}\int_{B_s}(1-|x|^2)^u\dd x
 \ge (1-s^2)^u .
\end{equation}
At $s=1$ the same representation expresses $\kappa$ as a moment of
the exit distance, with $x$ uniform in $B$ and $\theta$ uniform on
the unit sphere. H\"older's inequality gives log-convexity in $\alpha$.
The continuous extensions satisfy $\kappa_{n,0}=\kappa_{n,n}=1$
by \eqref{eq:mixed}.

Let $t=h^n$ and $R=(1+t)^{1/n}$. Expanding $D_\lambda(A_h)$ gives
the self-interactions of $B_R$ and $B_h$ minus their mixed integral.
The self-interaction of $B_R$ is $R^{n+\alpha}D_\lambda(B)$.
In the mixed integral we rescale by $R$ and apply \eqref{eq:mixed}
at $s=h/R$. Thus the shell deficit satisfies
\begin{equation}\label{eq:rieszshell}
 \frac{d_C}{t}
 =\frac{2R^\alpha M(h/R)}{\kappa}-h^\alpha
  -\frac{(1+t)^{1+\alpha/n}-1}{t}.
\end{equation}
At $\alpha=2$ this recovers \eqref{eq:shell}. For $0<h\le1$ the
formula for $M$ gives $M(h/R)\ge M(h)\ge\kappa$. The last quotient
in \eqref{eq:rieszshell} is at most $(1+\alpha/n)R^\alpha$ by the
mean-value theorem. Since $2M(h)/\kappa-1-\alpha/n>0$ and $R\ge1$,
we obtain
\begin{equation}\label{eq:rieszbounds}
 \frac{d_C}{t}\ge \frac{2M(h)}{\kappa}-1-\frac\alpha n-h^\alpha
 \quad (0<h\le1),\qquad
 \frac1h\le\frac{d_P}{t}<1-\frac1n+\frac1h .
\end{equation}
The perimeter bounds follow from $d_P/t=((1+t)^{1-1/n}-1)/t+1/h$
and strict concavity. They hold for every $h>0$.

\subsection{Explicit dimensions}

\begin{theorem}\label{thm:rieszfinite}
Let $0<\alpha\le2$ and $\lambda=n-\alpha$. If $n\ge15$, then
$A_{1/2}$ satisfies $d_P<\beta_{n,\lambda}d_C$. If $n\ge16$, the same
shell also satisfies $\alpha d_P<d_C$.
For each $n\in\{12,13,14\}$, the shell $A_{5/9}$ satisfies
$d_P<\beta_{n,\lambda}d_C$ for all sufficiently small $\alpha>0$.
\end{theorem}

\begin{proof}
Write $\delta_n=(\log 2)/n$. From \eqref{eq:two},
$\beta_{n,\lambda}=(\mathrm e^{\delta_n}-1)/
(1-\mathrm e^{-\alpha\delta_n})>1/\alpha$. Thus it
suffices to prove $\alpha d_P<d_C$ when $n\ge16$. For $h=1/2$,
the perimeter upper bound in \eqref{eq:rieszbounds} shows that we
need a lower bound on $d_C/t$ of $6u-2u/n$. The strict perimeter
bound will be useful at the endpoint $n=16$, $\alpha=2$.

For $0<u\le1$ and $0<x\le1$, we use
\begin{equation}\label{eq:power}
 x^u\ge 1-u(1-x)-\frac{u(1-u)}{2x}(1-x)^2 .
\end{equation}
Indeed, in the binomial series in $1-x$ the coefficients after the
linear term have absolute values at most $u(1-u)/2$. Summing the
geometric series bounds their total contribution from below.
Set
\[
 Q=1-\frac{7u-u^2}{24},\qquad
 J_n=1-\frac{n-2u}{n+2}(1-Q),\qquad W=\left(\frac{3-u}{3+u}\right)^2 .
\]
By \eqref{eq:power} at $x=3/4$ we have $(3/4)^u\ge Q$. The chord
bound for the concave function $z\mapsto(1-z/4)^u$ on $[0,1]$ and
$\E Z=(n-2u)/(n+2)$ give $M(1/2)\ge J_n$. We also have
$4^{-u}\le W$, since
$\operatorname{arctanh}(u/3)\le u\operatorname{arctanh}(1/3)$.

Put $T_n=1/\kappa_{n,\alpha}$. We first bound $T_nJ_n$ from below by
its value in dimension $16$. To see that the product is increasing
for real $n\ge16$, write $\psi=(\log\Gamma)'$. The inequality
$\psi'(x)=\sum_{j\ge0}(x+j)^{-2}\ge 1/x$ gives
\[
 \partial_n\log T_n=\frac{\psi(1+n/2+u)-\psi(1+n/2)}{2}
 \ge\frac{u}{n+2+2u}.
\]
Since $J_n\ge Q\ge3/4$ and $1-Q\le7u/24$, we have
\[
 -\partial_n\log J_n=\frac{(2+2u)(1-Q)}{(n+2)^2J_n}
 \le\frac{14u}{9(n+2)^2}.
\]
The first bound exceeds the second. In dimension $16$,
\eqref{eq:mixed} and the gamma recurrence give
\[
 T_{16}=\frac{\Gamma(9+u)^2}{\Gamma(9)\Gamma(9+2u)}
        \prod_{j=1}^8\frac{j+2u}{j+u}
 \ge \frac9{9+u}\prod_{j=1}^8\frac{j+2u}{j+u}=:A .
\]
The inequality follows by comparing $\Gamma(x+u)/\Gamma(x+1)$ at
$x=9$ and $x=9+u$, since this ratio is nonincreasing by
log-convexity of $\Gamma$. In $A$ the numerator factors
$2j+2u=2(j+u)$ for $1\le j\le4$ cancel the corresponding denominator
factors. This leaves numerator $9\cdot2^4\prod_{j=1}^4(2j-1+2u)$
and denominator $\prod_{j=5}^9(u+j)$. Thus
$P_7=(u+3)^2\prod_{j=5}^9(u+j)$ is the least common denominator of
$A$ and $W$, and direct expansion gives
\[
\begin{aligned}
 3P_7(2AJ_{16}-1-W-6u)
  =2u(1-u)\big(&5778+39159u+36411u^2-40u^3\\
                &{}-7962u^4-2035u^5+9u^6+32u^7\big)\ge0 .
\end{aligned}
\]
Indeed, the sum of the three negative terms in the polynomial is at
least $-(40+7962+2035)u^2$ on $[0,1]$. Thus
$2T_nJ_n\ge1+W+6u$ when $n\ge16$. Substitution in
\eqref{eq:rieszbounds} gives $d_C/t\ge6u-2u/n$ and hence
$d_C>\alpha d_P$. This proves both inequalities in these dimensions.

In dimension $15$ we use the gap between $\beta_{15,\lambda}$ and
$1/\alpha$. The ratio $T_{15}/T_{16}$ equals $\E X^u$ for a beta
variable $X$ with parameters $17/2$ and $1/2$. Apply \eqref{eq:power}
using $\E(1-X)=1/18$ and $\E[(1-X)^2/X]=1/90$ to obtain
\[
 \frac{T_{15}}{T_{16}}\ge 1-\frac{11u-u^2}{180}=:D_{15},\qquad
 \frac{D_{15} J_{15}}{J_{16}}\ge 1-\frac{u(193-23u)}{3240}=:G_{15} .
\]
For the second inequality, write $D_{15}J_{15}/J_{16}$ as $D_{15}$
plus $D_{15}(J_{15}-J_{16})/J_{16}$. Here
$J_{15}-J_{16}=2(1+u)(1-Q)/306$, $D_{15}\ge17/18$, $J_{16}\le1$ and
$1-Q\ge u/4$. With $\delta_{15}=(\log 2)/15$, we also have
\[
 \frac1{\beta_{15,\lambda}}
 \le 2u\,\frac{1-u\delta_{15}+2u^2\delta_{15}^2/3}{1+\delta_{15}/2}
 \le 2u\left(1-\frac{11}{500}(1+2u)\right)=:B_* .
\]
The first bound follows by estimating $1-\mathrm e^{-2u\delta_{15}}$
to third order and $\mathrm e^{\delta_{15}}-1$ from below to second
order. For the second bound, $23/500<\delta_{15}<47/1000$. On
$[23/500,47/1000]$ the fraction decreases with $\delta$. Its
derivative has the sign of $2\delta^2u^2+8\delta u^2-6u-3$, which is
negative because $2\delta^2+8\delta<1$ and $0<u\le1$. At
$\delta=23/500$, replace $u^2$ by $u$ in the numerator
and compare the resulting affine functions at $u=0$ and $u=1$.

We have $2T_{15}J_{15}\ge G_{15}(1+W+6u)$ by the dimension-$16$
bound. The perimeter estimate is $d_P/t<44/15$, so the comparison
follows from
\[
\begin{aligned}
 &G_{15}(1+W+6u)-1-W-\frac{2u}{15}-\frac{44}{15}B_*\\
 &\hspace{16mm}=
 \frac{u(8625u^4+34522u^3-40982u^2+1764u+18099)}
      {202500(u+3)^2}>0 .
\end{aligned}
\]
Indeed, the arithmetic--geometric mean inequality applied to
$17261u^3$, $17261u^3$ and $18099$ gives
$34522u^3+18099>40982u^2$, since
$27\cdot17261^2\cdot18099>40982^3$. Together with
\eqref{eq:rieszbounds} this proves the claim at $n=15$.

In dimensions $12$, $13$ and $14$ we let $\alpha\downarrow0$.
Both $d_C$ and $1/\beta_{n,\lambda}$ tend to zero. We choose
$h=5/9$ since this gives a strict inequality between the first-order
terms in all three dimensions. With
$H_s=\psi(1+s)-\psi(1)$, differentiation of \eqref{eq:mixed} gives
$\left.\partial_\alpha\log\kappa_{n,\alpha}\right|_{\alpha=0}=-H_{n/2}/2$.
By \eqref{eq:ray} and \eqref{eq:rieszbounds},
\[
\begin{aligned}
 \liminf_{\alpha\downarrow0}\frac{d_C}{\alpha t}
 &\ge H_{n/2}-\log h-\frac1n+
       \frac1{|B_h|}\int_{B_h}\log(1-|x|^2)\dd x\\
 &\ge \frac{49}{20}+\frac{n-12}{14}-\log h-\frac1n
       +\frac{n\log(1-h^2)}{n+4}
       -\left(\frac n{n+2}-\frac n{n+4}\right)h^2 .
\end{aligned}
\]
In the first line the averaged logarithm comes from the derivative
of $(1-|x|^2)^{\alpha/2}$ in \eqref{eq:ray}. In the second line we
used the chord of the concave function $H_s$ between $6$ and $7$.
For the logarithm we expand in powers of $|x|^2$, keep the first
moment exactly and estimate the moments of $|x|^{2k}$ for $k\ge2$
by $nh^{2k}/(n+4)$. Multiplying the last line by
$1+(\log 2)/(2n)\le\lim_{\alpha\downarrow0}\alpha\beta_{n,\lambda}$
gives lower bounds $2.720$, $2.790$ and $2.860$ for $n=12,13,14$,
respectively. These follow from $\log2>0.693$, $\log(9/5)>0.5877$
and $\log(56/81)>-0.3692$, for example by the series for
$\operatorname{arctanh}$. Each bound exceeds $1-1/n+1/h$.
Thus for all sufficiently small $\alpha>0$, \eqref{eq:rieszbounds}
gives $\beta_{n,\lambda}d_C>d_P$ in each of these dimensions.
\end{proof}

In each regime of Theorem~\ref{thm:rieszfinite}, \eqref{eq:witness}
gives non-ball minimizers on an open interval of masses containing $m_*$.

\subsection{High-dimensional limits}

For fixed $n$, \eqref{eq:rieszshell} gives $d_C=O(h^n)$ as
$h\downarrow0$, locally uniformly in $\lambda\in(0,n)$. Also
$d_P\ge h^{n-1}$, so $d_P/d_C$ diverges there. At infinity the same
perimeter bound and $d_C\le1$ give divergence. For $h>0$, the shell
is different from a ball up to translations, and $d_C>0$ by strict
rearrangement \cite[Theorem~2]{BH}. The ratio is continuous in
$h$ and $\lambda$ by dominated convergence. Thus for $\lambda$ in
a neighborhood of any given exponent the infimum can be taken over
a common compact interval of radii. It is attained, positive and
continuous in $\lambda$.

We first keep the order of the interaction fixed. A cavity with
fixed inner radius is suited to finding the lowest shell deficit ratio.
To give a mass interval extending beyond the equal split, we need a
strict improvement there which stays bounded away from zero. For
this purpose we will let the radius tend to one while keeping the
ratio $t=|B_h|/|B|$ fixed.

\begin{theorem}[Fixed order]\label{thm:rieszfixed}
For each fixed $\alpha>0$,
\begin{equation}\label{eq:rieszfixed}
 \lim_{n\to\infty} n^{\alpha/2}\esh(n,n-\alpha)
 =\frac{k_\alpha}2\min_{0<h<1}\frac{1+1/h}{(1-h^2)^{\alpha/2}},
 \qquad k_\alpha=\frac{2^{3\alpha/2}\Gamma((1+\alpha)/2)}{\sqrt\pi}.
\end{equation}
The optimal limiting radius solves $\alpha h^2=1-h$. There exists
$\delta_\alpha>0$ such that, for all sufficiently large $n$, minimizers
exist and none is a ball throughout
\[
 \esh(n,n-\alpha)<\eta\le\beta_{n,n-\alpha}+\delta_\alpha .
\]
\end{theorem}

\begin{proof}
By Stirling's formula, $\kappa\sim
2^{\alpha/2}\Gamma(1+\alpha)n^{-\alpha/2}/\Gamma(1+\alpha/2)$.
The duplication formula identifies the coefficient with $k_\alpha$.
For fixed $h\in(0,1)$ we have
$R\to1$ and $Z\to1$ in probability, since $\E(1-Z)=(1+u)/(1+q)$.
The integrand in \eqref{eq:mixed} is bounded by one, so
$M(h/R)\to(1-h^2)^{\alpha/2}$. As $t=h^n\to0$, the perimeter and
\eqref{eq:rieszshell} give
\[
 \frac{d_P}{t}\longrightarrow1+\frac1h,\qquad
 \kappa\,\frac{d_C}{t}\longrightarrow2(1-h^2)^{\alpha/2}.
\]
Taking the infimum over these fixed radii proves the upper bound
in \eqref{eq:rieszfixed}.

Conversely, take shells whose ratios are asymptotic to the infimum.
By the upper bound, $d_P/d_C\to0$. Since $d_C\le1$ and
$d_P\ge h^{n-1}$, we have $t\to0$ and all limit points of $h$ lie in
$[0,1]$. Along any subsequence on which $h\to h_0\in[0,1]$,
the same calculation gives
\[
 \frac{d_P}{t}\longrightarrow1+\frac1{h_0},\qquad
 \kappa\,\frac{d_C}{t}\longrightarrow2(1-h_0^2)^{\alpha/2},
\]
where $1/0=+\infty$. At $h_0=0$ the first limit is infinite and
the second is positive. At $h_0=1$ the first is positive and the
second vanishes. In either case the scaled ratio contradicts the
upper bound. For interior $h_0$ it converges to the expression
in \eqref{eq:rieszfixed} evaluated at $h_0$, which proves the
lower bound. The logarithmic derivative of the function of $h$
is $-1/(h(1+h))+\alpha h/(1-h^2)$, so its unique minimum
satisfies $\alpha h^2=1-h$. The argument for the limit also
applies along sequences $\alpha\to\alpha_0\in(0,\infty)$, with the
normalization $n^{\alpha/2}$ and the limit evaluated at $\alpha_0$.

To extend the mass interval, take $h=\mathrm e^{-L/n}$ with $L>0$ fixed.
Then $t=\mathrm e^{-L}$ is independent of $n$ and $d_P\to2t$. Since
$n(1-h^2)\to2L$, \eqref{eq:ray} and \eqref{eq:rieszbounds} give
\[
 \liminf_{n\to\infty}\frac{d_C}{t}
 \ge\frac{2(2L)^{\alpha/2}}{k_\alpha}-2 .
\]
Choose $L$ so that the right side exceeds $2\alpha$. Write
$\beta=\beta_{n,n-\alpha}$. By \eqref{eq:two}, $\beta\to1/\alpha$,
so the improvement $\beta d_C-d_P$ of this shell at $\beta$
has a positive lower bound independent of $n$. We can therefore
choose $\delta_\alpha>0$ so that $e(\beta)\le1+\beta-2\delta_\alpha$
for all sufficiently large $n$. The $1$-Lipschitz bound for $e$
implies $e(\eta)<1+\beta$ for $\beta\le\eta\le\beta+\delta_\alpha$.
For $\eta<\beta$, testing the ball gives the same strict inequality.
Lemma~\ref{lem:binding} gives existence throughout the stated
interval. For $\eta>\esh(n,n-\alpha)$ there is a shell with
$d_P/d_C<\eta$, so the ball is suboptimal throughout this interval.
By \eqref{eq:two}, the upper endpoint in mass exceeds
$m_*(1+c_\alpha)^{n/(1+\alpha)}$ for some $c_\alpha>0$, since
$1+\delta_\alpha/\beta$ has a limit greater than one.
\end{proof}

\begin{theorem}[Varying order]\label{thm:rieszmoving}
Let $\alpha=n-\lambda$ and allow both exponents to depend on
$n$. As $n\to\infty$ along any sequence in the indicated ranges,
we have
\begin{align}
 \esh(n,\lambda)&\sim\frac{\kappa_{n,\alpha}}2
       \sqrt{\frac{\mathrm e\alpha\lambda}{n}}
       &&\text{if }\min\{\alpha,\lambda\}\to\infty,\label{eq:rieszmoving}\\
 \esh(n,\lambda)&\sim\frac{1}{n^{\alpha/2}-1}
       &&\text{if }\alpha\to0.\label{eq:rieszsmall}
\end{align}
\end{theorem}

\begin{proof}
For \eqref{eq:rieszmoving}, put $K=\alpha\lambda/n$. Since one of
$\alpha,\lambda$ is at least $n/2$, we have $K\to\infty$. The
average in \eqref{eq:mixed} suggests choosing $h$ so that
$\alpha h^2\E Z$ is close to one. We take $h=K^{-1/2}$.
Stirling's formula gives
\[
 \lim_{n\to\infty}\frac1n\log\kappa_{n,n/2}
 =\log 2-\frac34\log 3<-\frac18 ,
\]
so $\kappa_{n,n/2}\le\mathrm e^{-n/8}$ for large $n$. Log-convexity
and the endpoint values of $\kappa$ therefore imply
$\kappa\le\mathrm e^{-\min\{\alpha,\lambda\}/4}$ for large $n$.
Since $\alpha/2\ge1$ eventually, Jensen's inequality gives
\[
 M(h)\ge\left(1-\frac{n}{\alpha(n+2)}\right)^{\alpha/2}
 \longrightarrow \mathrm e^{-1/2}.
\]
In \eqref{eq:rieszbounds} the terms $1+\alpha/n+h^\alpha$ are
bounded, whereas $2M(h)/\kappa$ tends to infinity. The perimeter
bound gives $d_P/t\le (1+o(1))\sqrt K$. This proves the upper bound
in \eqref{eq:rieszmoving}. In particular the shell infimum tends
to zero, since $K\le\min\{\alpha,\lambda\}$ and $\kappa$ decays
exponentially in that minimum. As in the fixed-order case, it follows
that $t\to0$ for asymptotically optimal shells.

For the reverse bound we estimate $sM(s)$ uniformly in $s$. For
each value of $Z$ the maximum of $s(1-s^2 Z)^{\alpha/2}$ on
$0<s<Z^{-1/2}$ occurs at $s^2=1/((1+\alpha)Z)$. Averaging this
maximum gives
\[
 sM(s)\le \frac{1}{\sqrt{1+\alpha}}
       \left(\frac{\alpha}{1+\alpha}\right)^{\alpha/2}\E Z^{-1/2}
 \sim\frac1{\sqrt{\mathrm e K}},\qquad 0<s\le1 .
\]
Indeed, for $\lambda>1$ the beta integral and Stirling's formula
give
\[
 \E Z^{-1/2}=
 \frac{\Gamma((\lambda-1)/2)\Gamma(q+1)}
      {\Gamma(\lambda/2)\Gamma(q+1/2)}
 \sim\sqrt{\frac n\lambda}.
\]
Dropping the negative terms in \eqref{eq:rieszshell} and using
$d_P\ge t/h$, we get
\[
 \frac{d_C}{d_P}\le
 \frac{2R^{1+\alpha}}{\kappa}\,\frac hR M(h/R).
\]
Since $t\to0$ along asymptotically optimal shells and $\alpha<n$,
we have $R^{1+\alpha}\to1$. This gives the reverse bound.

For \eqref{eq:rieszsmall}, put $T=1/\kappa$. In this regime we keep
the difference $T-1$ because both terms in the interaction deficit
may tend to the same limit. By \eqref{eq:mixed},
$\log T=(\alpha/2)\log n+O(\alpha)$. For instance,
$\log\Gamma(1+q+u)-\log\Gamma(1+q)=u\log q+O(u/q)$ as $u\to0$,
while the remaining gamma contributions are $O(u)$. Consequently
$T-1\sim n^{\alpha/2}-1$. When $\alpha\log n\to0$ this follows
by expanding the exponentials, and when $\alpha\log n$ is bounded
away from zero the $O(\alpha)$ in the exponent contributes a
relative $o(1)$.

Choose $L=\min\{\sqrt{\log n},\alpha^{-1/2}\}$ and $h=1-\mathrm e^{-L}$.
Then $L\to\infty$, $\alpha L\to0$ and $L/\log n\to0$. In particular
$\alpha LT=o(T-1)$, because $T/(T-1)\le1+1/\log T$ and
$\log T\sim(\alpha/2)\log n$. From $1-h^2\ge\mathrm e^{-L}$ we get
$M(h)\ge\mathrm e^{-\alpha L/2}$ by \eqref{eq:ray}. It follows from
\eqref{eq:rieszbounds} that $d_C/t\ge(2-o(1))(T-1)$, while
$d_P/t\le2+o(1)$ since $h\to1$. This proves the upper bound
on the shell infimum.

For the converse, first take $h\le1$. In \eqref{eq:rieszshell}
we have $M(h/R)\le1$, $R^\alpha=1+O(\alpha/n)$,
$((1+t)^{1+\alpha/n}-1)/t\ge1$ and
$1-h^\alpha\le\alpha\log(1/h)$. The contribution to $d_P/t$
from the outer sphere is at least $(1-1/n)2^{-1/n}$ by the
mean-value theorem. Hence
\[
 \frac{d_C}{t}\le 2(T-1)+O(T\alpha/n)+\alpha\log(1/h),\qquad
 \frac{d_P}{t}\ge \frac1h+1-O(1/n).
\]
The error $T\alpha/n$ is $o(T-1)$. Also
$h\log(1/h)\le1/\mathrm e$ and $\alpha=o(T-1)$, so division by
$d_P/t$ yields $d_C/d_P\le(1+o(1))(T-1)$ uniformly for $h\le1$.

If $h\ge1$, the cavity need not have small volume. We bound the
interaction from below using only distances to the two boundary
spheres. Let $X$ be uniform in $A_h$ and
$\rho=\operatorname{dist}(X,\partial A_h)$. The volumes of the two
strips at distance less than $s$ from either sphere give
$\Pr(\rho<s)\le 2nR^{n-1}s$. Integrating the tail of
$(-\log(2nR^{n-1}\rho))_+$ gives
$\E\log\rho\ge-\log(2\mathrm e nR^{n-1})$. At $X$ the ball of
radius $\rho$ is contained in $A_h$, and the integral of the kernel
over this ball is $n\omega_n\rho^\alpha/\alpha$. Averaging in $X$
and using Jensen's inequality, we obtain
\[
 1-d_C\ge T\E\rho^\alpha\ge T(2\mathrm e nR^{n-1})^{-\alpha},
 \qquad
 d_C\le\alpha\big(\tfrac12\log n+O(1)+\log(1+t)\big).
\]
The last bound uses $\log T=(\alpha/2)\log n+O(\alpha)$,
$(n-1)\log R\le\log(1+t)$ and $1-\mathrm e^{-v}\le v$.
Now $d_P\ge2t^{1-1/n}-1\ge1$ and $\log(1+t)/d_P$ is bounded
uniformly for $t\ge1$. Since $(\alpha/2)\log n\sim\log T$ and
$\log T\le T-1$, we obtain the same upper estimate on $d_C/d_P$.
This proves \eqref{eq:rieszsmall}.
\end{proof}

We can now compare the two thresholds as $\lambda$ varies. The crossing
occurs while $\lambda$ is of order $\log n$. In that range,
$\beta_{n,\lambda}$ is of order $1/n$, while the shell threshold has
an exponential factor in $\lambda$.

\begin{corollary}[Comparison with two equal balls]\label{cor:rieszcross}
Set
\[
 L_n=2\log_2 n+\log_2\log_2 n+
       \log_2\!\left(\frac{\mathrm e}{8(\log2)^2}\right).
\]
For $\lambda=L_n+x+o(1)$ with $x\in\R$ fixed,
$\esh(n,\lambda)/\beta_{n,\lambda}\to2^{-x/2}$.
For all sufficiently large $n$ there is a unique $\lambda_n\in(0,n)$
such that $\esh(n,\lambda_n)=\beta_{n,\lambda_n}$. We have
$\lambda_n=L_n+o(1)$ as $n\to\infty$ and
\[
 \begin{array}{ll}
 \esh(n,\lambda)>\beta_{n,\lambda} & (0<\lambda<\lambda_n),\\
 \esh(n,\lambda)<\beta_{n,\lambda} & (\lambda_n<\lambda<n).
 \end{array}
\]
If $0<\lambda<\lambda_n$, the ball has smaller energy at $m_*$
than every shell with a nonzero cavity. If $\lambda_n<\lambda<n$,
some shell has smaller energy than the ball at $m_*$. In this case
minimizers exist in an open interval containing $m_*$ and none of
them is a ball.
\end{corollary}

\begin{proof}
Fix $0<\eps<1$. For $\lambda\le(\log n)^2$, differentiating
\eqref{eq:mixed} with $\alpha=n-\lambda$ and using
$\psi(1+y)=\log y+O(1/y)$ gives
\[
 \frac{\mathrm d}{\mathrm d\lambda}\log\kappa
 =\frac12\log\frac{n+\alpha}{4\alpha}+O(1/n)
 =-\tfrac12\log2+O\!\left(\frac{1+\lambda}{n}\right).
\]
Since the gamma formula gives $\kappa=1$ at $\lambda=0$, integration gives
\[
 \log\kappa=-\tfrac{\lambda}{2}\log 2+
 O\!\left(\frac{\lambda+\lambda^2}{n}\right).
\]
Thus $\kappa\sim2^{-\lambda/2}$ uniformly in this range, and
$\beta_{n,\lambda}\sim2(\log 2)/n$ by \eqref{eq:two}. For
$\lambda\to\infty$ in this range, \eqref{eq:rieszmoving} gives
\[
 \frac{\esh(n,\lambda)}{\beta_{n,\lambda}}\sim
 \frac{n\sqrt{\mathrm e\lambda}}{4\log 2}\,2^{-\lambda/2}.
\]
At $\lambda=L_n$ the expression on the right is
$\sqrt{L_n/(2\log_2 n)}$, which tends to one. Since
$L_n\to\infty$, a shift by $x+o(1)$ contributes the factor
$2^{-x/2}$ in the limit. The expression is decreasing for
$\lambda>1/\log 2$. Comparing it with its values at $L_n\pm\eps$
shows that along such sequences the quotient is larger than one
if $\lambda\le L_n-\eps$ and smaller than one if $\lambda\ge L_n+\eps$,
for all sufficiently large $n$. For bounded $\lambda$, we use
$d_C/t\le4/\kappa$ and $d_P/t\ge1$ for $h\le1$, and $d_P\ge1$
and $d_C\le1$ for $h>1$. In this case $\kappa$ stays away from zero,
so the shell infimum does also, while $\beta_{n,\lambda}\to0$.

It remains to consider $\lambda\ge(\log n)^2$. If $\alpha\to\infty$,
\eqref{eq:rieszmoving} and
$\kappa\le\mathrm e^{-\min\{\alpha,\lambda\}/4}$ give
$\alpha\esh(n,\lambda)\to0$. Indeed,
$\alpha\sqrt{\alpha\lambda/n}\le\alpha^{3/2}\le n^{3/2}$, while
the exponential factor is at most $\mathrm e^{-\alpha/4}$ if
$\alpha\le\lambda$ and at most $\mathrm e^{-(\log n)^2/4}$ otherwise.
When $\alpha\to\alpha_0\in(0,\infty)$ the same conclusion follows from
\eqref{eq:rieszfixed} in its sequential form. If $\alpha\to0$, it
follows from \eqref{eq:rieszsmall}
and $n^{\alpha/2}-1\ge(\alpha/2)\log n$. As
$\beta_{n,\lambda}>1/\alpha$, the upper range therefore has
$\esh(n,\lambda)<\beta_{n,\lambda}$. The strict comparisons are
uniform in their stated ranges by the subsequence argument.

Both thresholds are continuous in $\lambda$. Thus for large $n$
there is at least one crossing, and all crossings lie between
$L_n-\eps$ and $L_n+\eps$. This gives their location up to $o(1)$.

To prove uniqueness, we use the logarithmic convexity of the
difference $D_\lambda(B)-D_\lambda(A)$ divided by $\lambda$, as in
\cite[(2.6) and the proof of Lemma~7.2]{DL} in dimension three. For $|A|=\omega_n$ set
\[
 H_A(r)=\frac12\left(
  \iint_{B\times B}\1_{\{|x-y|<r\}}\dd x\dd y
  -\iint_{A\times A}\1_{\{|x-y|<r\}}\dd x\dd y\right).
\]
By rearrangement $H_A\ge0$. Since
\[
 \frac{D_\lambda(B)-D_\lambda(A)}{\lambda}
   =\int_0^\infty H_A(r)r^{-1-\lambda}\dd r ,
\]
H\"older's inequality gives the asserted convexity for every $A$
different from a ball.
In particular, the two functions
\[
 f_n(\lambda)=\log\frac{D_\lambda(B)}{\lambda},\qquad
 g_n(\lambda)=\log\frac{D_\lambda(B)}{\lambda\esh(n,\lambda)}
\]
are convex. Indeed, the first assertion follows directly by
H\"older's inequality and the convexity of $-\log\lambda$. For the
second, take the supremum of convex functions, using
\[
 g_n(\lambda)=\sup_{h>0}\log
 \frac{D_\lambda(B)-D_\lambda(A_h)}{\lambda d_P(A_h)} .
\]

For each fixed $x$, the estimate on $\kappa$ above and
$D_\lambda(B)=n\omega_n^2\kappa/(2\alpha)$ give
\[
 f_n(L_n+x)-f_n(L_n)\longrightarrow-\tfrac{x}{2}\log2.
\]
Since $\beta_{n,L_n+x}/\beta_{n,L_n}\to1$, the limit of the quotient
proved above gives
\[
 \frac{\esh(n,L_n+x)}{\esh(n,L_n)}\longrightarrow 2^{-x/2},
 \qquad g_n(L_n+x)-g_n(L_n)\longrightarrow0 .
\]
For each of these convex functions every secant slope on $[L_n-1,L_n+1]$
lies between the slopes on $[L_n-2,L_n-1]$ and $[L_n+1,L_n+2]$.
Thus the secant slopes of $f_n$ and $g_n$ are $-\tfrac12\log2+o(1)$
and $o(1)$, respectively, uniformly on the middle interval.
It follows that $\log\esh(n,\lambda)=f_n(\lambda)-g_n(\lambda)$
is strictly decreasing there for large $n$. As $\beta_{n,\lambda}$
is strictly increasing, there is exactly one crossing.

By \eqref{eq:two}, $m=m_*$ corresponds to $\eta=\beta_{n,\lambda}$.
For $0<\lambda<\lambda_n$ we have $d_P>\beta_{n,\lambda}d_C$ for
every shell with a nonzero cavity, so the ball has smaller energy
at $m_*$. For $\lambda_n<\lambda<n$ the reverse strict inequality
holds for some shell $A_h$. For this shell
\[
 \frac{d_P(A_h)}{d_C(A_h)}<\beta_{n,\lambda}<\eta_+(A_h).
\]
Thus $m_*$ lies in the interior of the interval of masses given by
\eqref{eq:witness}.
\end{proof}

\subsection{Comparison with the Newtonian interaction}

When $\alpha\ge2$ we can compare the normalized interaction deficit
of an arbitrary set with its Newtonian deficit. The comparison uses the diameter of the
ball, while the result for radial sets uses the monotonicity of the
potential of a shell.

\begin{proposition}\label{prop:riesztransfer}
For $2\le\alpha<n$,
\begin{equation}\label{eq:riesztransfer}
 \eta_{n,\lambda}\ge
  2^{2-\alpha}\frac{D_\lambda(B)}{D_{n-2}(B)}\,\ee(n).
\end{equation}
In this range Proposition~\ref{prop:reduction} also holds for
$D_\lambda$. In particular the infimal ratio among radial sets
is $\esh(n,\lambda)$.
\end{proposition}

\begin{proof}
The kernel $G(r)=2^{\alpha-2}r^{2-n}-r^{\alpha-n}$ is nonnegative
and nonincreasing up to $2$, and nonpositive thereafter. Indeed, the
sign follows from the factor $2^{\alpha-2}-r^{\alpha-2}$, and for
$r<2$ the derivative is
$r^{1-n}[-(n-2)2^{\alpha-2}+(n-\alpha)r^{\alpha-2}]\le0$.
The positive part $G_+$ is therefore radially nonincreasing. For a
set $E$ of volume $\omega_n$, rearrangement and the diameter of $B$
give
\[
 \iint_{E\times E}G(|x-y|)\dd x\dd y
 \le\iint_{E\times E}G_+(|x-y|)\dd x\dd y
 \le\iint_{B\times B}G(|x-y|)\dd x\dd y .
\]
Equivalently,
\[
 D_\lambda(B)-D_\lambda(E)\le
 2^{\alpha-2}\big(D_{n-2}(B)-D_{n-2}(E)\big).
\]
Dividing by $D_\lambda(B)$ and applying the Newtonian inequality
with constant $\ee(n)$ gives \eqref{eq:riesztransfer}.

For the second assertion, fix $R$ and let $A_h$ be the shell with
$h^n=R^n-1$. The kernel $|x|^{\alpha-n}$ is distributionally
superharmonic when $\alpha\ge2$. For $\alpha>2$ this follows from
the radial Laplacian, which is locally integrable at zero. At
$\alpha=2$ the Laplacian is a negative point mass. The potential
$U(x)=\int_{A_h}|x-y|^{-\lambda}\dd y$ is therefore radial and
superharmonic. It is radially nonincreasing. Indeed, for a smooth
radial mollification $U_\eps$ one integrates
$(r^{n-1}U_\eps'(r))'\le0$ starting at zero. Passing to the limit
gives monotonicity of $U$, which is continuous by local integrability
of the kernel.

The quadratic form of the Riesz kernel is strictly positive on any
nonzero bounded, compactly supported signed density. In fact,
\[
 r^{-\lambda}=\frac1{\Gamma(\lambda/2)}
 \int_0^\infty s^{\lambda/2-1}\mathrm e^{-s r^2}\dd s .
\]
Each Gaussian gives a strictly positive quadratic form by
Plancherel, since its Fourier transform is strictly positive.
Fubini's theorem applies since
$\iint |g(x)g(y)||x-y|^{-\lambda}\dd x\dd y<\infty$ for bounded,
compactly supported $g$ and $0<\lambda<n$. The Gaussian quadratic
forms are integrated against a positive weight, so strict positivity
is preserved.

Now let $A\subset B_R$ have the same volume as $A_h$ and put
$g=\1_A-\1_{A_h}$. The difference $D_\lambda(A)-D_\lambda(A_h)$
is the sum of half the quadratic form evaluated on $g$ and the
linear term $\int_{B_R}Ug\dd x$. Since $\int g=0$,
\[
 \int_{B_R}Ug\dd x=\int_{B_R}(U-U(h))g\dd x\ge0 .
\]
On $B_h$ both factors are nonnegative, and on $B_R\setminus B_h$
both are nonpositive. Strict positivity of the quadratic term
gives uniqueness at fixed $R$. The perimeter comparison in
Proposition~\ref{prop:reduction} applies under the same full interior
trace assumption, and radial sets of finite perimeter and finite
positive volume have such a trace on the outermost boundary sphere.
Thus at fixed $R$ the shell minimizes both terms, and the same
reduction holds for $\eta>0$. For a radial set $A$ different from a ball
and its shell $A_h$ at the same outer radius we have
$d_P(A_h)\le d_P(A)$ and $d_C(A_h)\ge d_C(A)$. Taking the infimum
of the quotient gives $\esh(n,\lambda)$.
\end{proof}

For fixed $\alpha\ge2$, the factor multiplying $\ee(n)$ in
\eqref{eq:riesztransfer} is $2^{1-\alpha}(n+2)\kappa/\alpha$ by
\eqref{eq:mixed}, and is asymptotic to
$2^{1-\alpha}(k_\alpha/\alpha)n^{1-\alpha/2}$. In combination
with Theorem~\ref{thm:main}, this gives the lower bound matching the
order of the shell upper bound in \eqref{eq:rieszfixed}. Hence
\[
 \eta_{n,n-\alpha}\asymp_\alpha n^{-\alpha/2}
 \qquad(\alpha\ge2\ \text{fixed}).
\]
At $\alpha=2$ the two estimates give the same leading coefficient,
$8$.

\section{Open questions}\label{sec:questions}

Does a shell minimize together with the ball at $\ee(n)$ for any
$n\ge15$? By Theorem~\ref{thm:radial} this amounts to asking whether
$\ee(n)=\erad(n)$. Theorems~\ref{thm:main} and \ref{thm:radial}
give $\erad(n)-\ee(n)=O(n^{-2})$. By \eqref{eq:main},
$n^2(8/n-\ee(n))\ge n(8n-128)/(3n^2-16)\to8/3$.
Together with the order estimate in Theorem~\ref{thm:main}, this gives
\[
 \frac83\le\liminf_{n\to\infty} n^2\left(\frac8n-\ee(n)\right)
 \le\limsup_{n\to\infty} n^2\left(\frac8n-\ee(n)\right)<\infty .
\]
Does the limit exist, and is it equal to $8/3$?

It is also open whether any shell minimizes among all sets in
the interval of Theorem~\ref{thm:nonconvex}.
If every minimizer in a given interval of masses were contained
in a ball with interior trace one on its boundary, then
Proposition~\ref{prop:reduction} and Theorem~\ref{thm:radial} would
give all the minimizers in that interval. Let $A$ be a nonconvex minimizer as in
Theorem~\ref{thm:nonconvex} and let $A^{(1)}$ be its points of
density one. Does $\R^n\setminus A^{(1)}$ have a bounded component?

How large is the interval of strict binding starting at zero?
For large $n$ Corollary~\ref{cor:binding} gives \eqref{eq:bind} up
to $W_n$ using the perimeter estimate only at $\beta_n$. Can we
improve this bound by estimating the perimeters of the two pieces
when they themselves develop cavities?

For the Newtonian interaction in dimension $n\ge15$, is the set of
masses admitting a minimizer bounded (see \cite[Problem~2.2]{Frank})?
If so, it has a largest element by \cite[Theorem~3.4 and Remark~3.7]{FL}.
The large-mass nonexistence theorem of Frank and Nam
\cite[Theorem 3]{FN} covers $\lambda\le2$, whereas here $\lambda=n-2>2$.
For the full range of Riesz exponents, Mazzoleni, Pratelli and Ruffini
\cite[Theorems 1.1 and 1.2]{MPR} obtain thickness estimates for
minimizers and prove large-mass nonexistence in a cubical model.

Finally, when $\esh(n,\lambda)>\beta_{n,\lambda}$, the ball has
smaller energy at $m_*$ than every shell with a nonzero cavity.
Does it minimize among all sets? For the Newtonian kernel this
question remains open in dimensions $4$ through $14$.
In dimension three the ball minimizes at $m_*$, as recalled in the
Introduction \cite[Theorem~1.1]{CG}.

\section*{Acknowledgments}

This work was supported in part by a grant of access to OpenAI models
through the ChatGPT for Academic Researchers program.


\begin{thebibliography}{FFMMM}
\raggedright

\bibitem[AFP]{AFP}
L. Ambrosio, N. Fusco and D. Pallara,
\emph{Functions of bounded variation and free discontinuity problems},
Oxford Mathematical Monographs, Oxford University Press, New York, 2000.

\bibitem[BBJ]{BBJ}
M. Barchiesi, A. Brancolini and V. Julin,
\emph{Sharp dimension free quantitative estimates for the Gaussian
isoperimetric inequality}, Ann. Probab. \textbf{45} (2017), 668--697.
\href{https://doi.org/10.1214/15-AOP1072}{doi:10.1214/15-AOP1072}.
\arx{1409.2106v3}.

\bibitem[BC]{BC}
M. Bonacini and R. Cristoferi,
\emph{Local and global minimality results for a nonlocal isoperimetric
problem on $\R^N$}, SIAM J. Math. Anal. \textbf{46} (2014), 2310--2349.
\href{https://doi.org/10.1137/130929898}{doi:10.1137/130929898}.
\arx{1307.5269}.

\bibitem[BMP]{BMP}
L. Bronsard, B. Merlet and M. Pegon, \emph{Symmetry breaking in the liquid
drop model with screened interactions}, \arx{2510.11893v2}.

\bibitem[BH]{BH}
A. Burchard and H. Hajaiej,
\emph{Rearrangement inequalities for functionals with monotone integrands},
J. Funct. Anal. \textbf{233} (2006), 561--582.
\href{https://doi.org/10.1016/j.jfa.2005.08.010}{doi:10.1016/j.jfa.2005.08.010}.
\arx{math/0506336}.

\bibitem[CG]{CG}
O. Chodosh and M. Gianocca,
\emph{No compromise in the liquid drop model}, \arx{2608.11517v1}.

\bibitem[DL]{DL}
K. Deng and S. Luo,
\emph{Classification of minimizers for the Riesz liquid drop model
in dimension three}, \arx{2612.22534v1}.

\bibitem[FFMMM]{FFMMM}
A. Figalli, N. Fusco, F. Maggi, V. Millot and M. Morini,
\emph{Isoperimetry and stability properties of balls with respect to
nonlocal energies}, Comm. Math. Phys. \textbf{336} (2015), 441--507.
\href{https://doi.org/10.1007/s00220-014-2244-1}{doi:10.1007/s00220-014-2244-1}.
\arx{1403.0516v2}.

\bibitem[FMP]{FMP}
A. Figalli, F. Maggi and A. Pratelli,
\emph{A mass transportation approach to quantitative isoperimetric
inequalities}, Invent. Math. \textbf{182} (2010), 167--211.
\href{https://doi.org/10.1007/s00222-010-0261-z}{doi:10.1007/s00222-010-0261-z}.
\href{https://cvgmt.sns.it/document/456/}{Revised manuscript}.

\bibitem[F]{Frank}
R. L. Frank, \emph{Some minimization problems for mean field models
with competing forces}, in \emph{European Congress of Mathematics},
EMS Press (2023), 277--294.
\href{https://doi.org/10.4171/8ECM/06}{doi:10.4171/8ECM/06}.

\bibitem[FL]{FL}
R. L. Frank and E. H. Lieb, \emph{A compactness lemma and its application
to the existence of minimizers for the liquid drop model},
SIAM J. Math. Anal. \textbf{47} (2015), 4436--4450.
\href{https://doi.org/10.1137/15M1010658}{doi:10.1137/15M1010658}.
\arx{1503.00192}.

\bibitem[FN]{FN}
R. L. Frank and P. T. Nam, \emph{Existence and nonexistence in the
liquid drop model}, Calc. Var. Partial Differential Equations
\textbf{60} (2021), Art. 223.
\href{https://doi.org/10.1007/s00526-021-02072-9}{doi:10.1007/s00526-021-02072-9}.
\arx{2101.02163}.

\bibitem[GZ]{GZ}
Z. Gao and C. Zhang,
\emph{The sharp mass threshold for the three-dimensional Riesz liquid-drop
model near the Coulomb exponent}, \arx{2611.30329v1}.

\bibitem[G]{Gardner}
R. J. Gardner, \emph{The Brunn--Minkowski inequality},
Bull. Amer. Math. Soc. (N.S.) \textbf{39} (2002), 355--405.
\href{https://doi.org/10.1090/S0273-0979-02-00941-2}{doi:10.1090/S0273-0979-02-00941-2}.

\bibitem[J]{Julin}
V. Julin, \emph{Isoperimetric problem with a Coulomb repulsive term},
Indiana Univ. Math. J. \textbf{63} (2014), 77--89.
\href{https://doi.org/10.1512/iumj.2014.63.5185}{doi:10.1512/iumj.2014.63.5185}.
\arx{1207.0715}.

\bibitem[MPR]{MPR}
D. Mazzoleni, A. Pratelli and B. Ruffini,
\emph{Some remarks on nonexistence in the Gamow liquid drop model},
\arx{2610.16306v1}.

\bibitem[M]{Milman}
E. Milman, \emph{On the role of convexity in isoperimetry, spectral gap and
concentration}, Invent. Math. \textbf{177} (2009), 1--43.
\href{https://doi.org/10.1007/s00222-009-0175-9}{doi:10.1007/s00222-009-0175-9}.
\arx{0712.4092}.

\bibitem[W]{Wang}
Z. Wang, \emph{Sullivan's multi-bubble isoperimetric conjecture and
its spherical analogue}, \arx{2612.10723v1}.

\bibitem[X]{Xu}
Z.-F. Xu, \emph{The critical case of the spherical and Euclidean
multi-bubble inequalities}, \arx{2612.13811v1}.
\end{thebibliography}
\end{document}